\documentclass[11pt,letterpaper]{article}
\usepackage[left=1in,right=1in,top=.85in,bottom=1.40in,footskip=.43in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{times}

\usepackage{array,amsmath,amssymb,amsthm,xcolor,needspace,etoolbox}
\usepackage{microtype}
\usepackage{tabularx,booktabs,enumitem,tikz,hyperref}
\DeclareMathSizes{8.9}{9}{7}{5}
\DeclareMathSizes{9.35}{9}{7}{5}
\colorlet{ink}{black}
\colorlet{accent}{black}
\colorlet{navigation}{black}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\relax\fi
\hypersetup{unicode=true,linktoc=all,colorlinks=true,
 linkcolor=navigation,citecolor=navigation,urlcolor=black,filecolor=black,
 pdftitle={Asymmetry and Minor Containment in Almost All Matroids},
 pdfauthor={Or Lasri},pdfsubject={Matroid theory, information theory and secret sharing}}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\newcommand{\subhead}[1]{\par\medskip\noindent\textbf{#1}\enspace\ignorespaces}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcolumntype{P}[1]{>{\raggedright\arraybackslash}p{#1}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{introthm}[theorem]{Theorem}
\newtheorem{introcor}[theorem]{Corollary}
\newtheorem{auxlemma}{Lemma}[section]

\BeforeBeginEnvironment{auxlemma}{\Needspace{6\baselineskip}}
\newcommand{\proofstep}[1]{\par\medskip\noindent\textit{#1}\enspace\ignorespaces}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\rk}{rk}
\newcommand{\ML}{\mathrm{ML}}
\newcommand{\Va}{V\'amos}
\newcommand{\nb}{\mathcal N}
\newcommand{\mat}{\mathrm{mat}}
\hypersetup{pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksdepth=3}
\newcommand{\Rrank}{\rho_{\rm rk}}
\newcommand{\Rlen}{\rho_{\rm len}}
\allowdisplaybreaks[2]
\pretocmd{\section}{\Needspace{13\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{8\baselineskip}}{}{}
\BeforeBeginEnvironment{definition}{\Needspace{5\baselineskip}}
\BeforeBeginEnvironment{theorem}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{lemma}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{proposition}{\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{corollary}{\Needspace{6\baselineskip}}
\AtBeginEnvironment{proof}{\spaceskip=.27em plus .18em minus .09em\relax}
\makeatletter
\pretocmd{\@bibitem}{\Needspace{3.6\baselineskip}}{}{}
\makeatother
\title{Asymmetry and Minor Containment in Almost All Matroids}
\author{Or Lasri\\
Ben-Gurion University of the Negev\\
\href{mailto:orshlomo@post.bgu.ac.il}{\fontfamily{pcr}\selectfont orshlomo@post.bgu.ac.il}}
\date{}
\begin{document}
\maketitle
\vspace{-.65em}
\begin{abstract}
We prove that almost all labelled and almost all unlabelled matroids contain a \Va{} minor and are asymmetric, resolving two conjectures of Mayhew, Newman, Welsh and Whittle. Let $m(n)$ and $u(n)$ count labelled and unlabelled $n$-element matroids, respectively. For all sufficiently large $n$, at most $m(n)^{1-2^{-16}}$ labelled matroids have a nontrivial automorphism. Consequently, $u(n)\sim m(n)/n!$.

Fix a label before sampling a uniform labelled matroid. With probability tending to one, some \Va{} minor contains this label in three of its circuit-hyperplanes. The same holds for the root of a uniform rooted isomorphism class. For each fixed sparse paving matroid with at most four nonbases, or at most five in rank or corank three, we prove that almost all matroids contain it as a minor. In particular, almost all matroids contain both the rank-three wheel and the rank-three whirl. Our ordering, block and shadow criteria for the target or its dual allow arbitrarily many nonbases. For each nonempty target covered, we may prescribe the role of a fixed host point. These results also hold for sparse paving hosts. The general sparse paving minor conjecture remains open.

Almost all labelled and almost all unlabelled matroids are nonalgebraic over every field and admit no multilinear representation over any field. With probability tending to one, the unnormalized rank function has distance at least $1/22$ from the almost-entropic cone in the maximum norm over subsets.

On $n-1$ parties the numbers of distinct labelled and unlabelled matroid ports are asymptotic to $m(n)$ and $n\,u(n)$, respectively. Almost all are asymmetric under either law. We transfer known information-ratio lower bounds for the \Va{} ports to almost all distinct ports, obtaining $4/3$ for multilinear schemes and $561/491$ for unrestricted perfect schemes. For statistical schemes with finite alphabets and a uniform $q$-valued secret, the bound is $561/491-o(1)$ uniformly in $q\ge2$ when the pairwise total-variation privacy error and the maximum average reconstruction error over qualified sets tend to zero.
\end{abstract}

\vspace{1.4em}
\begin{quotation}\small
\subhead{Use of AI and formal verification.}
The author identified the research questions, directed the investigation, and guided the development and presentation of the results. OpenAI’s ChatGPT contributed substantially to the mathematical arguments, proofs, literature review, manuscript preparation and Lean~4 formalizations. Separate AI-assisted audits examined the mathematics, novelty, citations and reproducibility of the formal proofs. The author personally reviewed the correspondence between the statements of the two principal theorems and their Lean formalizations. Appendix~\ref{app:verification} describes the scope and limitations of formal verification. The author's review of the mathematical proofs is ongoing, and the work has not undergone independent human peer review.
\par\end{quotation}
\clearpage
\begingroup
\large
\tableofcontents
\endgroup
\clearpage
\newcommand{\guideref}[2]{\hyperref[#2]{#1~\ref*{#2}}}
\section{Introduction}\label{sec:intro}
\subsection{Motivation}\label{sec:motivation}

Which fixed matroids occur as minors of almost all matroids? A single minor can exclude a matroid from several classes at once. If almost all matroids contain $H$ as a minor, then every minor-closed class excluding $H$ contains an asymptotically negligible fraction of all matroids. In 2011, Mayhew, Newman, Welsh and Whittle~\cite{MNWW} conjectured that almost all matroids contain the eight-element \Va{} matroid $V_8$ as a minor.

Mayhew et al.\ also conjectured that almost all matroids are \emph{asymmetric}, i.e., have no nontrivial automorphisms. This question is closely related to counting matroids up to isomorphism. If we divide the number of labelled matroids on $n$ elements by $n!$, each asymmetric isomorphism class contributes one, whereas a class with $s$ automorphisms contributes $1/s$. Controlling the total discrepancy lets us compare the uniform distributions on labelled matroids and on isomorphism classes.

The \Va{} matroid is of particular interest in representation theory and information theory. It admits neither an algebraic nor a multilinear representation over any field. Its rank function also violates an inequality satisfied by joint entropies. We ask how closely the ranks of \emph{all} subsets of a typical matroid can be approximated by the joint entropies of a single family of random variables.

In secret sharing, the identity of the elements retained in a minor matters. We distinguish a \emph{dealer} $e$ and regard the other elements as parties. In the \emph{port} of $M$ at $e$, a coalition is qualified if it spans $e$. In a perfect scheme qualified coalitions recover the secret and unqualified coalitions learn nothing about it.

If $e$ remains a nonloop in the minor, a lower bound on the information ratio of its port transfers to the original port. This ratio measures the size of the largest share relative to the secret size. Since $V_8$ has two nonisomorphic ports, we need a minor in which a point chosen before sampling plays a specified role. We also ask how much of the bound survives small errors in privacy and reconstruction.

Changing the dealer can change the port, while different pointed matroids may give the same port. To count distinct ports and pass from a random matroid to a uniformly chosen port, we study how much of the pointed matroid and its symmetries can be recovered from its port.

\subsection{Related work}\label{sec:related}
\paragraph{Typical minors.}
Mayhew et al.\ \cite[Conjectures~1.7 and~1.8, pp.~884--885]{MNWW} singled out $V_8$ in their conjecture that almost all matroids contain any given fixed sparse paving matroid as a minor. Van der Pol \cite[Conjecture~8.3.1]{PolThesis} posed the analogous question when the host itself is sparse paving.

For unrooted minors, Pendavingh and van der Pol treated $U_{2,k}$ for $k\ge2$, $U_{3,6}$, $P_6$, $Q_6$ and $R_6$ \cite[Theorems~1 and~5]{PvdPMinor}. Their growing uniform minor result \cite[Theorem~4.8]{PvdP} includes every fixed uniform target by taking a further minor. See also \cite[Section~8.3]{PolThesis}. For sparse paving hosts, Critchlow's preprint includes uniform targets, disjoint nonbases and a common core of codimension two \cite[Theorem~4.10 and Corollaries~4.11.1 and~4.12.1]{Crit}.

Van der Pol \cite[Theorems~2 and~7]{wheel} proved that almost every labelled matroid contains the rank-three wheel $M(K_4)$ or the rank-three whirl $\mathcal W^3$, also within the sparse paving population. In fact the number of general labelled hosts avoiding both is $o(s(n))$, where $s(n)$ counts labelled sparse paving matroids \cite[Theorem~13]{wheel}. Critchlow \cite[Corollary~4.13.1]{Crit} had stated the whirl result for sparse paving hosts.

\Needspace{6\baselineskip}
\paragraph{Counting and symmetries.}
For the number $m(n)$ of labelled $n$-element matroids, Pendavingh and van der Pol proved $\log m(n)\sim\log s(n)$ \cite{PvdPCompare}. The ratio $s(n)/m(n)$ is unknown. Aliabadi's preprint \cite[Theorem~1.1]{Aliabadi2026} gives a logarithmic lower bound for the count of paving matroids that are not sparse paving.

Mayhew et al.\ \cite[Conjecture~1.2, Lemma~1.3 and Appendix, Facts~2--3]{MNWW} explained the implications of unlabelled asymmetry for enumeration and transfer. Pendavingh and van der Pol \cite[Theorems~1.2 and~1.3]{Sym} proved labelled asymmetry for sparse paving matroids. For general labelled matroids they reduced the problem to groups generated by one transposition (Conjecture~4.1).

\paragraph{Representations and entropy.}
The \Va{} matroid violates Ingleton's inequality \cite{Ingleton1971,NelsonPol}, and its nonalgebraicity goes back to Ingleton and Main \cite{IngletonMain}. The implications of a typical \Va{} minor for algebraic and multilinear representations were pointed out in \cite[pp.~9 and 185--186]{PolThesis} and \cite[Open Problem~1.5]{F26}, respectively.
Zhang and Yeung \cite{ZY1998} found an inequality for four random variables which does not follow from the Shannon inequalities. Matúš and Csirmaz \cite[Lemma~1]{MatusCsirmaz2016} give the contraction argument for almost-entropic functions. Matúš noted that $V_8$ violates the Zhang--Yeung inequality \cite[Section~2]{Matus2018} and later proved that every algebraic matroid is almost entropic \cite[Theorem~1]{MatusAlg}.

\paragraph{Matroid ports and secret sharing.}
Seymour \cite{Seymour1992} proved that the \Va{} matroid is not a secret-sharing matroid. Nonideality alone does not preclude an information ratio arbitrarily close to one. For the port with two minimal qualified triples, Beimel and Livne \cite{BL2006} showed that a secret alphabet of size $q$ requires a share alphabet of size at least $q+\Omega(\sqrt q)$. In 2008, Beimel, Livne and Padró \cite{BLP2008} used the Zhang--Yeung inequality \cite{ZY1998} to bound the ratio away from one for both ports, independently of the secret size. In 2011, Metcalf-Burton \cite{Metcalf2011} improved both bounds using inequalities of Dougherty, Freiling and Zeger \cite{DFZ2006}.

In 2013, Padró, Vázquez and Yang \cite[Section~6, Table~3]{PVY2013} studied ports of $\mathrm{AG}(3,2)'$ and $Q_8$ by adding non-Shannon inequalities to the linear program for joint entropies. Farràs, Kaced, Martín and Padró \cite[Tables~4--5]{FKMP} strengthened this approach with auxiliary variables, using the Ahlswede--Körner lemma to bound the unrestricted ratios of both \Va{} ports. For linear schemes they used common information and duality to match the $4/3$ upper bound of Martí-Farré and Padró \cite[Theorem~5.4]{MartiPadro}.

Using the copy lemma, G\"urp{\i}nar and Romashchenko \cite[Theorem~2]{GurpinarRomashchenko} proved the unrestricted lower bound $561/491$ for the \Va{} port with two minimal qualified triples (see Section~\ref{sec:unrestricted}). For two other ports, G\"urp{\i}nar \cite[Theorem~4.2, Tables~1--2]{Gurpinar2024} obtained $52/45$ for $\mathcal A^*$ of $\mathrm{AG}(3,2)'$ and $23/20$ for $\widehat{\mathcal F}$ of $F_8$. Bamiloshin and Farràs \cite[Section~7, Table~3]{BF2025} recovered the former bound and improved the latter to $38/33$.

Farràs \cite[Proposition~5.1 and Theorem~5.4]{F} estimated the number of matroid ports and gave a worst-case lower bound on total linear cost for fixed field size and secret dimension. A recent preprint \cite[Corollary~1.4]{Lasri2026} gives a superpolynomial worst-case lower bound for unrestricted schemes. Bamiloshin et~al.\ \cite[Theorem~5.1]{BBFP} proved lower bounds of $4/3$ for linear schemes and $9/8$ for unrestricted schemes at eight or more dealer positions in each non-Ingleton sparse paving matroid. Our weighted bound (Lemma~\ref{lem:port} and Section~\ref{sec:fixedpair}) applies to almost all \emph{distinct} ports.

\paragraph{Allowing errors.}
Kaced \cite[Theorem~36]{Kaced} studied lower bounds from unconditional information inequalities as normalized leakage and reconstruction uncertainty vanish. Jafari and Khazaei \cite[Definition~4.2 and Theorem~6.1(I)]{JK} use the gap between conditional uncertainties to pass from partial to statistical sharing. Peng's results on perfect sharing \cite[Theorem~5.1 and Corollary~5.2]{Peng} and the bound of G\"urp{\i}nar and Romashchenko \cite{GurpinarRomashchenko} already imply the finite inequality for the two-triple port. We give a direct proof, analyze the losses and transfer the bound to both laws on distinct ports (Section~\ref{sec:stat}).

\subsection{Our results}\label{sec:preview}

Write $m(n)$ and $u(n)$ for the numbers of matroids on $[n]=\{0,\ldots,n-1\}$ and of their isomorphism classes, respectively. We choose uniformly in either set. A property holds for \emph{almost all} matroids if its probability tends to one as $n\to\infty$.

\Needspace{9\baselineskip}
\subsubsection*{Structural results on almost all matroids}

Our first result resolves Conjecture~1.8 of Mayhew, Newman, Welsh and Whittle~\cite{MNWW}.

\Needspace{4\baselineskip}
\pdfbookmark[3]{Theorem 1.\number\numexpr\value{theorem}+1\relax\space Vámos minor}{outline.vamos}
\begin{introthm}[{\hyperref[thm:main]{\Va{} minor}}]\label{intro:vamos}
Almost all labelled matroids and almost all unlabelled matroids contain the \Va{} matroid $V_8$ as a minor.
\end{introthm}

In fact, Theorems~\ref{thm:main} and~\ref{thm:unlab} allow us to specify the role of one element in the minor. The rank-four matroid $V_8$ consists of four pairs. Each of its five circuit-hyperplanes is the union of two pairs (Figure~\ref{fig:pairs}). A pair has \emph{degree three} if it occurs in three such unions.

\Needspace{6\baselineskip}
\pdfbookmark[3]{Theorem 1.\number\numexpr\value{theorem}+1\relax\space A prescribed element in a Vámos minor}{outline.prescribed}
\begin{introthm}[{\hyperref[thm:main]{A prescribed element in a \Va{} minor}}]\label{intro:prescribed}
For each $n\ge1$, fix $e_n\in[n]$ before choosing the matroid. With probability $1-o(1)$ a uniform labelled matroid has a \Va{} minor in which $e_n$ belongs to a degree-three pair. For a uniform rooted isomorphism class, the same assertion holds for the root.
\end{introthm}

A rooted class is an isomorphism class with one distinguished element. Theorems~\ref{thm:main} and~\ref{thm:unlab} give the fixed-label and rooted assertions, respectively. We make no simultaneous assertion for all points.

Theorem~\ref{thm:contiguous} suffices to pass from labels to classes for minor containment. To estimate $u(n)$ we also eliminate the single-transposition case of~\cite{Sym}.

\Needspace{8\baselineskip}
\pdfbookmark[3]{Theorem 1.\number\numexpr\value{theorem}+1\relax\space Asymmetry}{outline.asymmetry}
\begin{introthm}[{\hyperref[thm:rigidity]{Asymmetry}}]\label{intro:asymmetry}
Almost all labelled and almost all unlabelled matroids are asymmetric. For all sufficiently large $n$,
\[
 \#\bigl\{M\text{ a matroid on }[n]\text{ with }\lvert\operatorname{Aut}(M)\rvert>1\bigr\}
       \le m(n)^{1-2^{-16}}.
\]
Furthermore, $u(n)\sim m(n)/n!$.
\end{introthm}

Theorem~\ref{thm:rigidity} and Corollary~\ref{cor:strong} thus settle Conjecture~1.2 of Mayhew et al.~\cite{MNWW} and Conjecture~4.1 of Pendavingh and van der Pol~\cite{Sym}.

\Needspace{5\baselineskip}
\subhead{Further sparse paving minors.}
In a rank-$k$ matroid a \emph{nonbasis} is a dependent $k$-set. The matroid is sparse paving precisely when no two nonbases differ by a single exchange. We consider both the population of all matroids and the population of sparse paving matroids.

\Needspace{10\baselineskip}
\pdfbookmark[3]{Theorem 1.\number\numexpr\value{theorem}+1\relax\space Sparse paving minors}{outline.families}
\begin{introthm}[{\hyperref[thm:summary]{Sparse paving minors}}]\label{intro:families}
Let $H$ be a fixed sparse paving matroid satisfying at least one of the following conditions.
\begin{enumerate}
\item $H$ has at most four nonbases.
\item $H$ has rank or corank three and at most five nonbases.
\item $H$ or its dual satisfies the ordering condition of Proposition~\ref{prop:grow}, the block construction of Proposition~\ref{prop:pairs} or the shadow condition of Theorem~\ref{thm:family}.
\end{enumerate}
In each of the two populations, almost all labelled and almost all unlabelled matroids contain $H$ as a minor.
\end{introthm}

Theorem~\ref{thm:summary} collects the three cases. The third allows arbitrarily many nonbases. For example, extend each edge of a fixed four-colourable simple graph to a triple by a distinct new point. Take these as the nonbases in rank three, optionally adding a triple meeting each in at most one point. Add isolated labels if needed to leave at least one triple as a basis (Corollary~\ref{cor:rank3}).

\Needspace{6\baselineskip}
Van der Pol~\cite{wheel} proved that almost all labelled matroids in either population contain the rank-three wheel or the rank-three whirl as a minor. The first condition lets us require both.

\pdfbookmark[3]{Corollary 1.\number\numexpr\value{theorem}+1\relax\space Wheel and whirl}{outline.wheel}
\begin{introcor}[{\hyperref[cor:four]{Wheel and whirl}}]\label{intro:wheel}
In each population, almost all labelled and almost all unlabelled matroids contain \emph{both} the rank-three wheel $M(K_4)$ and the rank-three whirl $\mathcal W^3$ as minors.
\end{introcor}

The wheel has four nonbases and the whirl has three. Apply Corollary~\ref{cor:four} and Theorem~\ref{thm:summary} to each and take a union bound.

We also count the ways to realize a prescribed point. For a rank-$r$ host and a rank-$k$ target $H$, a \emph{test} specifies an $(r-k)$-set $T$ to contract and an injection $f$ of $H$ into the remaining points. It succeeds if $T\cup f(S)$ is a basis for every basis $S$ of $H$ and an isolated nonbasis for every nonbasis $S$ of $H$. Here \emph{isolated} means that every single exchange gives a basis. Distinct tests may give the same minor.

\Needspace{7\baselineskip}
\pdfbookmark[3]{Theorem 1.\number\numexpr\value{theorem}+1\relax\space A prescribed role}{outline.roles}
\begin{introthm}[{\hyperref[thm:many]{A prescribed role}}]\label{intro:roles}
Fix a nonempty target $H$ as in the sparse paving minor theorem, an element $i$ of $H$ and $0<\lambda<1-(\log_2 5)/4$. In either population, fix $e_n\in[n]$ before sampling a labelled matroid. With probability $1-o(1)$ at least $2^{\lambda n}$ successful tests map $i$ to $e_n$. The same bound holds for the root of a uniform rooted class in either population.
\end{introthm}

This follows from Theorems~\ref{thm:many} and~\ref{thm:summary}. Theorems~\ref{intro:families} and~\ref{intro:roles} partially resolve Conjecture~1.7 of Mayhew et al.~\cite{MNWW} and Conjecture~8.3.1 of van der Pol~\cite{PolThesis}. The general conjecture and its Fano case remain open.

Under either restriction on sums of labels in Section~\ref{sec:window}, with probability $1-o(1)$ every sparse paving target on at most $\lfloor(\log_2\log_2 n)/4\rfloor$ elements occurs as a minor. Each target element can be mapped to each host point, with a separate display for each choice (Theorem~\ref{thm:window} and Corollary~\ref{cor:growing}). Neither restriction is known to hold for almost all matroids.

\Needspace{11\baselineskip}
\subsubsection*{Applications to matroid representations and information theory}

Let $\mathcal C$ be a minor-closed class excluding a fixed matroid $H$. Whenever the probability of an $H$-minor tends to one, the probability of membership in $\mathcal C$ tends to zero (Corollary~\ref{cor:excluded}). Algebraic and multilinear representability pass to minors, and both exclude $V_8$~\cite{Ingleton1971,IngletonMain,NelsonPol}.

\pdfbookmark[3]{Corollary 1.\number\numexpr\value{theorem}+1\relax\space Representability}{outline.representation}
\begin{introcor}[{\hyperref[add:algebraic]{Representability}}]\label{intro:representation}
Under both the labelled and the unlabelled laws, the proportion of matroids algebraic over some field tends to zero, as does the proportion admitting a multilinear representation over some field.
\end{introcor}

Corollaries~\ref{add:algebraic} and~\ref{cor:multilinear} give these assertions. For a finite set $E$, let $\mathcal E_E$ be the closure of the set of functions $S\mapsto H((Z_i)_{i\in S})$ for jointly distributed finite-valued random variables $(Z_i)_{i\in E}$.

\Needspace{7\baselineskip}
\pdfbookmark[3]{Corollary 1.\number\numexpr\value{theorem}+1\relax\space Distance from the almost-entropic cone}{outline.distance}
\begin{introcor}[{\hyperref[cor:ae]{Distance from the almost-entropic cone}}]\label{intro:distance}
Let $M$ be a uniformly chosen labelled or unlabelled $n$-element matroid, with ground set $E$. With probability tending to one as $n\to\infty$, its unnormalized rank function satisfies
\[
       \inf_{h\in\mathcal E_E}\ \max_{S\subseteq E}\,
              \bigl\lvert \rk_M(S)-h(S)\bigr\rvert \ \ge\ \frac{1}{22}.
\]
\end{introcor}

Proposition~\ref{prop:gap} gives the separation for every matroid containing a \Va{} minor. Corollary~\ref{cor:ae} applies it under both laws. The subset witnessing the error can depend on $h$.

\Needspace{12\baselineskip}
\subsubsection*{Applications to secret sharing}

Write $P_{n-1}$ for the number of distinct matroid ports on a given set of $n-1$ parties and $\bar P_{n-1}$ for the number of their isomorphism classes under party relabelling.

\Needspace{7\baselineskip}
\pdfbookmark[3]{Theorem 1.\number\numexpr\value{theorem}+1\relax\space Enumeration of matroid ports}{outline.ports}
\begin{introthm}[{\hyperref[thm:portsun]{Enumeration of matroid ports}}]\label{intro:ports}
The numbers of distinct ports satisfy
\[
 P_{n-1}\sim m(n),\qquad
 \bar P_{n-1}\sim \frac{m(n)}{(n-1)!}\sim n\,u(n).
\]
For every property invariant under party relabelling, its probabilities under the uniform law on distinct labelled ports and the uniform law on their classes differ by $o(1)$, uniformly over such properties.
\end{introthm}

This follows from Theorem~\ref{thm:portsun} and Corollary~\ref{cor:strong}. For almost every matroid, different dealers give nonisomorphic ports. Under both laws almost all distinct ports are asymmetric (Corollaries~\ref{cor:dealers} and~\ref{cor:portaut}).

Our lower bounds hold under both laws. In a multilinear scheme over a finite field $F$, the secret consists of $k>0$ field elements and party $i$ receives $l_i$ field elements given by a linear map $Y_i$ of the secret and independent uniform randomness.

\Needspace{8\baselineskip}
\pdfbookmark[3]{Theorem 1.\number\numexpr\value{theorem}+1\relax\space Two shares in a multilinear scheme}{outline.weighted}
\begin{introthm}[{\hyperref[thm:port]{Two shares in a multilinear scheme}}]\label{intro:weighted}
For almost every distinct matroid port there are two distinct parties $x,a$ such that every perfect multilinear scheme for the port satisfies
\[
              4k\le 2\rk Y_x+\rk Y_a .
\]
The pair is fixed before the field, dimensions and scheme are chosen. In particular, both $\max_i\rk Y_i/k$ and $\max_i l_i/k$ are at least $4/3$.
\end{introthm}

The optimal linear information ratio $4/3$ was known for both \Va{} ports~\cite{FKMP,MartiPadro}. We use Lemma~\ref{lem:port} to constrain two specific parties in a larger port. In fact, Theorems~\ref{thm:port} and~\ref{thm:portsun} give $4\dim V_e\le2\dim V_x+\dim V_a$ for the same pair in every realization of the port tests~\eqref{eq:tests} by subspaces of a finite-dimensional space over a finite field, with $\dim V_e>0$.

\Needspace{10\baselineskip}
\pdfbookmark[3]{Corollary 1.\number\numexpr\value{theorem}+1\relax\space Unrestricted perfect secret sharing}{outline.unrestricted}
\begin{introcor}[{\hyperref[add:unrestricted]{Unrestricted perfect secret sharing}}]\label{intro:unrestricted}
For almost every distinct matroid port, every perfect secret-sharing scheme with finite alphabets has information ratio at least $561/491$. In the entropy convention and the alphabet convention, respectively, the bounds are
\[
 \max_i\frac{H(Y_i)}{H(K)}\ge\frac{561}{491}
 \quad\text{and}\quad
 \max_i\frac{\log|\mathcal Y_i|}{\log|\mathcal K|}\ge\frac{561}{491},
\]
where $K$ is the secret, $Y_i$ is the share of party $i$ and $\mathcal K,\mathcal Y_i$ are their alphabets. We require $H(K)>0$ in the first convention and $|\mathcal K|\ge2$ in the second.
\end{introcor}

Here the party with the largest share may depend on the scheme. The constant is due to G\"urp{\i}nar and Romashchenko~\cite[Theorem~2]{GurpinarRomashchenko} for the \Va{} port with two minimal qualified triples. Corollary~\ref{add:unrestricted} transfers the bound by applying Theorem~\ref{thm:main} to the dual matroid. Corollary~\ref{cor:ports} gives the general transfer of multilinear lower bounds for the sparse paving targets above with a nonloop dealer.

\subhead{Statistical schemes.}
The same minor gives a bound in the presence of errors. For a uniform secret on $q\ge2$ symbols and finite shares, suppose that for each unqualified set the views at any two secrets have total variation distance at most $\varepsilon$, and that each qualified set has average reconstruction error at most $r\le1/2$. Both ratios are then at least $(561/491)(1-\varepsilon-h_2(r))$, where $h_2$ is binary entropy. Corollary~\ref{cor:stat} gives the sharper bound in terms of $q$. Theorem~\ref{thm:robust} allows an arbitrary prior of positive entropy when both errors are measured by entropy.

\subsection{Our techniques}\label{sec:overview}
\subhead{The \Va{} example.}
Group eight elements into pairs $X,A,B,C$. Each solid edge on the left of Figure~\ref{fig:pairs} specifies a nonbasis of the rank-four \Va{} matroid, namely the union of its endpoint pairs. In a matroid of rank $r$ we call an $r$-set a \emph{position}. Choose a set $T$ of $r-4$ other elements to contract. We test the $70$ sets obtained by adjoining four of the eight elements to $T$. Writing unions by juxtaposition, we want $TXA,TXB,TXC,TAB,TBC$ to be nonbases and the other $65$ sets, including $TAC$, to be bases.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[scale=.9,every node/.style={font=\small}]
\foreach \offset in {0,6}{
\begin{scope}[xshift=\offset cm]
\coordinate (X) at (0,0); \coordinate (A) at (1.8,1.02);
\coordinate (B) at (3.6,0); \coordinate (C) at (1.8,-1.02);
\draw[very thick,ink] (X)--(A)--(B)--(C)--cycle;
\ifnum\offset=0 \draw[very thick,ink] (X)--(B); \draw[dashed,accent] (A)--(C);
\else \draw[very thick,ink] (A)--(C); \draw[dashed,accent] (X)--(B);\fi
\foreach \vertex in {X,A,B,C}{\node[draw=ink,circle,fill=white,inner sep=2.2pt] at (\vertex) {$\vertex$};}
\end{scope}}
\node at (1.8,-1.67) {Three triples at the dealer};
\node at (7.8,-1.67) {Two triples at the dealer};
\end{tikzpicture}
\caption{The five nonbases before and after complementing in the eight retained points. The dealer is in $X$. A dashed edge represents a basis.}\label{fig:pairs}
\end{figure}

The five nonbases may force a sixth. Take as nonbases all $r$-sets with a given sum of labels modulo an odd $n$ \cite[Lemma~22]{PvdPMinor}. If $TXA$ and $TXB$ have the same sum, so do $A$ and $B$, and hence $TBC$ and $TAC$. Even finding exactly five nonbases among the six unions, as in the characterization of Ingleton violations for sparse paving matroids \cite[Corollary~3.2]{NelsonPol}, leaves $64$ sets to check.

We require the five nonbases to be isolated, i.e., every single exchange gives a basis. Let $W$ be the family of isolated nonbases. We first seek just four of the five in $W$. For $w\in W$, join a pair in $w$ to a pair outside $w$ if exchanging them gives another member of $W$. Consider a path $X,A,B,C$ in this bipartite graph, with $X,B$ inside $w$. The four pairs are disjoint by isolation. With $w=TXB$, the three exchanges give $TAB,TXA,TXC$. Exchanging $X$ for $C$ would give $TBC$.

In a dense exchange graph we can build many paths one vertex at a time. Closing a path requires an edge between two vertices already chosen. A four-cycle gives all five nonbases. In the absence of four-cycles, for fixed endpoints $X,C$ each choice of $A$ determines $B$, the unique common neighbour of $A$ and $C$. Thus we have many places to insert the fifth nonbasis.

\subhead{Counting by reversible changes.}
Completing the pattern and removing unwanted nonbases gives a minor in a modified matroid. We count typical matroids in which no test succeeds. If each admits at least $a$ changes and each output comes from at most $b$ choices of a matroid and a change, double counting bounds the fraction of these exceptional matroids by $b/a$. The failure of all tests helps us locate the change, since every success in the output must be near it.

Declaring a nonbasis to be a basis can leave the new basis without a valid exchange. Join two nonbases if they differ by one exchange. By Pendavingh and van der Pol \cite[Lemma~1.2]{PvdP} we may remove entire components. We remove those meeting the $70$ sets and, if we need to insert $TBC$, those meeting its neighbourhood. We can now insert just the five desired nonbases, all isolated.

One component could extend far beyond the test. To see why this is rare, we replace a marked large component in many ways, keeping only pairwise nonadjacent members. The survivors help identify the component, since every surviving neighbour of a known member belongs to it. We divide each input's weight equally among its replacements and bound the weight reaching each output for fixed size and mark. This lets us avoid large components. We describe the smaller ones by cliques.

The most expensive part of reversing a change is to identify the erased members of $W$. Each known member of $W$ rules out all its neighbours. We exploit this by asking about membership in $W$ in an order determined by the preceding answers, as in the deterministic scans of \cite{KleitmanWinston,BPvdP,PvdP}. The output supplies all answers outside the cleared region. To replay the scan we need only list the positive answers inside the region. We then record the choices left undecided.

Typically $r$ is close to $n/2$ and $|W|$ is of order $N/n$, where $N=\binom nr$ \cite{PvdP}. Counting pairs of members of $W$ in a common $(r+2)$-set gives many dense exchange graphs and hence $2^{n-o(n)}$ possible changes. For hosts satisfying our component estimates we exclude $o(N)$ insertion positions. At the remaining positions the scan leaves at most $r+o(n)$ bits undecided in the cleared region, and the other records cost $o(n)$ bits. Thus we can undo the change with $n/2+o(n)$ bits, making $b/a$ exponentially small.

\subhead{Other sparse paving minors.}
We again seek all but at most one required nonbasis in $W$. The \Va{} paths in the four-cycle-free case give $\Omega(N)$ possible insertions, so discarding $o(N)$ positions leaves plenty of choices. For other targets many partial configurations may call for the same insertion. Our lower bound on the number of positions drops to order $N/n$, so all of them might be exceptional.

We can afford a longer description if it works at more positions. We encode the erased neighbours of the new nonbasis together. Each such neighbour in $W$ specifies a pair consisting of the element removed and the element added. Two pairs cannot agree in either coordinate, since the corresponding sets would differ by a single exchange. Thus the pairs form a matching.

The members of $W$ outside this neighbourhood rule out any pair that would create an adjacency. An extra available pair joining two matched elements would give a set with just two neighbours in $W$. We show that such sets are rare. After listing a few exceptions, we are left with an \emph{induced matching}, meaning that no extra pair joins two matched elements. We bound the number of such matchings by $5^{n/4}$. The cost rises to $(\log_2 5)n/4+o(n)$ bits, still well below $n$, and the exceptional set shrinks to $o(N/n)$.

Under the \emph{ordering} condition of Section~\ref{sec:families}, the previously placed part of a new nonbasis lies in one earlier nonbasis. Pruning sets with few extensions leaves many ways to complete it. In the \emph{block} construction two exchanges removing disjoint blocks and inserting the same block give the three unions of a triangle. We then attach further blocks, reserving a possible extra union for insertion.

For the \emph{shadow} condition we use private elements as in Critchlow \cite[Definition~5.3]{Crit}. In rank three, remove one unshared point from each retained triple. Embed the remaining pairs in the graph of pairs admitting a completion. Isolation makes the completion unique. Triangle removal \cite{RuzsaSzemeredi,CF} and vertex duplication give enough copies of any fixed four-colourable graph to avoid collisions.

\subhead{Prescribing a role.}
Restrict the displayed labels to a set $D$ of small fixed positive density, leaving $T$ unrestricted. The saving lets us specify a new success among exponentially many old ones and still take a union bound over all such $D$. With high probability every $D$ then supports exponentially many successful tests. If $|D|$ labels each played a given role too seldom, taking them as $D$ would contradict this bound. By symmetry the failure probability for a prescribed label tends to zero, since the density can be arbitrarily small.

\subhead{Asymmetry.}
Pendavingh and van der Pol \cite{Sym} reduced labelled asymmetry to groups generated by one transposition. If it interchanges $e,f$, no member of $W$ contains exactly one of them, since its image would be adjacent to it. This suggests inserting sets containing $e$ but not $f$ \cite[Lemma~3.6]{Sym}. The difficulty is recording which neighbours we erase.

We first count invariant families $W$ of pairwise nonadjacent sets, ignoring the other components. At almost every insertion position the scan leaves at most one possible conflict in each of two cliques. Erasing them preserves the scan and has at most four preimages. Thus on average a positive fraction of the positions are already free. We can insert any subset of a large pairwise nonadjacent family of free positions and recognize the insertions by their intersection with $\{e,f\}$. The saving survives the count of the other components and even multiplication by $n!$. Hence symmetric matroids contribute negligibly when we weight labelled matroids by their numbers of automorphisms to sample classes uniformly.

\subhead{From minor ranks to host ranks.}
For the distance bound in Corollary~\ref{intro:distance}, the key observation is that contraction subtracts the same rank from each term. For entropy functions the analogous operation is conditioning. In the Zhang--Yeung inequality the coefficients of the joint entropies sum to zero. The common subtraction therefore cancels, and the violation on eight elements gives an inequality on the original coordinates of the host. The sum of the absolute coefficients controls the effect of perturbing all these coordinates at once.

\subhead{Secret sharing.}
A minor can lose the dealer or put it in the wrong role. The display on the left of Figure~\ref{fig:pairs} fixes the two parties in our multilinear inequality before we choose a scheme. For the bound of G\"urp{\i}nar and Romashchenko \cite{GurpinarRomashchenko} we need the two-triple port on the right. Applying the minor theorem to the dual host and dualizing the minor puts the same dealer in this role.

Adjoining the contracted parties to each coalition gives the qualification rule of the smaller port \cite{MartiPadro}. In both \Va{} ports the empty set is unqualified, so the contracted parties form an unqualified coalition in the host. In a multilinear scheme, quotienting by their share spaces thus preserves the secret dimension. For unrestricted perfect schemes, conditioning all entropies on their joint view preserves the secret entropy. Neither operation increases share costs, so the lower bound passes to the original scheme.

With errors, fixing the contracted shares may disclose the secret on some outcomes. We keep the entire conditional entropy table. The gap is the least uncertainty left to an unqualified set minus the greatest left to a qualified set. If it is nonpositive, the bound is trivial. For a positive gap we change the secret increments to the gap or zero according to qualification, simultaneously in three copies, preserving the identities used for the perfect bound.

For counting ports, the essential observation is that a port determines all circuits through the dealer, and hence any connected presentation by Lehman's theorem \cite{Lehman1964}. Almost all labelled matroids are connected \cite{LOSW}. Thus disconnected presentations contribute few additional ports. Moreover, an isomorphism of ports of a connected matroid extends to an automorphism taking one dealer to the other. This brings the asymmetry theorem into the count.

\subsection{Organization of the paper}\label{sec:organization}
\guideref{Section}{sec:pre} introduces the preliminaries. \guideref{Sections}{sec:port}--\ref{sec:vamos} establish the \Va{}-minor and asymmetry theorems using a common framework of counting and local modifications. \guideref{Sections}{sec:local}--\ref{sec:limits} extend the minor theorem to further families of sparse paving matroids and discuss the limits of the method. \guideref{Section}{sec:consequences} treats matroid representations and the entropy region, and \guideref{Section}{sec:ports} treats secret sharing. \guideref{Section}{sec:questions} presents open questions.

Readers primarily interested in the applications may proceed directly to \guideref{Sections}{sec:consequences}--\ref{sec:ports} after reading the relevant preliminaries and the statements of the main structural theorems.

\section{Preliminaries}\label{sec:pre}

We recall the matroid terminology, describe the tests used to find minors and specify the sampling laws. We then give the secret-sharing preliminaries needed in Sections~\ref{sec:port} and~\ref{sec:ports}.

Write $[n]=\{0,\ldots,n-1\}$. Juxtaposition denotes union, and $S+x$ and $S-x$ denote adjoining and removing a point or a set. Logarithms are binary unless indicated otherwise. Constants may depend on the fixed target and on explicitly fixed parameters.

\subsection{Matroids and representations}\label{sec:basic}

We use standard matroid terminology \cite{Oxley2011}. All ground sets are finite.

\begin{definition}[Matroids and rank]\label{def:matroid}
A matroid $M$ on $E$ is specified by a nonempty family of $r$-subsets of $E$, called \emph{bases}, satisfying basis exchange. For any bases $B,B'$ and any $i\in B\setminus B'$ there is a $j\in B'\setminus B$ such that $B-i+j$ is a basis. A set is independent if it is contained in a basis. The \emph{rank} $\rk_M(S)$ is the maximum size of an independent subset of $S$, equivalently $\max_B |S\cap B|$ over the bases $B$. We write $r=\rk_M(E)$ and omit the subscript when $M$ is clear.
\end{definition}

Rank is monotone and submodular. The closure of $S$ is $\cl_M(S)=\{i\in E:\rk_M(S+i)=\rk_M(S)\}$. A flat equals its closure, a hyperplane is a flat of rank $r-1$, and a circuit is a minimal dependent set. A loop belongs to no basis and a coloop to every basis. We call $M$ connected if $\rk_M(S)+\rk_M(E\setminus S)>r$ for each nonempty proper subset $S$ of $E$.

\begin{definition}[Duality and minors]\label{def:dual}
The bases of the \emph{dual} $M^*$ are the complements of the bases of $M$. A cocircuit of $M$ is a circuit of $M^*$. The girth and cogirth are the minimum sizes of a circuit and a cocircuit, respectively, with minimum $\infty$ for an empty family. A \emph{minor} of $M$ is obtained by contracting a set $T$ and restricting to a subset of $E\setminus T$. Restriction preserves ranks on retained sets.
\end{definition}

We use the rank formulas
\[
 \rk_{M^*}(S)=|S|+\rk_M(E\setminus S)-r,\qquad
 \rk_{M/T}(S)=\rk_M(TS)-\rk_M(T),
\]
where the second formula applies to $S\subseteq E\setminus T$, even if $T$ is dependent.

\begin{definition}[Representations {\cite[Section~2]{BBFP}}]\label{def:rep}
Let $F$ be any field. A matroid $M$ is \emph{algebraic over $F$} if there are elements $(a_i)_{i\in E}$ of a field extension of $F$ such that
\[
 \rk_M(S)=\operatorname{trdeg}_F F(a_i:i\in S)\qquad(S\subseteq E).
\]
A \emph{multilinear representation} of $M$ over $F$ consists of a positive integer $k$ and subspaces $(V_i)_{i\in E}$ of a common finite-dimensional $F$-space such that, writing $V_S=\sum_{i\in S}V_i$,
\[
                   \dim V_S=k\,\rk_M(S)\qquad(S\subseteq E).
\]
\end{definition}

\subsection{Nonbases and their components}\label{sec:host}

For a matroid of rank $r$ on $[n]$ we list the $r$-sets missing from its family of bases. We describe when this list can be changed locally.

\begin{definition}[Positions and components]\label{def:component}
We call an $r$-set a \emph{position} and a dependent $r$-set a \emph{nonbasis}. In the Johnson graph $J(n,r)$ two positions are adjacent if they differ by one exchange. A \emph{stable set} contains no adjacent pair. The \emph{components} of the nonbasis family are the connected components of the graph induced by the nonbases. We write this family as $U\dot\cup W$, where $W$ consists of the isolated nonbases and $U$ is the union of the other components.
\end{definition}

The distance between positions $S,T$ is $|S\setminus T|=|S\triangle T|/2$. We indicate explicitly when we count individual label changes. Write $\nb[v]$ for the closed neighbourhood of $v$ and $\nb[A]$ for the union of these neighbourhoods over $v\in A$.

A matroid is \emph{paving} if every circuit has size at least its rank, and \emph{sparse paving} if both it and its dual are paving. We recall two standard descriptions \cite[Section~1]{PvdP}.

\begin{lemma}[Isolated nonbases and sparse paving matroids]\label{lem:isolated}
A nonbasis is isolated if and only if it is a circuit-hyperplane. A matroid is sparse paving if and only if its nonbases form a stable set, i.e., $U=\varnothing$.
\end{lemma}
\begin{proof}
If $X$ is isolated, every exchange out of $X$ gives a basis. Thus every proper subset of $X$ is independent and adding any outside point raises its rank. Conversely, removing a point from a circuit-hyperplane gives a basis of the hyperplane, which any outside point extends to a basis of the matroid.

Suppose $0<r<n$. Two adjacent nonbases either have a dependent intersection or have an independent intersection whose closure contains their union. The former gives a circuit of size less than $r$. In the latter case the closure is a hyperplane of size at least $r+1$, so its complement is a cocircuit of size less than $n-r$. Conversely, a circuit of size less than $r$ can be extended to an $(r-1)$-set, and any two distinct one-point extensions are adjacent nonbases. The dual argument uses complements. At ranks $0$ and $n$ the nonbasis family is empty and the assertion is immediate.
\end{proof}

\begin{lemma}[Component lemma, Pendavingh and van der Pol {\cite[Lemma~1.2]{PvdP}}]\label{lem:legality}
Let $0\le r\le n$ and let $\mathcal K$ be a proper subfamily of the $r$-sets of $[n]$. Then $\mathcal K$ is the family of nonbases of a rank-$r$ matroid if and only if each Johnson component of $\mathcal K$, taken alone, is such a family.
\end{lemma}
\begin{proof}
Suppose that each component alone is a valid nonbasis family. If exchange fails for $B,B'\notin\mathcal K$ at $i\in B\setminus B'$, all the sets $B-i+j$ with $j\in B'\setminus B$ belong to $\mathcal K$. They form a clique, so the same exchange fails with just one component present.

Conversely, let $\mathcal K$ be the nonbasis family of $M$ and let $K$ be one component. If exchange fails for the complement of $K$, take $r$-sets $B,B'\notin K$ and $i\in B\setminus B'$ such that $B-i+j\in K$ for every $j\in B'\setminus B$. Since $B$ is adjacent to one of these sets, it must be a basis of $M$. The hyperplane $\cl_M(B-i)$ contains $B'$ and every $B-i+j$ above. Its $r$-subsets are connected by exchanges and are all nonbases of $M$. Hence $B'\in K$, a contradiction.
\end{proof}

We may therefore remove entire components. For $0<r<n$, excluding any one position leaves a nonempty family satisfying exchange. Hence every stable family is a valid nonbasis family at such a rank. We may also insert a stable set disjoint from and nonadjacent to the retained nonbases.

\begin{definition}[Typical hosts]\label{def:typical}
For $n\ge1$ put
\[
 L=\log n,\qquad g=\lfloor L/4\rfloor,\qquad N=\binom nr,\qquad t_0=\lceil nL^2\rceil .
\]
A host is \emph{typical} if
\begin{equation}\label{typical}
 |r-n/2|\le\sqrt n,\qquad
 \text{girth and cogirth}\ge g,\qquad |W|\ge N/(5n).
\end{equation}
The first condition defines the \emph{central} ranks. A component of size $2\le t<t_0$ is \emph{short}. A position in a component of size at least $t_0$ is \emph{large}.
\end{definition}

The middle condition in \eqref{typical} means that every set of fewer than $g$ points is contained in some basis and disjoint from some basis. For any host of central rank, stability of $W$ gives $|W|=O(N/n)$ by counting the distinct $(r-1)$-subsets of its members. Section~\ref{sec:records} and Appendix~\ref{sec:typical} establish joint typicality under the full labelled law.

\subsection{Minor displays and successful tests}\label{sec:tests}

We distinguish the minor we want from the more restrictive configuration we count. Let $M$ have rank $r$ on $E$ and let the target $H$ have rank $k$ on $[m]$.

\begin{definition}[Minor display]\label{def:display}
A \emph{display} of $H$ in $M$ consists of a contraction set $T\subseteq E$ and an injection $\phi:[m]\to E\setminus T$ such that
\[
             \rk_M(T\cup\phi(S))=\rk_M(T)+\rk_H(S)
                   \qquad(S\subseteq[m]).
\]
Thus the restriction of $M/T$ to $\phi([m])$ is a copy of $H$. The set $T$ need not be independent.
\end{definition}

\begin{definition}[Successful test]\label{def:test}
Let $H$ be sparse paving with nonbasis family $\mathcal H$ of size $h$. A \emph{test} is a pair $(T,\phi)$ with $T\subseteq E$, $|T|=r-k$ and $\phi:[m]\to E\setminus T$ injective. We call $T$ the \emph{core} and the sets $T\cup\phi(X)$ for $|X|=k$ the \emph{seats}. The test \emph{succeeds} if each seat is an isolated nonbasis of $M$ when $X\in\mathcal H$ and a basis of $M$ otherwise.
\end{definition}

To restrict the displayed labels to $D\subseteq E$ we require $\phi([m])\subseteq D$ and impose no such restriction on $T$. To prescribe the role $i\in[m]$ for a host label $e$, we require $\phi(i)=e$.

\begin{lemma}[From a test to a display]\label{lem:test-display}
Every successful test gives a display with independent core.
\end{lemma}
\begin{proof}
For any basis $X$ of $H$, the set $T\cup\phi(X)$ is a basis of $M$. Thus $T$ is independent and the restriction of $M/T$ to the displayed labels has rank $k$. Its bases are precisely the images of the bases of $H$. Maximizing the intersection with a basis gives the rank identity of Definition~\ref{def:display} for every subset.
\end{proof}

The isolation requirement is used when we count and modify tests. The preceding proof only uses which seats are bases.
\subsection{Sampling laws}\label{sec:laws}

\begin{definition}[Automorphisms and roots]\label{def:automorphism}
An isomorphism of matroids is a bijection of their ground sets that carries one family of bases onto the other. An \emph{automorphism} is an isomorphism from a matroid to itself. We write $\operatorname{Aut}(M)$ for the automorphism group of $M$ and call $M$ \emph{asymmetric} if this group is trivial. A \emph{pointed} or \emph{rooted} matroid $(M,e)$ has a distinguished element $e$. Isomorphisms of pointed matroids must carry one distinguished element to the other.
\end{definition}

Let $m(n,r)$ and $s(n,r)$ count labelled matroids and labelled sparse paving matroids of rank $r$ on $[n]$, respectively. Write $m(n)=\mat(n)$ and $s(n)$ for their sums over ranks. The \emph{labelled law} is uniform on the indicated population, including disconnected hosts. In a prescribed-role assertion we fix a label $e_n\in[n]$ before sampling. We state explicitly when an assertion holds simultaneously for every point.

For a population invariant under a subgroup $H\le S_n$, the \emph{uniform $H$-orbit law} gives equal probability to each orbit under relabelling. We use it for $H$-invariant properties unless otherwise specified. Taking $H=S_n$ gives the uniform law on isomorphism classes, whose number in the full population is $u(n)$. Taking $H$ to be the stabilizer of a point gives the uniform law on rooted classes. Choosing an unlabelled matroid uniformly and then distinguishing a uniform point need not give this law.

\subsection{Matroid ports and access-structure minors}\label{sec:ports-pre}

\begin{definition}[Access structures and ports]\label{def:port}
An \emph{access structure} $\Gamma$ on a finite set $P$ of parties is an upward-closed family of subsets of $P$. Its members are \emph{qualified} or \emph{authorized}. We allow both constant families in our counts. We call $\Gamma$ proper if $\varnothing\notin\Gamma$ and $P\in\Gamma$. A party is essential if removing it from some qualified set destroys qualification.

The \emph{port} of $(M,e)$ has dealer $e$, party set $P=E\setminus\{e\}$ and access structure
\[
        \Gamma_e(M)=\{S\subseteq P:\rk_M(S+e)=\rk_M(S)\}.
\]
\end{definition}

Thus a coalition qualifies if it spans the dealer \cite[Section~3]{F}. Unless otherwise specified, $n$ includes the dealer, leaving $n-1$ parties. Different pointed matroids can present the same port. We count each distinct family on the given party set once. For unlabelled ports we count each isomorphism class once, where a party bijection is an isomorphism if it preserves qualification in both directions.

\begin{definition}[Access-structure minor {\cite{MartiPadro}}]\label{def:access}
Let $\Gamma$ and $\Delta$ have party sets $P$ and $Q$, respectively. We call $\Delta$ a \emph{minor} of $\Gamma$ if there are $T\subseteq P$ and an injection $f:Q\to P\setminus T$ such that
\[
           S\in\Delta\quad\Longleftrightarrow\quad T\cup f(S)\in\Gamma
                    \qquad(S\subseteq Q).
\]
The parties in $T$ are contracted and those outside $T\cup f(Q)$ are deleted.
\end{definition}

\begin{lemma}[Ports of pointed minors]\label{lem:pointed}
Let $(T,\phi)$ display a matroid $H$ on $[m]$ in $M$. If $\phi(x)=e$, then $\Gamma_x(H)$ is a minor of $\Gamma_e(M)$ with contraction set $T$ and party map $f=\phi|_{[m]\setminus\{x\}}$.
\end{lemma}
\begin{proof}
For $S\subseteq[m]\setminus\{x\}$, subtract the display identity for $S$ from that for $S+x$ to obtain
\[
 \rk_H(S+x)-\rk_H(S)
 =\rk_M((T\cup f(S))+e)-\rk_M(T\cup f(S)).
\]
The two sides vanish precisely when the respective coalitions qualify.
\end{proof}

\subsection{Perfect secret sharing}\label{sec:sharing}

We measure shares either by their entropy or by the size of their alphabet. In both cases the secret can be arbitrarily long. See also \cite[Section~2]{F} and \cite[Definitions~2.3--2.5]{F26}.

\begin{definition}[Perfect secret sharing]\label{def:perfect}
Let $K$ be a secret, $Y_i$ the share of party $i\in P$ and $\Gamma$ the access structure. All alphabets are finite. Write $Y_S=(Y_i)_{i\in S}$. In the \emph{entropy convention} we allow any joint distribution with $H(K)>0$. The scheme is perfect for $\Gamma$ if
\[
 H(K\mid Y_S)=0\quad(S\in\Gamma),\qquad
 H(K\mid Y_S)=H(K)\quad(S\notin\Gamma).
\]
Its information ratio is $\max_{i\in P}H(Y_i)/H(K)$.

In the \emph{alphabet convention} the dealer specifies a distribution of the shares for each possible secret in $\mathcal K$, where $|\mathcal K|\ge2$. Each qualified set must recover every secret without error. Each unqualified set must have the same joint view distribution for every secret. The information ratio is $\max_{i\in P}\log|\mathcal Y_i|/\log|\mathcal K|$, where $\mathcal Y_i$ is the share alphabet of party $i$.
\end{definition}

In both conventions we allow arbitrary encoding and reconstruction functions and impose no length bound. We next restrict the sharing maps to be linear.

\begin{definition}[Multilinear schemes]\label{def:multilinear}
Fix a finite field $F$ and integers $k>0$, $d\ge0$ and $l_i\ge0$ for $i\in P$. To share $z\in F^k$ the dealer chooses an independent uniform random tape $t\in F^d$ and gives party $i$ the value $Y_i(z,t)$ of a linear map
\[
                   Y_i:F^k\times F^d\longrightarrow F^{l_i}.
\]
The scheme is \emph{perfect} if equal joint views of a qualified set imply equal secrets, and for every unqualified set each joint view has the same number of tape preimages for every secret. The decoder may be arbitrary. A perfect multilinear scheme is \emph{ideal} in the alphabet convention if $l_i=k$ for every party $i$.
\end{definition}

\Needspace{7\baselineskip}
Write $\Rrank(\Gamma)$ and $\Rlen(\Gamma)$ for the respective infima of
\[
              \max_i\frac{\rk Y_i}{k}\qquad\text{and}\qquad
              \max_i\frac{l_i}{k}
\]
over all perfect multilinear schemes for $\Gamma$, allowing all finite fields, dimensions and maps. The infimum of an empty family is $+\infty$ and the maximum cost over an empty party set is zero. We also write $\rho_{\ML}=\Rlen$.

Ideality concerns the share lengths in a scheme for an access structure. A multilinear representation in Definition~\ref{def:rep} specifies the rank of \emph{every} subset of a particular matroid up to a common factor. For a port we only need to compare the dealer space with the span of each coalition. Given subspaces $V_e,(V_i)_{i\in P}$ of one finite-dimensional space over any field, the two tests are
\begin{equation}\label{eq:tests}
 V_e\subseteq V_S\quad(S\in\Gamma),\qquad
 V_e\cap V_S=\{0\}\quad(S\notin\Gamma).
\end{equation}

\begin{lemma}[Row spaces of a perfect scheme, cf.~{\cite[Lemma~2.6]{F26}}]\label{lem:rows}
In a perfect multilinear scheme for $\Gamma$, take $V_i$ to be the row space of $Y_i$ and $V_e$ the row space of the secret projection $(z,t)\mapsto z$. Then \eqref{eq:tests} holds, $\dim V_e=k$ and $\dim V_i=\rk Y_i$.
\end{lemma}
\begin{proof}
The joint kernel of $S$ is the intersection of the kernels of its share maps. The linear forms vanishing on this kernel form its annihilator $V_S$. If $S$ qualifies, the joint kernel lies in the kernel of the secret projection by comparison with the zero input. Taking annihilators gives $V_e\subseteq V_S$.

If $S$ is unqualified, the zero view occurs for the zero secret and hence for every secret. The joint kernel therefore projects onto $F^k$. Any form in $V_e\cap V_S$ depends only on the secret and vanishes on this kernel, so it is zero. The dimensions follow from the ranks of the maps.
\end{proof}

Mart{\'\i}-Farr{\'e} and Padr{\'o} \cite[Proposition~2.1]{MartiPadro} proved monotonicity under minors. If the empty set is unqualified in the minor, our argument for both costs preserves the secret and all retained share lengths.

\begin{proposition}[Monotonicity under access-structure minors]\label{par:retract}
If $\Delta$ is a minor of $\Gamma$ and $\varnothing\notin\Delta$, then
\[
  \Rrank(\Delta)\le\Rrank(\Gamma),\qquad
  \Rlen(\Delta)\le\Rlen(\Gamma).
\]
\end{proposition}
\begin{proof}
Let $T$ and $f$ witness the minor as in Definition~\ref{def:access}. Since $\varnothing\notin\Delta$, we have $T\notin\Gamma$. Fix a perfect multilinear scheme for $\Gamma$. We will make the view of $T$ identically zero while preserving the secret.

Let $K_0$ be the joint kernel of the maps of $T$. As in the proof of Lemma~\ref{lem:rows}, it projects onto the secret space. Choose a linear section $s:F^k\to K_0$ of this projection. Let $P_0$ be a projection of the tape subspace $\{0\}\times F^d$ onto its intersection with $K_0$. Then
\[
               R(z,t)=s(z)+P_0\big((z,t)-s(z)\big)
\]
is a linear retraction onto $K_0$ preserving the secret. Use $Y_{f(i)}\circ R$ as the share map of party $i$. The old decoder for $T\cup f(S)$ recovers the secret for $S\in\Delta$ using zeros for the shares of $T$.

If $S\notin\Delta$, then $T\cup f(S)$ is unqualified. For any two secrets $z,z'$, its joint kernel contains a vector $(z'-z,u)$, by the same zero-view argument. This vector belongs to $K_0$ and is fixed by $R$. Translation by $u$ therefore bijects the tapes giving any specified new view of $S$ at $z$ with those giving that view at $z'$. This proves exact privacy. The lengths are unchanged and composition cannot increase the ranks. Taking the two infima proves the claim.
\end{proof}

\subsection{Privacy and reconstruction errors}\label{sec:error-model}

We also consider schemes in which an unqualified set may obtain some information and a qualified set may fail to recover the secret. It is useful to measure both errors in the same units as the secret.

\begin{definition}[Entropy errors and statistical sharing]\label{def:stat}
Fix a proper access structure $\Gamma$ on $P$. Use the finite alphabets of Definition~\ref{def:perfect}, of arbitrary sizes, and write $\rho_H$ and $\rho_A$ for the entropy and alphabet ratios defined there. For any joint law with $s=H(K)>0$, put
\[
 \delta_{\rm priv}=\max_{B\notin\Gamma}\frac{I(K;Y_B)}{s},
 \qquad
 \delta_{\rm rec}=\max_{A\in\Gamma}\frac{H(K\mid Y_A)}{s}.
\]
Here $I(K;Y_B)=s-H(K\mid Y_B)$. The secret need not be uniform.

For a \emph{statistical scheme}, the encoder gives a distribution of the shares for each of the $q=|\mathcal K|\ge2$ secrets. We use the uniform distribution on $\mathcal K$. The privacy error is at most $\varepsilon$, $0\le\varepsilon\le1$, if for every $B\notin\Gamma$ and every $k,k'\in\mathcal K$,
\[
 \operatorname{TV}(P_{Y_B\mid K=k},P_{Y_B\mid K=k'})\le\varepsilon,
 \qquad \operatorname{TV}(P,Q)=\max_D|P(D)-Q(D)|=\tfrac12\sum_y|P(y)-Q(y)|.
\]
For each $A\in\Gamma$ there must be a decoder using only $Y_A$ and independent coins whose error probability, including any abort, is at most $r$. This probability is averaged over the uniform secret, the encoding and the decoder coins, separately for each $A$.
\end{definition}

Vaikuntanathan and Vasudevan \cite[Definition~2.9]{VV} use the pairwise privacy condition and require the error bound for each secret, with a deterministic decoder allowed to abort. Such a bound implies our average guarantee. We allow randomized decoding also under the per-secret convention. Privacy is always tested on pairs of secrets, regardless of the convention for reconstruction.

Under the uniform law the denominators of $\rho_H$ and $\rho_A$ agree. Applying $H(Y_i)\le\log|\mathcal Y_i|$ at a party maximizing entropy gives $\rho_H\le\rho_A$, even if a different party has the largest alphabet. We use the declared alphabets, including any unused symbols. For a general prior the two denominators may differ.

\section{The \Va{} matroid and its ports}\label{sec:port}

\subsection{Four pairs and two dealer orbits}\label{sec:pairs}

We keep the four pairs of Figure~\ref{fig:pairs} fixed throughout this section. Write $01$ for $\{0,1\}$, and similarly for other sets. Partition the ground set of the rank-four \Va{} matroid into
\[
                 X=01,\qquad A=23,\qquad B=45,\qquad C=67.
\]
The solid edges on the left of Figure~\ref{fig:pairs} represent the five nonbases
\begin{equation}\label{five}
                     XA,\ XB,\ XC,\ AB,\ BC.
\end{equation}
Each is a circuit-hyperplane. The pairs $X,B$ have degree three and the pairs $A,C$ have degree two. Permutations within a pair and interchanges of pairs of the same degree preserve \eqref{five}. Points in pairs of different degrees lie in different numbers of circuit-hyperplanes. Thus the two orbits of possible dealers are $X\cup B$ and $A\cup C$.

A triple qualifies precisely when adjoining the dealer gives a circuit-hyperplane, since every triple is independent. No smaller set qualifies. Hence the two ports are distinguished by their minimal qualified triples.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Dealer orbit & Representative & Minimal qualified triples & Unqualified four-sets\\
\midrule
$X\cup B$ & $0\in X$ & $123,\ 145,\ 167$ & $AB,\ BC$\\
$A\cup C$ & $2\in A$ & $013,\ 345$ & $XB,\ XC,\ BC$\\
\bottomrule
\end{tabular}
\end{center}
Indeed, a four-set of parties is unqualified precisely when it is a circuit-hyperplane missing the dealer. Every five-set contains a basis, since its four-subsets are pairwise adjacent and the nonbases form a stable set. Thus the table determines both access structures.

We first use the three-triple port. Let $(T,f)$ be a display as in Definition~\ref{def:display}, with the eight labels ordered as above and $f(0)=e$ the host dealer. We can always arrange this when $e$ is in a degree-three pair, by the symmetries of \eqref{five}. The rank gain over $T$ is four on the eight points, and on a four-set it is four precisely when the set is absent from~\eqref{five}. These data specify the minor even when $T$ is dependent. We identify each point with its image under $f$.

\subsection{An inequality for two shares}\label{sec:two-shares}

The next lemma bounds the shares of the dealer's partner $x=f(1)$ and one specified party $a=f(2)$ in $A$. We only require the inclusion and disjointness tests~\eqref{eq:tests} for the host port. In particular, the subspaces need not represent the ranks of the host matroid.

\begin{lemma}[Two shares in a displayed minor]\label{lem:port}
For any display with $X=\{e,x\}$ and $A=\{a,a'\}$, one has $4\dim V_e\le2\dim V_x+\dim V_a$ on the original spaces. The inequality holds over any field for subspaces of a common finite-dimensional space satisfying the port inclusion and disjointness tests.
\end{lemma}

\begin{proof}
Write $k=\dim V_e$. After contracting $T$ we will estimate how much of the dealer space can be recovered in three different ways using the same contribution from $x$.

\medskip\noindent\textit{Step 1. Contraction and preservation of the secret dimension.}
Write $r(S)=\rk_M(T\cup S)-\rk_M(T)$ for the rank in the display. The following are the eight coalitions used in the proof. Qualification of $S$ in the table refers to $T\cup S$ in the host.
\begin{center}
\begin{tabular}{@{}ccc@{\qquad\qquad}ccc@{}}
\toprule
Qualified $S$ & $r(S)$ & $r(S+e)$ & Unqualified $S$ & $r(S)$ & $r(S+e)$\\
\cmidrule(r){1-3}\cmidrule(l){4-6}
$xA$ & 3 & 3 & $AB$  & 3 & 4\\
$xB$ & 3 & 3 & $BC$  & 3 & 4\\
$xC$ & 3 & 3 & $xa'$ & 2 & 3\\
$AC$ & 4 & 4 & $a'C$ & 3 & 4\\
\bottomrule
\end{tabular}
\end{center}
For $J=A,B,C$, the set $exJ$ is a circuit-hyperplane. The set $AC$ is a basis, whereas $AB$ and $BC$ are hyperplanes missing $e$. Finally, $exa'$ and $ea'C$ are independent. This gives all the ranks in the table.

Project the spaces modulo $V_T$. Privacy at $Txa'$ gives $V_e\cap V_T=\{0\}$, so the dealer space still has dimension $k$. For a qualified $S$ the inclusion $V_e\subseteq V_T+V_S$ gives recovery in the quotient. For an unqualified $S$ the equality $V_e\cap(V_T+V_S)=\{0\}$ gives disjointness of the images of $V_e$ and $V_S$. We keep the same notation for the images. Share dimensions can only decrease.

\medskip\noindent\textit{Step 2. A lower bound on the common intersection.}
Privacy at $xa'$ gives $V_e\cap V_x=\{0\}$. Put
\[
 U_0=V_e\oplus V_x,\qquad P_J=U_0\cap V_J\quad(J=A,B,C),\qquad
 P=P_A\cap P_B\cap P_C.
\]
Let $\pi_e$ and $\pi_x$ be the two coordinate projections of $U_0$. Each $P_J$ projects onto $V_e$. Indeed, recovery at $xJ$ allows us to write any $v\in V_e$ as $v=u+w$ with $u\in V_x$ and $w\in V_J$. Then $w=v-u\in P_J$ and $\pi_e(w)=v$.

The other projection $\pi_x$ is injective on $P_A+P_B$, since its kernel there is contained in $V_e\cap(V_A+V_B)=\{0\}$ by privacy at $AB$. Privacy at $BC$ gives the same conclusion on $P_B+P_C$. Writing $d=\dim V_x$, we obtain
\[
 \dim P_B-\dim(P_B\cap P_J)
   =\dim(P_B+P_J)-\dim P_J\le d-k\qquad(J=A,C).
\]
Thus intersecting $P_B$ with both $P_A$ and $P_C$ costs at most $2(d-k)$ dimensions. Since $\pi_e(P_B)=V_e$, its image loses at most that many dimensions as well. Hence
\[
                     \dim\pi_e(P)\ge k-2(d-k)=3k-2d .
\]

\medskip\noindent\textit{Step 3. An upper bound and the weighted inequality.}
We now use that $a'C$ is unqualified whereas $AC$ qualifies. Let $q$ be the quotient map modulo $V_{a'}$. If $v\in P\cap V_{a'}$, then $\pi_e(v)=v-\pi_x(v)$ belongs to $V_e\cap(V_{a'}+V_x)=\{0\}$ by privacy at $xa'$. Thus $P\cap V_{a'}\subseteq V_x$ and
\[
 \dim\pi_e(P)\le\dim P-\dim(P\cap V_{a'})=\dim q(P).
\]
As $P\subseteq V_A\cap V_C$, we have $q(P)\subseteq q(V_a)\cap q(V_C)$. The dimension formula gives
\[
 \dim q(P)\le\dim q(V_a)
       -\bigl(\dim(V_A+V_C)-\dim(V_{a'}+V_C)\bigr).
\]
The difference in parentheses is at least $k$. Recovery at $AC$ gives $V_e\subseteq V_A+V_C$, while privacy at $a'C$ gives $V_e\cap(V_{a'}+V_C)=\{0\}$. Thus $V_A+V_C$ contains the direct sum of $V_e$ and $V_{a'}+V_C$. Combining the two bounds gives
\[
             3k-2d\le\dim\pi_e(P)\le\dim V_a-k.
\]
This proves $4k\le2\dim V_x+\dim V_a$ in the quotient by $V_T$ and hence on the original spaces.
\end{proof}

For the row spaces of a perfect multilinear scheme (Lemma~\ref{lem:rows}), the inequality reads $4k\le2\rk Y_x+\rk Y_a$. Bounding both ranks by the maximum share length recovers the familiar $4/3$ lower bound~\cite{FKMP}. The weighted form gives more information when the share sizes differ. It constrains these two parties even if a third party has a much larger share. The choice of $x$ and $a$ depends only on the display.

\subsection{The port obtained from the dual display}\label{sec:dual}

For the unrestricted bound we need the two-triple port. We keep the dealer in $X$ and apply Theorem~\ref{thm:main} to $M^*$. Suppose the display in $M^*$ contracts $D$, retains a set $R$ of eight points with nonbases~\eqref{five} and deletes the remaining set $T$. In $M$ we contract $T$ and delete $D$. Indeed, for $S\subseteq R$ the dual rank formula gives
\[
 \rk_M(T\cup S)-\rk_M(T)
   = |S|+\rk_{M^*/D}(R\setminus S)-\rk_{M^*/D}(R).
\]
Thus the minor in $M$ is the dual of the one displayed in $M^*$. Complementing the five nonbases within $R$ gives
\[
                       BC,\ AC,\ AB,\ XC,\ XA.
\]
The right-hand diagram in Figure~\ref{fig:pairs} shows the change. The set $XB$ is now a basis and $AC$ a nonbasis. Thus $X$ has degree two and the minimal qualified triples at $e$ are $xA$ and $xC$. We used only matroid duality. This argument requires no assumption about the information ratios of dual access structures.

\Needspace{14\baselineskip}
\phantomsection\label{dual:parties}
\medskip\noindent\textit{Correspondence with the seven-party port.}
Keep $X=01$, $A=23$, $B=45$ and $C=67$. The following table gives the point of the display corresponding to each index of G\"urp{\i}nar and Romashchenko~\cite[Section~V]{GurpinarRomashchenko}, with index $0$ reserved for the secret.
\begin{center}
\begin{tabular}{@{}l*{8}{c}@{}}
\toprule
Index in \cite{GurpinarRomashchenko} & 0 & 1 & 2 & 3 & 4 & 5 & 6 & 7\\
Point in the display & 0 & 1 & 2 & 3 & 6 & 7 & 4 & 5\\
Pair & $X$ & $X$ & $A$ & $A$ & $C$ & $C$ & $B$ & $B$\\
\bottomrule
\end{tabular}
\end{center}
In their indices, $xA$ and $xC$ become $123$ and $145$. The unqualified four-sets $AC,AB,BC$ become $2345,2367,4567$, respectively. All other four-sets avoiding the two triples are minimal qualified sets. As in Section~\ref{sec:pairs}, every five-set contains a basis and no set of size at most two qualifies. This identifies the entire port $\Delta$ with their $V_0$.

G\"urp{\i}nar and Romashchenko~\cite[equation~(6) and Theorem~2]{GurpinarRomashchenko} minimize the maximum share entropy with secret entropy one. Their lower bound of $561/491$ on the information ratio is an upper bound of $491/561$ on the reciprocal rate. In Section~\ref{sec:unrestricted} we apply the bound to the port obtained by contracting $T$.

\section{Counting, transfer and asymmetry}\label{sec:count}

We have two goals. To pass the minor theorem from labelled matroids to isomorphism classes, it suffices to control automorphisms moving at least three points. Outside this exceptional family an automorphism group has order at most two. The resulting comparison of probabilities (Theorem~\ref{thm:contiguous}) applies also when we fix a root.

For asymmetry we must rule out the remaining possibility, a group generated by one transposition. Lemma~\ref{lem:jensen} does this at the level of stable sets. Both arguments use the same passage from stable sets to matroids. We count the possibilities for the isolated nonbases $W$ using symmetry and pay separately for the remaining nonbases $U$. The argument is independent of the minor construction.

\subsection{Counting stable sets by a deterministic scan}\label{sec:transfer}

Write $i_r$ for the number of stable sets of $J(n,r)$, $i_r(\pi)$ for the number fixed setwise by a permutation $\pi$, and $i_r(\le a)$ for the number of size at most $a$. At an interior rank $0<r<n$ we have $i_r=s(n,r)$ by Lemmas~\ref{lem:isolated} and~\ref{lem:legality}. At either extreme there are two stable sets, but only the empty family is a valid family of nonbases.

We measure the cost of describing a stable set in bits. Put
\[
 C_n=\binom n{\lfloor n/2\rfloor},\qquad b_n=C_n/n,\qquad D_n=\log s(n).
\]
The sum of the labels modulo $n$ colours the positions properly. At an interior rank every subset of a largest colour class gives a sparse paving matroid, so $s(n,r)\ge 2^{N/n}$. In particular $D_n\ge b_n$ for $n\ge2$. This is the stable-set lower bound of Knuth~\cite[pp.~399--400]{Knuth1974} with the colouring of Graham and Sloane~\cite[Theorem~1]{GrahamSloane}. See also \cite{MayhewWelsh} and \cite[Theorem~2.3]{PvdP}.

\paragraph{The scan.}\label{sec:replay}
We use the maximum-degree procedure of Kleitman and Winston~\cite[p.~170]{KleitmanWinston} and its refinements~\cite{ABMS,BPvdP,PvdP,Sym}. Start with the full layer and query membership in a stable set $W$ at a vertex of maximum remaining degree. Break ties by a fixed rule depending only on the current domain. A negative answer deletes the queried vertex alone. A positive answer deletes it and all its remaining neighbours, which by stability are absent from $W$. Stop when every remaining degree is below $\sqrt n$.

\begin{auxlemma}[Cost of the scan]\label{aux:scan}
Let $S$ be the set of positive queries and $A$ the remaining domain. Then $S$ determines the run, $W\subseteq S\cup A$, and changing $W$ only on $A$ leaves the run unchanged. Uniformly in $0\le r\le n$ and in the rule for ties,
\[
 |S|=O(C_n/n^{3/2}),\qquad
 |A|\le\biggl(2\binom n{r'+1}+o(C_n)\biggr)/n,\qquad r'=\min(r,n-r).
\]
In particular the unordered set $S$ costs $o(b_n)$ bits.
\end{auxlemma}

\begin{proof}
At each query answer positively exactly at members of $S$. Induction recovers the domain and next query at every step. No survivor was queried, and stability accounts for all unqueried deletions.

For a nonempty family $F$ of positions with average induced degree $d$, count incidences with $(r+1)$-sets. If $h_Y$ counts the members of $F$ in $Y$, then $\sum_Y h_Y=(n-r)|F|$ and $\sum_Y h_Y^2=(n-r+d)|F|$, since each adjacent pair has a unique union. Cauchy--Schwarz gives
\begin{equation}\label{eq:shadowbound}
 |F|(n-r)^2\le\binom n{r+1}(n-r+d).
\end{equation}
Complement the layer if necessary, so $r=r'\le n/2$. For $q=|F|>8C_n/n$ the average degree is at least $n^2q/(4C_n)-n$, hence at least $n^2q/(8C_n)$. While $q$ is in a dyadic range $(q_0/2,q_0]$ above this threshold, each positive query deletes $\Omega(n^2q_0/C_n)$ vertices. Thus there are $O(C_n/n^2)$ positives per range and $O(L)$ ranges. Below the threshold each positive deletes at least $\sqrt n$ vertices, giving at most $8C_n/n^{3/2}$ further positives.

At termination apply \eqref{eq:shadowbound} with $d<\sqrt n$ and $n-r\ge n/2$ to bound $|A|$. Finally, we use the elementary estimate
\[
             \sum_{j=0}^k\binom Mj\le(\mathrm e M/k)^k
             \qquad(1\le k\le M),
\]
obtained by weighting the binomial expansion by $(k/M)^j$. With universe size $C_n$ and $k$ of order $C_n/n^{3/2}$ this gives $O(C_n L/n^{3/2})=o(b_n)$ bits for $S$.
\end{proof}

\begin{auxlemma}[All stable sets and short stable sets]\label{aux:short}
Uniformly in $0\le r\le n$, for all sufficiently large $n$,
\begin{equation}\label{eq:stable}
 \log i_r\le \frac{2\binom n{r'+1}+C_n/100}{n}\le 2.01 b_n .
\end{equation}
For every fixed $0<\kappa<1$, uniformly in $r$,
\begin{equation}\label{eq:short}
 i_r(\le\kappa D_n)\le 2^{(f(\kappa)+o(1))D_n},
 \qquad f(\kappa)=\kappa\log(2\mathrm e/\kappa).
\end{equation}
\end{auxlemma}

\begin{proof}
After recording $S$ we need only one bit per member of $A$. Lemma~\ref{aux:scan} gives \eqref{eq:stable}. For \eqref{eq:short} we use the short-set estimate of \cite[Theorem~2.5, journal version]{Sym} in the range needed here. Put $x=\kappa/2$. Every possible $J=W\cap A$ has $x^{|J|}\ge x^{\kappa D_n}$ when $|W|\le\kappa D_n$. The sum of these weights over all subsets of $A$ is $(1+x)^{|A|}$. Thus, for each record, the number of choices is at most
\[
 x^{-\kappa D_n}\exp(x|A|)
       \le (2\mathrm e/\kappa)^{\kappa D_n}2^{o(D_n)},
\]
since $|A|\le(2+o(1))b_n$ and $b_n\le D_n$. The cost of the record is absorbed in the error.
\end{proof}

We will need the more delicate symmetry estimates only when the layer is large enough for \eqref{eq:stable} to be inconclusive. Call a rank \emph{large} for this count if it is central and $nD_n\le4N$.

\begin{auxlemma}[Ranks outside the large range]\label{aux:rank}
For all sufficiently large $n$, every rank that is not large satisfies $i_r\le 2^{0.9D_n}$.
\end{auxlemma}
\begin{proof}
Outside the central band $N\le 2C_n/5$ eventually. Indeed, for $j\le i=\lfloor n/2\rfloor$, the ratio $\binom ni/\binom nj$ is a product of factors $1+(n-2a-1)/(a+1)$ for $j\le a<i$. Summing the increments gives a lower bound $1+2(i-j)(n-i-j)/n$ on the product. Take $j=r'$. For $r'\ge10n/21$, $\binom n{r'+1}\le1.1N$. For $r'<10n/21$ the same product estimate at $j=r'+1$ gives $\binom n{r'+1}=o(C_n)$. Thus \eqref{eq:stable} gives the claim outside the band. At a central rank failing the size test use $N<nD_n/4$ in the same bound.
\end{proof}

For local changes of a matroid we need the cost relative to the layer being edited. We record the following form of the scan estimate.

\begin{auxlemma}[Replay at a central rank]\label{aux:local}
For every central rank and every stable $W$, the scan of Lemma~\ref{aux:scan} satisfies, uniformly in the rule for ties,
\begin{equation}\label{sizeA}
              W\subseteq S\cup A,\qquad
              |A|=O(N/n),\qquad |S|=O(N/n^{3/2}).
\end{equation}
\end{auxlemma}
\begin{proof}
Counting incidences with $(r-1)$-sets, as in \eqref{eq:shadowbound}, gives average degree at least
\[
               r\big((n-r+1)q/N-1\big)
\]
when $q>0$ positions remain. Above $8N/n$ this is $\Omega(n^2q/N)$ uniformly in the central band. This bounds $|A|$ and gives $O(N/n^2)$ positives in each dyadic range. Below $8N/n$ at most $8N/n^{3/2}$ further positives are possible. The inclusion follows from Lemma~\ref{aux:scan}.
\end{proof}

\subsection{Residual records and typicality}\label{sec:records}

The scan applies directly to $W$. To count a matroid we must also specify $U$. The following device, based on the local covers and transversals of Pendavingh and van der Pol~\cite[Lemmas~2.10, 2.11 and 3.3]{PvdP}, gives two ways of using the same information. A short transversal describes $U$ cheaply. A long transversal gives many different descriptions of the entire matroid, which makes such inputs rare.

\paragraph{The residual record.}
A \emph{reduced} matroid has no loops or coloops. For each reduced input of interior rank we first keep a header describing the decided part of a scan of the nonbases. Set
\[
     l=\lfloor L\rfloor+1,\qquad \zeta_n=57L^2 C_n/n^2=o(D_n).
\]
The first parameter bounds the number of dyadic ranges used in Appendix~\ref{sec:inputs}. The second is our allowance in bits for the header.

More precisely, a residual record assigns to each such input a header from at most $\lfloor 2^{\zeta_n}\rfloor$ possibilities, an integer $t\ge0$, a family $W_0$ and at least $2^t$ distinct choices of a $t$-element family $T$. The header, $t$ and $W_0$ are fixed as $T$ varies. Each $T$ is disjoint from $W_0$ and $T\cup W_0$ is stable. At a given rank the record has two decoding properties.
\begin{enumerate}
\item The header and the stable union $T\cup W_0$ determine the matroid, even without the partition of that union.
\item The header and $T$ alone determine $U$.
\end{enumerate}
Our construction gives two additional properties. The rank is determined by the header, and $W_0\subseteq W$. To see the idea, consider the nonbases that could still be bases in another input with the same header. The isolated ones form $W_0$. Take one representative from each of the $t$ other components of these undecided nonbases to form $T$. Each such component offers at least two choices. The reason a representative suffices is that a decided row and column of the exchange array determine the neighbours of an undecided nonbasis once its status is given. Appendix~\ref{sec:inputs} proves this propagation rule, constructs the header and checks both decoders.

\paragraph{Choosing the threshold.}
We follow the cutoff argument of \cite[proofs of Lemmas~3.5--3.6]{PvdP}. For the symmetry proof we set the cutoff at a small \emph{fixed} fraction of $D_n$. This leaves a power saving even after counting the possibilities for $U$.

\begin{lemma}[Changing the threshold]\label{lem:threshold}
For every fixed $0<\kappa<1$ and $\varepsilon>0$, for all sufficiently large $n$, every residual record on the reduced interior inputs satisfies
\[
 \#\{M:t(M)>\kappa D_n\}\le 2^{\zeta_n}s(n)^{1-\kappa}.
\]
For each rank $r$ the number of distinct $U(M)$ on the remaining reduced inputs of that rank is at most $2^{(f(\kappa)+\varepsilon)D_n}$. In particular such a record exists with the two additional properties above.
\end{lemma}

\begin{proof}
At rank $r$ each input above threshold gives more than $2^{\kappa D_n}$ distinct stable unions for its header, and none are shared at that header. Sum over headers and interior ranks, using $\sum_{0<r<n} i_r\le s(n)$. Below or at threshold only the header and a short stable transversal are needed. Apply \eqref{eq:short} and $\zeta_n=o(D_n)$. If there are no such inputs the corresponding image is empty.

For existence, record a scan of the nonbases. At a queried nonbasis $v$ with a basis neighbour, record the unique circuit in $v$ and the hyperplane $\cl_M(v)$. These certify all dependent neighbours. In the remaining domain one representative per undecided component suffices. Appendix~\ref{sec:inputs} gives the local test, the cost of the header and both recovery arguments.
\end{proof}

\begin{auxlemma}[Joint typicality]\label{aux:typical}
A uniformly chosen labelled matroid satisfies all three conditions of \eqref{typical} with probability $1-o(1)$.
\end{auxlemma}
\begin{proof}
We indicate the choice of parameters. The details, including the sum over ranks and the contribution of loops and coloops, are in Appendix~\ref{sec:typical}. See also \cite[Theorems~3.4, 4.10 and~5.3]{PvdP} and duality. Put $z=4^g$ and $p=D_n/(1024lz)$. Above $p$ the first decoder bounds the number of reduced inputs by $2^{\zeta_n-p}s(n)$. At or below $p$ the second decoder gives at most $2^{6lp}$ possibilities for $U$ per rank. For fixed $U$ the failure of \eqref{typical} leaves at most $2^{D_n-8lp}$ choices for $W$. The saving absorbs the record and the sum over ranks. Here $p/D_n$ tends to zero, so we apply the two decoders directly. The fixed-$\kappa$ estimate of Lemma~\ref{lem:threshold} would not justify this substitution.
\end{proof}

\subsection{Automorphisms moving at least three points}\label{sec:support}

Let $E_n$ consist of the matroids on $[n]$ with an automorphism moving at least three points. The support counts moved points, even when the permutation has order two. Pendavingh and van der Pol~\cite[Theorem~3.1 and Lemma~3.5]{Sym} proved rarity of these matroids and a fixed logarithmic saving for invariant stable sets. We keep a fixed power saving in the count of matroids. We give the constants in the argument since the size of the saving will matter when we admit transpositions.

\begin{theorem}[Large support]\label{thm:largeaut}
There is an absolute $\gamma>0$ such that $|E_n|\le m(n)^{1-\gamma}$ for all sufficiently large $n$. In particular $n!|E_n|/m(n)\to0$.
\end{theorem}

\begin{proof}
\emph{Step 1. Invariant stable sets.}
Fix a permutation $\pi$ moving at least three points. We first prove that, eventually and uniformly in $\pi$ and the interior rank $r$,
\begin{equation}\label{eq:inv}
                  i_r(\pi)\le2^{(1-1/512)D_n}.
\end{equation}
As in \cite[Lemma~3.5]{Sym}, separate the members of an invariant stable set according to whether $\pi$ fixes them as sets.

If $\pi$ has a cycle of length at least three, choose three of its labels. A fixed position contains all three or none. Otherwise choose two disjoint transposed pairs. A fixed position contains both or neither member of each pair. For each possible trace on the chosen labels, deleting those labels leaves a stable set in a single layer. Thus we need at most two layers on $n-3$ points or four on $n-4$ points, counting the different traces separately. By \eqref{eq:stable} their joint cost is at most $3D_n/4$ eventually, since $b_{n-j}/b_n\to2^{-j}$ for fixed $j$ and $b_n\le D_n$.

If at most $D_n/64$ members move, \eqref{eq:short} with $\kappa=1/64$ bounds the additional cost by $(f(1/64)+o(1))D_n$. Otherwise the moving members form cycles of positions. Greedily select at least a third of them with no two consecutive in a cycle, excluding at most two neighbours per selection. Erase any subset of the selection. From the remaining stable set $J$ one recovers the original as $J\cup\pi^{-1}J$, since the successor of each erased member remains. Thus different inputs have disjoint families of outputs, each of size at least $2^{D_n/192}$. There are only $i_r\le s(n)$ possible outputs. Summing the two bounds proves \eqref{eq:inv}.

\proofstep{Step 2. From stable sets to reduced matroids.}
Here and in Step~3 take a support cutoff of three. The same argument works with cutoff one as soon as \eqref{eq:inv} is available for every permutation above or at that cutoff at \emph{large} ranks. Lemma~\ref{aux:rank} takes care of the other ranks.

A matroid fixed by $\pi$ has a $\pi$-invariant $W$, since $\pi$ preserves isolation. Once $U$ and $W$ are known the matroid is determined. We may therefore count all invariant stable sets, even those incompatible with the chosen $U$. Put $u=2^{-18}$ and $\kappa=2^{-15}$. For $t\le\kappa D_n$, fix a rank and a permutation. Lemma~\ref{lem:threshold} with $\varepsilon=u$ and \eqref{eq:inv} give a total cost for $(U,W)$ of at most
\[
       \bigl(f(\kappa)+u+1-1/512\bigr)D_n\le(1-8u)D_n,
\]
where $f(\kappa)\le18/32768$. Above the threshold the first bound of Lemma~\ref{lem:threshold} counts all the inputs together. Thus the reduced count is at most
\[
       (n+1)n!\,2^{(1-8u)D_n}+2^{\zeta_n+(1-\kappa)D_n}
             \le m(n)^{1-6u}
\]
eventually, since $\kappa=8u$ and $\zeta_n+\log((n+1)n!)=o(D_n)$.

\proofstep{Step 3. Restoring loops and coloops.}
If there is just one loop or coloop in total, it is fixed. Removing it leaves a reduced matroid with the same support for the automorphism. These inputs cost at most $2n\,m(n-1)^{1-6u}$. With two or more such points the automorphism might move only removed points. We count all these inputs by $4\binom n2m(n-2)$, choosing two points and their types. Appendix~\ref{app:restore} uses the header and \eqref{eq:stable} to bound $m(n-2)$ by $((n-1)!)^2m(n)^{7/10}$. Since $m(n-1)\le m(n)$ and $\log(n!)=o(\log m(n))$, the total is at most $m(n)^{1-4u}$ eventually. This gives $\gamma=2^{-16}$ and the factorial limit.
\end{proof}

\subsection{Transferring events to classes}\label{sec:change}

For a subgroup $H\le S_n$ and an invariant event $A$, let $p(A)$ denote labelled probability and $q_H(A)$ the probability under uniform sampling of $H$-orbits. Put $a_H(M)=|\operatorname{Aut}(M)\cap H|$. Each orbit contributes $|H|$ to the sum of its stabilizer sizes. Thus
\begin{equation}\label{eq:weighted}
 q_H(A)=\frac{\sum_{M\in A}a_H(M)}{\sum_M a_H(M)},\qquad
 \#\{\text{$H$-orbits}\}=\frac{\sum_M a_H(M)}{|H|}.
\end{equation}

The next comparison suffices for events whose probabilities tend to one. Compare the conditional transfer of arbitrary limiting probabilities in \cite[Lemma~1.3]{MNWW}.

\begin{theorem}[Transfer before treating transpositions]\label{thm:contiguous}
For every $\varepsilon>0$, eventually for every $H\le S_n$ and every $H$-invariant event $A$,
\[
        p(A)/(2+\varepsilon)\le q_H(A)\le 2p(A)+\varepsilon.
\]
For any sequences of such subgroups and events, $p(A)\to1$ if and only if $q_H(A)\to1$.
\end{theorem}

\begin{proof}
Set $\eta_n=n!|E_n|/m(n)=o(1)$. Outside $E_n$ the stabilizer weight is one or two, since the product of two distinct transpositions moves at least three labels. All inputs in $E_n$ together have weight at most $\eta_nm(n)$. In \eqref{eq:weighted} the denominator is between $m(n)$ and $(2+\eta_n)m(n)$, and the numerator is between $p(A)m(n)$ and $(2p(A)+\eta_n)m(n)$. Use the resulting bounds also for the complement of $A$.
\end{proof}

Taking $H=S_n$ gives the uniform law on unlabelled matroids. Taking $H$ to be the stabilizer of a label $e$ gives the uniform law on rooted classes. In either case a vanishing exceptional probability remains vanishing under this change of measure. This is all that the \Va{} argument needs. In particular, the rooted comparison concerns the one fixed label $e$ and incurs no factor of $n$ for a choice of root.

\subsection{Stable sets fixed by a transposition}\label{sec:rigid}

For the exact asymptotic count of classes we must dispose of the factor two. For a fixed transposition, Pendavingh and van der Pol~\cite[Section~3.3, Lemma~3.6]{Sym} counted invariant stable sets by inserting positions and clearing conflicts. For general matroids their Lemmas~4.2--4.4 give a conditional approach, a reconstruction by deletion and contraction, and a zero lower limit for the proportion having group generated by one transposition.

Our aim is the saving in \eqref{eq:inv} at large ranks. We first count \emph{all} invariant stable sets, leaving $U$ aside as in Step~2 of Theorem~\ref{thm:largeaut}. The key to inserting many positions simultaneously is to show that, on average, many are already free of conflicts. We use the scan to locate the possible conflicts even after they have been erased.

\paragraph{The two cliques of conflicts.}
Fix $\tau=(e\,f)$, where $e,f$ are temporary names unrelated to the dealer. Put $P=[n]\setminus\{e,f\}$. Partition the layer by its intersection with $\{e,f\}$, writing $V_0,V_e,V_f,V_2$ for the four parts in the order $\varnothing,\{e\},\{f\},\{e,f\}$. The two positions $B+e$ and $B+f$ are adjacent and interchanged by $\tau$. Hence every invariant stable set avoids $V_e\cup V_f$. Conversely, every stable subset of $V_0\cup V_2$ is invariant.

We propose to insert positions in $V_e$. The indices are $B\in\binom P{r-1}$. For a central rank their number is
\[
 D=\binom{n-2}{r-1}=\frac{r(n-r)}{n(n-1)}N=(1/4+o(1))N=\Theta(C_n).
\]
A neighbour of $B+e$ in $V_0$ must drop $e$, and one in $V_2$ must add $f$. Thus all conflicts with an invariant stable set lie in the two cliques
\[
 R_B=\{B+x:x\in P\setminus B\}\subset V_0,\qquad
 Q_B=\{(B-b)\cup\{e,f\}:b\in B\}\subset V_2 .
\]
Members of $R_B$ contain $B$, while members of $Q_B$ lie in $B\cup\{e,f\}$. Figure~\ref{fig:swap} shows the two ways a conflict can arise.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[every node/.style={font=\small},line width=.65pt]
\node[draw,rounded corners=2pt,inner sep=5pt] (R) at (-3.15,0) {$R_B\subset V_0$};
\node[draw,rounded corners=2pt,inner sep=5pt] (Q) at (3.15,0) {$Q_B\subset V_2$};
\node (E) at (0,.62) {$B+e\in V_e$};
\node (F) at (0,-.62) {$B+f\in V_f$};
\draw (R)--(E)--(Q)--(F)--cycle;
\draw[dashed] (E)--(F);
\node[font=\footnotesize] at (-3.15,-.63) {common intersection $B$};
\node[font=\footnotesize] at (3.15,-.63) {common union $B\cup\{e,f\}$};
\end{tikzpicture}
\caption{The transposition interchanges the two middle positions, which are adjacent. Each solid line denotes adjacency to every position in the indicated clique. Only the two cliques can contain conflicts.}\label{fig:swap}
\end{figure}

\begin{lemma}[Many simultaneous insertions]\label{lem:jensen}

For every $\varepsilon>0$, eventually for all central $r$ and all transpositions $\tau$,
\[
       i_r(\tau)\le i_r\,2^{-(1-\varepsilon)D/(4n)} .
\]
\end{lemma}

\begin{proof}
Choose $W$ uniformly among the $i_r(\tau)$ invariant stable sets. Call an index $B$ \emph{free} if adding $B+e$ to $W$ preserves stability. Thus the number of free indices is
\[
 Z(W)=\#\{B:W\cap(R_B\cup Q_B)=\varnothing\}.
\]
We will show that $\mathbb E Z(W)\ge(1-o(1))D/4$.

\proofstep{Step 1. Locate possible conflicts.}
Run the deterministic scan on the \emph{full} Johnson graph. Its positives $S_*$ and survivors $A_*$ satisfy \eqref{sizeA}. Call $B$ \emph{safe} for this run if neither clique meets $S_*$ and each meets $A_*$ at most once. Safety concerns where a conflict could be. A safe index need not be free.

At most $n|S_*|=o(D)$ indices fail the first test, since each position lies in at most $n$ of the cliques. If the second test fails, two survivors form an edge within one clique. An edge in $V_0$ determines $B$ by intersection and an edge in $V_2$ determines it by deleting $e,f$ from the union. Thus at most
\[
             |E(J[A_*])|\le\sqrt n\,|A_*|/2=o(D)
\]
indices fail the second test. These estimates hold for every run, uniformly in the central rank and transposition.

\proofstep{Step 2. Erase conflicts at one safe index.}
Fix $B$. For each $W$ for which $B$ is safe, erase the members of $W\cap(R_B\cup Q_B)$. The output is invariant and free at $B$. All erased members belong to $A_*$, since $W\subseteq S_*\cup A_*$. By Lemma~\ref{aux:scan}, running the scan on the output recovers the original run. Thus the output and $B$ identify at most two possible erased positions, one per clique. Specifying the two old membership bits suffices, giving at most four preimages.

Count pairs $(W,B)$ with $B$ safe, first by input and then by erased output. We obtain
\[
             (1-o(1))D\,i_r(\tau)\le 4\sum_W Z(W).
\]
This proves the claimed lower bound on the mean.

\proofstep{Step 3. Insert at many free indices at once.}
Return to $W$ itself. Partition its free indices by label sum modulo $n$ and choose a largest class, with fixed tie-breaking. The corresponding positions $B+e$ are pairwise nonadjacent, and none conflicts with $W$. Insert any subset of them. Removing all members of $V_e$ recovers exactly $W$, so different inputs give disjoint families of outputs. By convexity,
\[
           i_r=s(n,r)\ge\sum_W 2^{Z(W)/n}
                  \ge i_r(\tau)\,2^{\mathbb E Z(W)/n}.
\]
Using the lower bound on the mean gives the assertion for every fixed $\varepsilon>0$.
\end{proof}

\subsection{Asymmetry}\label{sec:asymmetry}

We can now remove the support restriction in the counting argument for Theorem~\ref{thm:largeaut}.

\begin{theorem}[Quantitative asymmetry]\label{thm:rigidity}
For $\beta=2^{-16}$ and all sufficiently large $n$,
\[
       \#\bigl\{M\text{ a matroid on }[n]\text{ with }\lvert\operatorname{Aut}(M)\rvert>1\bigr\}
           \ \le\ m(n)^{1-\beta}.
\]
\end{theorem}

\begin{proof}
Apply Lemma~\ref{lem:jensen} with $\varepsilon=1/2$. At a large rank $D\ge N/16$ and $nD_n\le4N$, so $D/(8n)\ge D_n/512$. Since $i_r\le s(n)$, this gives \eqref{eq:inv} for every transposition. Every other nonidentity permutation moves at least three points and was treated in Step~1 of Theorem~\ref{thm:largeaut}. Steps~2 and~3 of that proof now apply with support cutoff one, giving the same exponent $4u=2^{-16}$.
\end{proof}

Appendix~\ref{app:swaps} gives a second proof of the transposition step, using insertion with at most two possible conflicts at each step. It also records a separate finite lemma about indices blocked by nonsingleton components. Neither proof requires that lemma.

\subsection{Enumeration and uniform comparison}\label{sec:orbitcounts}

Mayhew et al.\ derived the factorial asymptotic and labelled asymmetry conditionally on unlabelled asymmetry \cite[Appendix, Facts~2 and~3]{MNWW}. The following quantitative version applies uniformly to subgroups.

\begin{corollary}[Uniform change of measure]\label{cor:strong}
There is a $\beta'>0$ such that for all sufficiently large $n$, every $H\le S_n$ and every invariant $A$ satisfy
\[
 |q_H(A)-p(A)|\le m(n)^{-\beta'},\qquad
 \left|\frac{|H|\cdot\#\{\text{$H$-orbits}\}}{m(n)}-1\right|\le m(n)^{-\beta'} .
\]
In particular $u(n)\sim m(n)/n!$, and under any sequence of uniform subgroup-orbit laws the probability of a nontrivial automorphism tends to zero.
\end{corollary}

\begin{proof}
The excess $\sum_M(a_H(M)-1)$ is nonnegative and at most $n!\,m(n)^{1-\beta}$. The same upper bound holds on every subset. Divide by $m(n)$ in \eqref{eq:weighted}, using $\log(n!)=o(\log m(n))$. Taking, for example, $\beta'=\beta/2$ suffices for all sufficiently large $n$. Apply the probability estimate to the event of nontrivial automorphism group.
\end{proof}

Taking $H=S_n$ proves the class assertion of Conjecture~1.2 of Mayhew et al.~\cite{MNWW}. In particular, the conditional formula of their Appendix, Fact~2, now holds unconditionally. Theorem~\ref{thm:rigidity} gives labelled asymmetry and in particular the vanishing proportion for groups generated by a single transposition conjectured in \cite[Conjecture~4.1]{Sym}. Together these prove Theorem~\ref{intro:asymmetry}.

\paragraph{The sparse paving denominator.}
For future use we also need the comparison of orbit laws within the sparse paving population. Labelled asymmetry in this population was proved in \cite[Theorems~1.3 and~3.2]{Sym}. Here we keep the stronger margin needed for the orbit weights. For each nonidentity permutation, \eqref{eq:inv} holds at every large rank by Theorem~\ref{thm:largeaut}'s stable-set argument and Lemma~\ref{lem:jensen} with $\varepsilon=1/2$. At the other ranks use the bound $2^{0.9D_n}$, counting just the valid family at the two extreme ranks. Thus at most
\[
             (n+1)n!\,2^{(1-1/512)D_n}=o(s(n)/n!)
\]
labelled sparse paving hosts have a nonidentity automorphism. In \eqref{eq:weighted} the total excess of the weights over one is now $o(s(n))$, uniformly in the subgroup. This gives the required transfer for the sparse paving laws.

\section{Controlling nonbasis components}\label{sec:components}

Suppose we wish to make a position $v$ an isolated nonbasis. In a sparse paving matroid we can remove the nonbases in $\nb[v]$ and insert $v$. The new family is stable. In an arbitrary matroid two adjacent nonbases may force a whole family of other nonbases. For example, if their intersection is dependent, every position containing the intersection is a nonbasis. Deleting just the conflicts with $v$ need not respect basis exchange.

Lemma~\ref{lem:legality} allows us to delete every component meeting $\nb[v]$. The price is that to undo this change we must recover positions possibly far from $v$. We bound this price in two ways. Large components occupy so few positions that we can avoid them. Short components admit a description by cliques, and the total number of cliques needed for one matroid is small enough that most neighbourhoods meet few of them.

\subsection{Replacing one component}\label{sec:one}

Fix a position $u_0$ of the Johnson graph and the size $t$ of its nonbasis component $K$. Here the root $u_0$ is an $r$-set, whereas the root of a pointed matroid is an element. We replace $K$ by a stable subset of itself, keeping every other component. The number of possible replacements depends on the internal structure of $K$. To compare inputs fairly, we give each input one unit of mass and divide it equally among the replacements we use. The next lemma bounds the mass arriving at any one output.

\begin{lemma}[Component replacement]\label{lem:component}
There is an absolute $c>0$ (one may take $1/32$) such that for all sufficiently large $n$, every central rank $r$, every integer $t\ge t_0$ and every root $u_0$, the following holds. Take all rank-$r$ matroids $M$ with girth and cogirth at least $g$ in which $u_0$ is a nonbasis and its component $K=K_M(u_0)$ has size $t$. There are nonempty families $\mathcal R(M,u_0)$ of rank-$r$ matroids obtained by replacing just $K$ by a stable subset of $K$, such that for every fixed output $M'$,
\[
 \sum_{M:\ M'\in\mathcal R(M,u_0)}
      \frac{1}{|\mathcal R(M,u_0)|}\le 2^{-ct/n}.
\]
Only the specified inputs enter the sum. There is no lower bound on $|W|$.
\end{lemma}

\paragraph{How a replacement describes the old component.}
We give the main ideas of the proof. Appendix~\ref{app:replace} gives the construction and the complete encoding argument. By Lemma~\ref{lem:legality} we can work in the matroid whose nonbases are exactly $K$. It inherits the girth and cogirth bounds, since its bases and the bases of its dual can only increase. The nonbases of an output, on the other hand, form the family
\[
                    Y=((U\cup W)\setminus K)\cup I
\]
for some stable $I\subseteq K$. The decoder sees $Y$, without any indication of which of its members belong to $I$. The observation that makes local decoding possible is
\[
             u\in K,\quad w\in Y\cap\nb[u]\quad\Longrightarrow\quad w\in K.
\]
Indeed, no other component of the original family meets $\nb[u]$. Thus once we have located $u$ in $K$, any surviving nonbasis in its closed neighbourhood belongs to the replacement.

\paragraph{What we keep.}
Adjacent positions in $K$ have a common explanation. Their intersection contains a circuit or their union lies in a hyperplane. We call a circuit of size less than $r$ a lower \emph{centre} and a hyperplane of size greater than $r$ an upper centre. Its \emph{slots} are the positions containing the circuit or contained in the hyperplane, respectively. All are in $K$. Centres of sizes $r-1$ and $r+1$ are ordinary. Their slots form cliques. A slot of an ordinary centre is \emph{private} if no opposite centre, ordinary or large, covers it.

An ordinary centre with many private slots offers two advantages. Keeping a private slot helps identify the centre, and the choice of which slot to keep produces many outputs. For instance, suppose we know a hyperplane $H$ containing a candidate lower centre $C$ of size $r-1$. Suppose also that $C+x$ survives for some $x\notin H$. This position is adjacent to a slot of $H$, so it belongs to $K$. Were $C$ independent, it would span $H$ and $C+x$ would be a basis. Thus the surviving slot certifies that $C$ is dependent. A second way to certify dependence is to find two distinct known hyperplanes containing $C$.

Put $b=\lfloor L\rfloor+1$ and call an ordinary centre \emph{rich} if it has at least $b/16$ private slots. We require $I$ to contain a private slot for every rich centre. Join ordinary centres of opposite types when the lower one is contained in the upper one. In certain components of this graph we can start the dependence test above by keeping a slot shared by two non-rich centres. We require one such signal per linked component, as defined in Appendix~\ref{sec:replacement}. The chosen signals and private slots are compatible, since they share no centre and adjacent nonbases must share one.

\paragraph{How the queue recovers $K$.}
An initial record gives information about circuits and hyperplanes farther from size $r$. The decoder considers candidates of size $t$ containing $u_0$ and satisfying the girth bounds, the record and the boundary condition above. For each candidate separately, $Y$ must contain a private slot for each of its rich centres and a signal for each of its linked components. The true $K$ stays in this list. Starting at $u_0$, the decoder places positions in a queue as soon as they are covered by a set certified dependent below rank $r$ or nonspanning above it in every remaining candidate.

At the head of the queue each candidate proposes a reply by a fixed rule. The encoder gives the true reply and we discard candidates proposing a different one. A reply disclosing a centre describes it relative to the current position. We then reconsider that position. An empty reply finishes it. The rules request centres from a short list when they are near the head of the queue. They also request one centre to start propagation in an unlinked component when needed. Each disclosure uses up a list entry or accounts for one such component.

The uniqueness argument in Appendix~\ref{sec:decode} shows that after the queue terminates the candidates agree on the centres needed to continue from each reached position. Along a path from $u_0$ in any surviving candidate, each successive pair shares such a centre. Its slots put the next position in every candidate. By connectedness and the fixed size $t$, only one candidate remains. We recover the original nonbases as $Y\cup K$.

\paragraph{Why the weights work.}
Fix $Y$ and the number $\ell$ of rich centres. By the message count in Appendix~\ref{app:replace}, the initial record and queue replies allow at most $2^{\lfloor t/(32n)\rfloor+2048\ell}$ inputs. With $p=\lfloor b/16\rfloor$, each such input has at least
\[
       p^\ell \quad\text{replacements, and at least}\quad p^\ell 2^{\lfloor t/(2n)\rfloor}\quad\text{if }4n\ell<t,
\]
by \eqref{outputs}. The factor $p^\ell$ comes from private slots. When there are few rich centres, at least half the positions are available after reserving the centres used by the mandatory slots. Any subset of a largest sum class among these positions gives the second factor.

To bound the incoming mass we divide the first count by the second \emph{at each} $\ell$. Eventually $p\ge2^{2050}$, leaving a factor at most $2^{-2\ell}$ after the cost $2^{2048\ell}$. If $4n\ell\ge t$, one factor $2^{-\ell}$ already gives the required saving. Otherwise the extra sum class does so. Summing the remaining geometric series gives at most
\[
         2^{1+\lfloor t/(32n)\rfloor-\lfloor t/(4n)\rfloor}
                     \le 2^{-t/(32n)} .
\]
This comparison is why the replacement families in Lemma~\ref{lem:component} may have very different sizes.

\subsection{The total size of large components}\label{sec:tail}

\begin{corollary}[Large components]\label{cor:large}
Fix any $a>0$. For all but a vanishing fraction of the labelled matroids satisfying \eqref{typical}, the union of the components of size at least $t_0$ has at most $N/n^a$ positions.
In particular this holds with $a=100$.
\end{corollary}

\begin{proof}
Fix a nonempty slice $\mathcal M_r$ of typical matroids of rank $r$. Replacing a nonsingleton component by a stable subset only adds bases, both in the matroid and in its dual. All old isolated nonbases stay isolated. Thus every output is still in $\mathcal M_r$.

For $t\ge t_0$ let $X_t(M)$ be the number of positions in components of size $t$. Send one unit of mass for each such position, taking it as the root in Lemma~\ref{lem:component}. An input $M$ sends $X_t(M)$ units. An output receives at most $2^{-t/(32n)}$ per root, and there are $N$ possible roots. Equating the total outgoing and incoming masses gives
\[
      \sum_{M\in\mathcal M_r} X_t(M)
             \le |\mathcal M_r|\,N\,2^{-t/(32n)}.
\]
Consequently the expected fraction of large positions in this slice is at most
\[
  \sum_{t\ge t_0} 2^{-t/(32n)}=O(n)2^{-\Omega(L^2)} .
\]
This is $o(n^{-a})$ for every fixed $a>0$. Apply Markov's inequality at $n^{-a}$ and average the uniform bound over the nonempty typical rank slices. Equivalently, for real $a>0$ one may first take an integer exponent larger than $a$.
\end{proof}

\subsection{Short components and a common pool of centres}\label{sec:pool}

For short components only ordinary centres will be needed. A lower centre $C$ and an upper centre $H$ specify the cliques
\[
       \{C+x:x\notin C\},\qquad \{H-y:y\in H\},
                 \qquad |C|=r-1,\quad |H|=r+1.
\]
They have $n-r+1$ and $r+1$ slots, respectively. We select the centres in the matroid of each individual component, then pool them over all short components of the same input. A bound on the number per component limits how many centres we have to describe when a component is erased. A bound on the whole pool limits how often an edit meets many short components at once.

\begin{proposition}[Short components and the tail]\label{prop:clean}
Fix any constant $a>0$. For all but a vanishing fraction of the labelled matroids satisfying \eqref{typical}, the following also hold.
\begin{enumerate}
\item Components of nonbases of size at least $t_0$ together contain at most $N/n^a$ positions.
\item Each component of size $2\le t<t_0$ is exactly the union of at most $8L^2$ cliques from a common pool. Each clique consists of all $r$-sets containing a specified $(r-1)$-set or all $r$-sets contained in a specified $(r+1)$-set. The specified sets are called centres. The common pool uses at most $N/n^{2.99}$ centres overall.
\end{enumerate}
In particular, on a common event of relative probability tending to one, the total large-component size is at most $N/n^{100}$ and the same clique description holds with a pool of at most $N/n^{2.8}$ centres.
\end{proposition}

\begin{proof}
\emph{Step 1. The cliques of one component.}
Work with the matroid whose nonbases are just one short component. Two adjacent nonbases either have a dependent intersection, which contains a circuit, or an independent intersection, whose closure is a hyperplane containing their union. Thus each position lies in the slots of such a circuit or hyperplane. All those slots belong to the component. A circuit of size at most $r-2$ or a hyperplane of size at least $r+2$ would already give at least $\binom{n-r+2}{2}$ or $\binom{r+2}{2}$ slots, respectively, more than $t_0$ for large central ranks.

\proofstep{Step 2. Private slots.}
Two distinct lower centres cannot share a position. Otherwise its rank would be at most $r-2$, making its entire closed neighbourhood dependent, already more than $t_0$ positions. The same holds above. Counting slots on both sides gives at most $2t/(\min(r,n-r)+1)\le8L^2$ centres. Take all these centres. A lower and an upper centre have common slots only if $C\subset H$, in which case there are just two, obtained by adding either member of $H\setminus C$ to $C$. Hence only $O(L^2)$ slots of each centre are shared, leaving $\Omega(n)$ private slots.

\proofstep{Step 3. Counting the common pool.}
Let $j$ be the total number of these centres in all short components. In either layer $r-1$ or $r+1$, centres at distance at most two belong to the same component, by taking common or adjacent slots. Consequently every selected centre has at most $8L^2$ selected positions in its closed ball of radius two in its layer.

Replace each short component by one private slot per centre. The choices are distinct and pairwise nonadjacent. Indeed, adjacent slots in a component would share a selected centre, contrary to privacy, and different components are nonadjacent. Given the pool and the output we restore the input by restoring the union of all the old cliques. The output remains typical as in Corollary~\ref{cor:large}.

Suppose $j>N/n^{2.99}$ and put $q=\lfloor L/500\rfloor$. The two scans in Appendix~\ref{sec:small} use the separation just proved to bound the number of possible pools by $2^{(497q+6)j}$. The private choices give at least $2^{499qj}$ outputs per input eventually. Thus for this $j$ the fraction of inputs in a nonempty typical rank slice is at most $2^{-(2q-6)j}$. The sum over $j$ tends to zero uniformly in the central rank. Intersect with the event of Corollary~\ref{cor:large}, then specialize to $a=100$ and weaken $2.99$ to $2.8$ for the last assertion.
\end{proof}

By Lemma~\ref{aux:typical} the same common event has probability tending to one in the full labelled law. We use the weaker pair of exponents in the next section. The sharper pool estimate is used in the argument for concentrated sets of positions.

\section{The \Va{} minor theorem}\label{sec:vamos}

We prove Theorems~\ref{intro:vamos} and~\ref{intro:prescribed} by finding a successful test in every set of labels of a suitable fixed positive density. Only the eight retained labels must lie in that set. We may contract elements anywhere in the host.

The component estimates first let us undo an insertion at most positions for $n/2+o(n)$ bits. We then use exchanges of pairs to find many ways of completing the four-pair configuration of Figure~\ref{fig:pairs}. On an input with no successful test, a change creates a success and thereby locates the change up to a small number of possibilities. This gives enough of a saving to count failures over all the prescribed sets of labels. Finally, symmetry turns this simultaneous conclusion about sets into a statement about one prescribed point. This is the reason for giving a direct proof for $V_8$, which also occurs in the block construction of Section~\ref{sec:block}.

\subsection{Reversing an edit at a good position}\label{sec:localV}

To insert a single isolated nonbasis at $v$ we may have to clear its entire closed neighbourhood, of size $1+r(n-r)$. The main cost of reversing this change will be about one bit for each of the $r$ labels we could remove from $v$. We can afford to clear the $70$ test positions at the same time.

For this section use the last assertion of Proposition~\ref{prop:clean}. Allow a fixed $C>0$ in the bound $CL^2$ on the number of cliques per short component. We keep the total pool bound $N/n^{2.8}$ and the large-position bound $N/n^{100}$. Call these the two component bounds at $C$. For $C=8$ they hold together with \eqref{typical} with probability tending to one. For any fixed $C$ and every input satisfying \eqref{typical} and these bounds, the following properties hold at all but $o(N)$ positions $v$, uniformly over the inputs.

\begin{enumerate}
\item No component of size $\ge t_0$ comes within distance ten of $v$. This excludes at most $O(n^{20})N/n^{100}$ positions.
\item At most $n^{0.6}$ components of sizes $2$ through $<t_0$ meet $\nb[v]$. A single centre covers $O(n)$ positions and can affect $O(n^3)$ such neighbourhoods. The mean number of incidences is $O(n^{0.2})$, which suffices by Markov's inequality.
\end{enumerate}

To undo an edit we must describe these short components without sending the entire pool. We can do so relative to $v$. The $k_0=O(L^2)$ covering cliques of a short component form a connected graph under intersection or adjacency, since their union is connected. Consecutive centres in this graph differ on at most four labels. Thus all centres of a component meeting a position at distance at most four from $v$ have symmetric difference at most $10+4k_0$ from $v$. Listing them directly takes $O(k_0^2 L)=O(L^5)$ bits per component.

For the singleton components use the scan of Lemma~\ref{aux:local}, with any fixed rule for ties as specified there. Denote its positives by $S$ and its surviving domain by $A$.

At all but $o(N)$ choices of $v$ two more properties hold. Both follow by applying Markov's inequality to averages of order at most $\sqrt n$.
\begin{enumerate}
\setcounter{enumi}{2}
\item $|S\cap\nb[v]|\le n^{3/4}$, since the mean is $|S|(1+r(n-r))/N=O(\sqrt n)$ by \eqref{sizeA}.
\item $|A\cap\nb[v]|\le 1+r+n^{3/4}$. Partition the neighbours of $v$ by the label removed from $v$. Each row is a clique. In each of the $r$ rows, the excess of surviving vertices over one, if positive, is bounded by the number of surviving pairs in that row. Such a pair is an edge of $J[A]$ and is counted for at most $n$ choices of $v$. The sum of the excesses is at most $n|A|\sqrt n/2=O(N\sqrt n)$.
\end{enumerate}
Call $v$ good if it satisfies all four properties.

\begin{lemma}[Local reversal]\label{lem:replay}
Fix $C>0$ and $\varepsilon>0$. Eventually for every rank, every such maximum-degree rule, every position $v$, every family $Z$ of at most $70$ positions within distance four of $v$, every prescribed insertion set $I$ and every valid output, at most $2^{(1/2+\varepsilon)n}$ inputs meet the following conditions. They satisfy \eqref{typical} and the two component bounds at $C$ defined above, and $v$ is good. The output removes every nonbasis component meeting $R=\nb[v]\cup Z$ and inserts $I\subseteq R$ as isolated nonbases.
\end{lemma}

\begin{proof}
Fix the output, $v,Z,I$ and the rule for ties. We know the cleared region $R=\nb[v]\cup Z$. The three parts of the description below recover the old nonbasis family.

\emph{Step 1. Nonsingleton components.}
No large component meets $R$ by property~1. Property~2 allows at most $n^{0.6}$ short components at $\nb[v]$, and $Z$ accounts for at most $70$ more. List their centres relative to $v$ as above. The cost, including the lengths of the lists, is
\[
             O_C((n^{0.6}+70)L^5)=o(n).
\]
The union of the cliques restores the erased part of $U$. Every untouched component keeps its status, since components were removed in full and the insertions are isolated.

\proofstep{Step 2. Positive queries.}
Outside $R$ the singleton components of the output are exactly the old members of $W$ there. Inside $R$ specify only $S\cap R$. By property~3 this takes $O((n^{3/4}+70)L)=o(n)$ bits, indexing the positions in the known set $R$ of polynomial size. Replay the original scan of $W$ on the full layer. Answer a query outside $R$ from the output and one inside $R$ from the list. Induction gives every original query and hence the original remaining domain $A$.

\proofstep{Step 3. Undecided positions.}
Every deleted bit is now determined, either by the query itself or by stability at a positive answer. On $A$ only the bits in $R$ are missing. Property~4 gives
\[
                  |A\cap R|\le 1+r+n^{3/4}+70=n/2+o(n).
\]
Send these bits in a fixed order. This recovers $W$ and hence the input. Centrality gives $r=n/2+O(\sqrt n)$, and the costs in the first two steps are sublinear. The resulting count is at most $2^{(1/2+\varepsilon)n}$ eventually, uniformly in the stated choices.
\end{proof}

\subsection{Dense exchange graphs}\label{sec:paths}

\paragraph{Labels in a prescribed domain.}
We will use the same estimate here and in Section~\ref{sec:four}. Let $D$ have size at least a fixed positive fraction of $n$. At a central rank all but $o(N/n)$ positions contain at least $|D|/4$ labels of $D$ and omit at least that many. Indeed, if $R$ is a uniform position then
\[
 \mathbb E\,2^{|R\cap D|}=\sum_{J\subseteq D}\Pr(J\subseteq R)
 \le \sum_{J\subseteq D}(r/n)^{|J|}=(1+r/n)^{|D|}.
\]
The inequality follows by exposing the labels of $J$ successively. Since $1+r/n=3/2+o(1)<2^{3/4}$, Markov's inequality at $2^{3|D|/4}$ gives an exponentially small tail. Repeat with the complement of $R$.

\paragraph{Exchanging pairs.}

Write $H_2(x)=-x\log x-(1-x)\log(1-x)$ for binary entropy. Fix $0<\delta<1/2$ so small that $H_2(\delta)<1/4$. Fix a set $D_0\subset E$ of $\lfloor\delta n\rfloor$ labels. A test specifies eight distinct labels in $D_0$ grouped into four ordered pairs and a disjoint $(r-4)$-set $T$ of the full ground set. Its positions are the $70$ sets obtained by adjoining any four of the eight labels to $T$. A test succeeds if among these $70$ positions exactly the five of \eqref{five}, with $T$ adjoined, are nonbases and these five belong to $W$. By Lemma~\ref{lem:test-display}, contracting $T$ and restricting to the eight displayed labels then gives the required minor.

We look for isolated nonbases that can play several roles in the same test. If we start from $w\in W$ and exchange two of its labels for two outside it, the resulting position has $r-2$ points in common with $w$. Reusing the same pairs in several exchanges will leave just eight displayed labels.

For $w\in W$ make a bipartite graph $G_w$ between pairs in $w\cap D_0$ and pairs in $D_0\setminus w$, with an edge $X A$ if $w-X+A\in W$. The neighbours of each vertex are pairwise disjoint as pairs of labels, by stability of $W$. In particular each degree is at most $n$, so a graph has at most $O(n^3)$ edges. We need this order of magnitude for many $w$. It will ensure that even after fixing a middle edge with large degrees we have many choices for the two ends of a path.

\begin{lemma}[Many dense exchange graphs]\label{lem:paths}
For each $\delta$ as above there is a $c>0$ such that eventually for every central $r$, every stable family $W$ of at least $N/(5n)$ positions and every such $D_0$, at least $cN/n$ members $w\in W$ have $|E(G_w)|\ge cn^3$.
\end{lemma}

\begin{proof}
For each $(r+2)$-set $Y$ let $t_Y$ count the members $w$ of $W$ in $Y$ for which $Y\setminus w\subseteq D_0$. Their complementary pairs in $Y$ are disjoint, since an overlap would make two members of $W$ adjacent. An ordered pair of distinct such members gives an exchange at the first member, and the union of the two recovers $Y$. Hence
\[
    \sum_w |E(G_w)|=\sum_Y t_Y(t_Y-1),\qquad
    \sum_Y t_Y=\sum_{w\in W}\binom{|D_0\setminus w|}{2}
              =\Omega_\delta(Nn).
\]
For the last bound use the domain estimate just proved. At least $N/(5n)-o(N/n)$ members of $W$ each contribute $\Omega_\delta(n^2)$ pairs. Cauchy--Schwarz over $O(N)$ sets $Y$ gives a total of $\Omega_\delta(Nn^2)$ edges. Since $|W|=O(N/n)$, graphs having fewer than $cn^3$ edges contribute at most $O(cNn^2)$ edges in total. Choose $c$ small enough that this accounts for at most half the lower bound. Each remaining graph has $O(n^3)$ edges, so there are $\Omega_\delta(N/n)$ such graphs. Decrease $c$ if necessary.
\end{proof}

\subsection{A successful test in every prescribed domain}\label{sec:domains}

We use the pair names of Figure~\ref{fig:pairs} from the outset. Call the two inside pairs $X,B$ and the two outside pairs $A,C$. Write $w=TXB$. In the exchange graph, the path $X,A,B,C$ gives three more members of $W$, namely
\[
        w-X+A=TAB,\qquad w-B+A=TXA,\qquad w-B+C=TXC .
\]
The pairs $X,B$ are disjoint since they are neighbours of $A$, and $A,C$ are disjoint since they are neighbours of $B$. Inside and outside pairs are automatically disjoint. The closing exchange $X$ for $C$ gives $v=TBC$. The five desired positions are now exactly those of \eqref{five} with $T$ adjoined. In particular $TAC$ must be a basis. No further permutation of the pair names is needed.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[every node/.style={font=\small},line width=.85pt]
\foreach \shiftval in {0,6.3}{
\begin{scope}[xshift=\shiftval cm]
\coordinate (X) at (0,0); \coordinate (A) at (1.8,1.10);
\coordinate (B) at (3.6,0); \coordinate (C) at (1.8,-1.10);
\draw (X)--(A) node[midway,above left,inner sep=2pt] {$TAB$};
\draw (A)--(B) node[midway,above right,inner sep=2pt] {$TXA$};
\draw (B)--(C) node[midway,below right,inner sep=2pt] {$TXC$};
\ifdim\shiftval pt=0pt
\draw (X)--(C) node[midway,below left,inner sep=2pt] {$TBC$};
\node at (1.8,-1.80) {(a) Four-cycle};
\else
\draw[dashed] (X)--(C) node[midway,below left,inner sep=2pt] {$TBC$};
\node at (1.8,-1.80) {(b) Three-edge path};
\fi
\node at (1.8,0) {$w=TXB$};
\foreach \vertex in {X,A,B,C}{\node[draw,circle,fill=white,inner sep=2.2pt] at (\vertex) {$\vertex$};}
\end{scope}}
\end{tikzpicture}
\caption{Two configurations in $G_w$. Each solid edge is labelled by the member of $W$ obtained by that exchange. Together with $w$ they give five positions in (a) and four in (b). The dashed line in (b) marks the missing exchange, where we insert $TBC$ as an isolated nonbasis. In both cases we clear all unwanted nonbases on the test.}\label{fig:paths}
\end{figure}

A four-cycle already gives the five required isolated nonbases. A three-edge path in a four-cycle-free graph leaves us one short. The advantage in this second case is that we can choose the position of the insertion in many ways, which lets us avoid the exceptional positions of Lemma~\ref{lem:replay}.

\begin{proposition}[Simultaneous domains]\label{prop:test}
For each fixed $0<\delta<1/2$ with $H_2(\delta)<1/4$, with probability tending to one every $D_0$ of size $\lfloor\delta n\rfloor$ admits a successful test.
\end{proposition}

\begin{proof}
\emph{Step 1. Constructing the candidates.}
Fix a domain $D_0$ of the indicated size and a central rank $r$. Consider an input satisfying \eqref{typical} and the two component bounds with $C=8$, with no successful test in $D_0$. Of the $\Omega_\delta(N/n)$ roots $w$ supplied by Lemma~\ref{lem:paths}, discard those within distance ten of a large position. This removes at most $O(n^{20})N/n^{100}=o(N/n)$ roots. At least half the remaining graphs fall into one of the following two cases. Break ties by a fixed rule.

\smallskip\noindent\emph{Case (a). Four-cycles.}
For each such root choose one four-cycle as in Figure~\ref{fig:paths}(a). The root $w$ itself will specify where to make the change. We call it the \emph{anchor} of this change. There are $\Omega_\delta(N/n)$ choices.

\smallskip\noindent\emph{Case (b). Four-cycle-free graphs.}
Each of these graphs has $\Omega_\delta(n^5)$ paths $X,A,B,C$ starting on the inside. Indeed, choose the middle edge $AB$ with both degrees at least $c_\delta n$. At most $2c_\delta n^3$ edges fail this condition, since each side has at most $n^2$ vertices. For sufficiently small $c_\delta>0$ this leaves $\Omega_\delta(n^3)$ middle edges. At either end choose a neighbour different from the other endpoint, giving $\Omega_\delta(n^2)$ choices together.

For fixed endpoints $X,C$ there are at most $n$ choices of $A$ adjacent to $X$. Each determines at most one $B$, since two common neighbours of $A,C$ would give a four-cycle. Distinct endpoints give distinct $v=w-X+C$, since $X=w\setminus v$ and $C=v\setminus w$. Thus each root gives $\Omega_\delta(n^4)$ possible positions $v$.

Conversely, for a fixed $v$ choose $X$ outside $v$ in $O(n^2)$ ways. For this $X$, the pairs $C\subseteq v$ for which $v-C+X\in W$ are pairwise disjoint by stability. Hence at most $O(n^3)$ roots give this $v$. Writing $m_v$ for the number of these roots giving $v$, we have
\[
     \sum_v m_v=\Omega_\delta(Nn^3),\qquad
     \max_v m_v=O(n^3).
\]
Thus $\Omega_\delta(N)$ distinct positions are available for insertion.

Only $o(N)$ of these positions fail the conditions of Section~\ref{sec:localV}. Keep the good positions and choose one witnessing root and path for each by a fixed rule. In this case the anchor is $v$.

\proofstep{Step 2. Legality of the change.}
Let $Z$ consist of the $70$ positions of the chosen test. In case (a) remove all nonbasis components meeting $Z$, then restore just the five indicated members of $W$. Their former isolation excludes conflicts with every retained component.

In case (b) remove all components meeting $\nb[v]\cup Z$. Restore $TXB,TAB,TXA,TXC$ and insert $v=TBC$. The four restored positions were isolated, and each differs from $v$ by at least two exchanges. No surviving nonbasis neighbours $v$. This works even if $v$ was originally a nonbasis in a nonsingleton component. In either case Lemma~\ref{lem:legality} gives a matroid of the same rank, and the resulting test succeeds. All $65$ other positions, including $TAC$, are bases.

\proofstep{Step 3. Recovering the input.}
First suppose we know the test, the roles of its pairs and the case. In case (a) all test positions are within four exchanges of $w$, so no large component was removed. We list at most $70$ short components at $O(L^5)$ bits each, as in Section~\ref{sec:localV}, and give the old singleton bits on $Z$. This costs $o(n)$ bits. In case (b) every test position is within four exchanges of the good anchor $v$, and Lemma~\ref{lem:replay} gives a cost of $n/2+o(n)$ bits.

It remains to locate the test given just the output and $D_0$. Fix any one preimage of that output for the purpose of counting, and let $u$ be its anchor. The cleared region lies within eight individual label changes of $u$. Every removed short component has at most $k_0=\lceil8L^2\rceil$ covering centres. The connected description in Section~\ref{sec:localV} puts every changed position within $10+4k_0$ label changes of $u$.

Every successful test in the output on $D_0$ contains a changed position or a neighbour of one. Otherwise all its basis tests and isolation tests would already have succeeded in the fixed preimage. Since any two positions of one test differ on at most eight labels, all positions of all such successes lie within $20+4k_0$ label changes of $u$. In particular this holds for the anchor of \emph{every} incoming change, since it belongs to the test that change created. Consequently there are at most $2^{O(L^3)}$ possible anchors. This is a bound on their number, so the decoder need not know the preimage used to prove it. Given an anchor we choose the four displayed labels in it and the four outside it, order them and specify the case. This leaves only polynomially many possibilities, since the rest of the anchor is $T$.

\proofstep{Step 4. Double counting.}
Count changes with their anchors, allowing several changes to have the same output. Each failing input has at least $2^{\lfloor7n/8\rfloor}$ choices eventually, since even in case (a) there are $\Omega_\delta(N/n)$ anchors and $N=2^{n-O(\log n)}$ uniformly in the central band. For each output the number of incoming changes is at most
\[
          2^{O(L^3)}\,n^{O(1)}\,2^{n/2+o(n)}
                       \le 2^{\lfloor5n/8\rfloor}
\]
eventually. Thus the possible locations contribute only a sublinear number of bits to the reversal cost. Comparing the two counts and summing over ranks bounds the number of failing inputs satisfying our common restrictions by
\[
                 m(n)\,2^{\lfloor5n/8\rfloor-\lfloor7n/8\rfloor}
                     \le m(n)\,2^{-\lfloor n/4\rfloor}.
\]

\proofstep{Step 5. All domains.}
Apply the fixed-domain estimate at density $\delta'=\min(\delta,1/256)$. A failing domain contains a failing subdomain of size $\lfloor\delta'n\rfloor$, since $T$ is unrestricted. By monotonicity up to the middle layer and $\binom nj\le(\mathrm e n/j)^j$, there are at most $2^{11\lfloor n/256\rfloor}$ such subdomains eventually. The union bound therefore costs at most $m(n)/n$ inputs for large $n$. We add the probability of failing the common restrictions just once. It tends to zero by Lemma~\ref{aux:typical} and Proposition~\ref{prop:clean}.
\end{proof}

\subsection{A prescribed point}\label{sec:point}

\begin{theorem}[A prescribed point in a \Va{} minor]\label{thm:main}
Fix a sequence $e_n\in[n]$ for $n\ge1$ before drawing the hosts. With probability tending to one a uniform labelled matroid has a \Va{} minor containing $e_n$ in a pair incident with three circuit-hyperplanes of the minor.
\end{theorem}

\begin{proof}
For each input let $B(M)$ be the set of labels that occur in no degree-three pair of any successful test on the full ground set. Fix an admissible $\delta>0$. On the event of Proposition~\ref{prop:test} we have $|B(M)|<\lfloor\delta n\rfloor$ for large $n$. Otherwise a domain of that size chosen entirely in $B(M)$ would admit a successful test. Its pairs $X,B$ would then supply degree-three points in that very domain.

The uniform labelled law is invariant under permutations, and the definition of $B(M)$ is equivariant. Thus for any label $e_n$ specified in advance,
\[
     \Pr(e_n\in B(M))=\frac1n\sum_{x\in[n]}\Pr(x\in B(M))
                   =\mathbb E\frac{|B(M)|}{n}\le\delta+o(1).
\]
First let $n$ tend to infinity, then take $\delta$ arbitrarily small. For $e_n\notin B(M)$ a successful test gives the required minor by Lemma~\ref{lem:test-display}.
\end{proof}

In particular we can take $e_n=0$ and forget its role. This proves the labelled assertion of Theorem~\ref{intro:vamos}, and hence the labelled case of Conjecture~1.8 of \cite{MNWW}. The stronger assertion in Theorem~\ref{thm:main} controls the probability of failure for one prescribed point. A vanishing expected fraction of exceptional labels does not imply that there are none.

\subsection{Forgetting the labels}\label{sec:unlabelled}

\begin{theorem}[\Va{} minors in isomorphism classes]\label{thm:unlab}
A uniform isomorphism class of $n$-element matroids has a \Va{} minor with probability $1-o(1)$. A uniform rooted class has such a minor with its root in a degree-three pair with probability $1-o(1)$.
\end{theorem}

\begin{proof}
For the first claim apply Theorem~\ref{thm:contiguous} to the unrooted minor property with $H=S_n$, using Theorem~\ref{thm:main} and forgetting the prescribed label. For the second take $H$ to be the stabilizer of $e$, isomorphic to $S_{n-1}$. Its orbits on labelled matroids are exactly the isomorphism classes of matroids with one distinguished element. The role of the dealer in Theorem~\ref{thm:main} is invariant under this group.
\end{proof}

This proves Theorems~\ref{intro:vamos} and~\ref{intro:prescribed}, resolving Conjecture~1.8 in both laws~\cite[pp.~884--885]{MNWW}. For the passage to classes we used only Theorem~\ref{thm:contiguous}. The argument is independent of full asymmetry and of the conjecture that almost all matroids are sparse paving.

\section{From partial configurations to exact minors}\label{sec:local}

For a general fixed target, our candidate insertions can occupy just $\Omega(N/n)$ positions. An exceptional set of size $o(N)$ could include every one of them. We now trade some of the saving in the inverse count for an exceptional set of size $o(N/n)$. We will also allow the additional positions to be anywhere in the layer.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}P{.235\linewidth}P{.17\linewidth}YP{.22\linewidth}@{}}
\toprule
Estimate & Exceptions & Extra positions & Preimages\\
\midrule
Lemma~\ref{lem:replay} & $o(N)$ & At most 70, distance at most four & $2^{(1/2+\varepsilon)n}$\\
Theorem~\ref{thm:local} & $o(N/n)$ & Any fixed number & $5^{n/4}2^{\varepsilon n}$\\
\bottomrule
\end{tabularx}
\end{center}
The two estimates refer to their respective input classes. In the second estimate the region must also avoid large positions. We can enforce this separately when counting tests.

\subsection{How many short components touch a ball?}\label{sec:near}

Fix one admissible scale sequence before choosing any list cap or exponential tolerance. For each sufficiently large $n$ choose $B=2^q$ with integer $q\ge2048$, $B^{500}\le n\le 2^{500}B^{500}$, $8L^2\le B$ and $2+1498q\le B$. These inequalities are consistent, as $q=\lfloor L/500\rfloor$ shows for large $n$. The chosen sequence need not be given by this formula. In particular $n\le B^{501}$. Call $u$ scarce if $|\nb[u]\cap W|\le2$. Let $a_v$ be the number of distinct short components meeting $\nb[v]$.

\begin{lemma}[Contacts with short components]\label{lem:near}
For each $\delta>0$, with labelled probability tending to one,
\[
           n|\{v:a_v>3n^{0.98}\}|\le\delta N .
\]
\end{lemma}

\begin{proof}
We use the sharper intermediate estimate
\begin{equation}\label{eq:finecontacts}
   |\{v:a_v>3B^{490}\}|\le N/B^{510}
\end{equation}
with probability tending to one. The argument in Appendix~\ref{app:contacts} scans the centres in the two layers of Proposition~\ref{prop:clean}. A second moment controls the number of available nearby centres. Seven successive marked replacements then bound the number of hosts with too many occupied centres near one position. It is essential to count distinct components, since many of their slots could meet the same ball. Now $B^{490}\le n^{0.98}$ and $n/B^{510}\le B^{-9}$ eventually, giving the stated conclusion.
\end{proof}

\subsection{A uniform local modification bound}\label{sec:match}

In the exchange array at $v$ put an edge $ij$ for $v-i+j\in W$, $i\in v$, $j\notin v$. This is a matching $R_v$. Let $G_v$ consist of those pairs for which $v-i+j$ has no closed neighbour in $W\setminus\nb[v]$. A defect is an edge of $G_v\setminus R_v$ whose two endpoints are matched in $R_v$. Write $b_v$ for the number of defects. Define
\[
   E(M)=\{v:a_v>3B^{490}\}\cup\{v:b_v>B^{498}\}.
\]
Our \emph{standard class} consists of typical hosts with at most $N/n^{100}$ large positions, the short-component cover of Proposition~\ref{prop:clean} with the weaker pool bound $N/n^{2.8}$, at most $N/B^{510}$ positions with $a_v>3B^{490}$, and at most $N/B^9$ scarce positions. The scale is fixed independently of the list cap and the exponential tolerance. At sizes admitting no such scale one may take the standard class empty, without changing any limit.

\begin{theorem}[Local modification]\label{thm:local}
The standard class has labelled probability tending to one. For every $\delta>0$, eventually every standard input satisfies $n|E(M)|\le\delta N$.

For each fixed integer $d\ge0$ and every $\varepsilon>0$, for all sufficiently large $n$, simultaneously for all ranks $r$, anchors $v$ in the layer, extra sets $Z$ of at most $d$ positions, valid rank-$r$ output families $Y$ and insertion sets $I$, there are at most
\[
                  5^{n/4}2^{\varepsilon n}
\]
standard inputs of rank $r$ satisfying all of the following conditions.
\begin{enumerate}
\item $v\notin E(M)$ and $R=\nb[v]\cup Z$ contains no large position of $M$.
\item $I\subseteq R$ consists of isolated nonbases of $Y$. Deleting from $M$ every nonbasis component that meets $R$ and then inserting $I$ gives exactly $Y$.
\end{enumerate}
Here $Z,I$ can be families of arbitrary ground-set subsets. Off-layer entries of $Z$ have no effect and off-layer insertions give no preimages.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:clean} and \eqref{eq:finecontacts} it remains to check the scarcity condition to get full limiting measure. On the component event,
\[
 |U|\le N/n^{100}+nN/n^{2.8}\le N/B^{800}
\]
eventually. The scan in Appendix~\ref{app:scarcity} shows that within this thin population the number failing the scarcity condition, divided by the \emph{full} rank count, is at most $8/B^4$ for every central rank. Summation proves the first assertion.

A defect represents a position $u$ with precisely two neighbours in $W$, one in its row and one in its column. The anchor and $u$ are common neighbours of that same pair at distance two. The pair has only four common neighbours, so $\sum_v b_v$ is at most four times the scarce count. Consequently $|E(M)|\le N/B^{510}+4N/B^{507}\le N/B^{504}$, proving the uniform assertion. Indeed $n/B^{504}\le B^{-3}$ eventually.

With the data in the theorem fixed, at most $3B^{490}+d$ short components must be recorded. For each, take one affected slot in the ball or at an entry of $Z$. The covering cliques are connected under intersection or adjacency, and a step changes at most four centre labels. Thus, with $k_0=\lceil 8L^2\rceil$, each centre differs in at most $10+4k_0$ labels from $v$ or one of the at most $d$ given entries. List all centres of each component by these relative addresses. This costs $O_d((B^{490}+d)k_0^2L)=o(n)$ bits, since $B^{500}\le n$.

The output gives $W$ outside the cleared region, since surviving components are unchanged. Specify the old singleton bits on $Z$ and at $v$. This determines $G_v$. Remove the edge of $R_v$ in every row containing a defect, specifying those edges in $O((B^{498}+1)L)=o(n)$ bits. The rest is an induced matching in $G_v$.

To see the last claim, each edge of $R_v$ is in $G_v$ since its position belongs to the stable family $W$. Any additional edge of $G_v$ between endpoints still matched would have been a defect in a retained row. Knowing this induced matching and the deleted edges therefore recovers $R_v$. Together with the bit at $v$, the extra bits and the recorded components this reconstructs every deleted nonbasis.

The two parts of this bipartite graph have sizes $r$ and $n-r$. Appendix~\ref{app:matching} shows that any bipartite graph on $n$ vertices has at most $5^{n/4}$ induced matchings, including the empty one. An index for the matching and the other descriptions give the required bound, since the remaining costs are $o(n)$ uniformly for fixed $d$.
\end{proof}

\subsection{Allowing one missing nonbasis}\label{sec:partial}

Fix a sparse paving target $H$ on $m$ labels of rank $k$, with $h$ nonbases in the family $\mathcal H$. Use the tests of Definition~\ref{def:test}. We may set aside one nonbasis, denoted here and in Section~\ref{sec:families} by $g_*$ to distinguish it from the girth cutoff. We put no restriction on its seat until we perform the edit. In particular, we have to count \emph{different seats} for this missing row. Many injections could lead to the same seat.

\begin{proposition}[One missing nonbasis]\label{prop:one}
Fix either one designated $g_*\in\mathcal H$ or no designation. Require the positions of all other nonbases (all of $\mathcal H$ without a designation) to belong to $W$. Suppose there is a constant $C>0$ such that eventually, for every central rank and every stable family $W$ in its layer with $|W|\ge N/(5n)$, there are at least $N/(Cn)$ distinct positions $T\cup\phi(g_*)$ among tests meeting these requirements, or at least $N/(Cn)$ distinct such tests in the undesignated case. Then almost every labelled matroid has an $H$-minor.
\end{proposition}

\begin{proof}
Put $\alpha=(\log 5)/4$. We give the count also for a prescribed collection of allowed tests satisfying the same supply hypothesis. Fix $\mu\ge0$ and $\gamma>0$ with $\gamma+\mu+\alpha<1$. Work in the standard class with the additional large-position bound of Proposition~\ref{prop:clean} at power $m+6$. For a given collection at size $n$ the same test family is used at all ranks, with the core size selecting the appropriate tests. The class is common to all collections and has limiting probability one.

First discard any test with a seat within distance one of a large position. There are at most $(1+n^2)2^m n^m N/n^{m+6}=o(N/n)$ such tests, since giving the injection and seat role determines the core. This costs at most as many distinct designated positions. In the designated case discard also $E(M)$. At each remaining anchor choose one witnessing test deterministically. Clear the test positions and the anchor's closed ball, deleting entire components, then insert all prescribed nonbases. The old prescribed members were isolated, the new position has its whole ball cleared and the prescribed family is stable. Thus these are isolated in a valid output by Lemma~\ref{lem:legality}. Given the test, Theorem~\ref{thm:local} with $d=2^m$ bounds the number of preimages by $2^{(\alpha+o(1))n}$.

Without designation clear just the test, again by whole components, and restore the prescribed members. Given the test, describe the removed short components as in Theorem~\ref{thm:local} and give singleton bits at the seats. This costs $O_H(L^5)$ bits. Both procedures result in a successful test.

Count inputs with fewer than $2^{\mu n}$ allowed successes. Each has $2^{n-o(n)}$ operations, since $N=2^{n-O(\log n)}$ uniformly in the central band by the binomial ratios or Stirling's formula.

Measure distances here by the size of the symmetric difference. A newly successful test must have a seat within distance two of a changed position, since both membership and isolation are local. Every position in the cleared region is within distance two of \emph{some} seat of the editing test. An erased short component meets this region. Its at most $8L^2\le B$ covering centres are connected by steps of length at most four, and each covered position is at distance one from a covering centre. Thus every change in that component is within $1+4(B-1)+1$ of a point of contact. Insertions and changes to singleton components lie in the region itself. Hence a seat of every new success is within $13+4B$ of some seat of the editing test.

There are at most $2^m$ starting seats. A ball of this radius has at most $(4n)^{13+4B}$ positions. Given a position and the injection of a new test containing it, the core is recovered by removing the displayed labels. Thus the number of new successes is at most
\[
                 2^m(4n)^{13+4B}n^m=2^{o(n)}.
\]
Fixing one preimage bounds the entire number of successful tests in that output by $2^{\mu n}+2^{o(n)}$. For each such test use the uniform reverse estimate. Summing over ranks, there are at most
\begin{equation}\label{eq:deficit}
                       m(n)2^{-\gamma n}
\end{equation}
inputs of this kind eventually. Take $\mu=0$ and all tests to finish.
\end{proof}

If $\Omega(Nn^{m-\ell})$ tests have $\ell$ specified members in $W$, it suffices that the multiplicity at a fixed $v$ be $O(n^{m-\ell+1})$. Given $v$ and the injection, $T=v\setminus\phi(g_*)$ is determined. For each other required member $X$, membership of
\[
             (v\setminus\phi(g_*\setminus X))\cup\phi(X\setminus g_*)
                       \quad\text{in } W
\]
constrains the variables in $X\triangle g_*$. Fixing all but any one of these variables leaves at most one possible image for the last, by stability. Consequently any list of $\ell-1$ such supports in which each introduces a new variable suffices. Choose a new pivot for each, fix all nonpivots and solve in order. For $\ell\le3$ this is automatic, since any two distinct nonempty supports can be ordered with the second adding a variable.

\section{Families of sparse paving minors}\label{sec:families}

Theorem~\ref{thm:summary} gives three sufficient conditions on a fixed sparse paving target $H$. Write \emph{row} for a nonbasis of $H$. For the first case we may set one row aside. Lemma~\ref{lem:three} places up to three remaining rows, giving the four-row bound in Corollary~\ref{cor:four}. In rank three we can handle a fifth row by finding private points or the four triples in~\eqref{sail}. Corollary~\ref{cor:rank3} gives this second case and its dual. The third case imposes structure on the rows and allows their number to be arbitrarily large.

\begin{center}
\small\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}
\begin{tabularx}{\linewidth}{@{}P{.18\linewidth}YP{.27\linewidth}@{}}
\toprule
Criterion & Structure used in placing the rows & Example\\
\midrule
Ordering\newline Prop.~\ref{prop:grow} &
The part of each row already placed is empty or lies in a single earlier row. &
Disjoint rows of size $k\ge2$.\\[4pt]
Blocks\newline Prop.~\ref{prop:pairs} &
Start with the three pairwise unions of disjoint $d$-sets, $d\ge2$. Join each new block to one of two specified blocks, with one optional second join. &
The \Va{} matroid. Start with $X,B,A$ in Figure~\ref{fig:pairs} and join $C$ to $X$ and $B$.\\[4pt]
Shadow\newline Thm.~\ref{thm:family} &
Remove a private point from each retained row of size $d\ge3$. The resulting faces embed in a blowup of $P_d$ (Section~\ref{sec:shadow}). &
Extend each edge of a four-colourable simple graph by a distinct new point. Add isolated labels if needed to leave a basis triple.\\
\bottomrule
\end{tabularx}
\end{center}
\noindent
The ordering and shadow criteria permit one row to be set aside subject to the additional support conditions in the cited statements. In the block construction the optional second join is the row we can leave for the final edit. We call $H$ \emph{eligible} if it lies in either of the two small families above or if $H$ or its dual meets one of the three criteria. The general conjecture remains open.

\subhead{What must be counted.}
In Proposition~\ref{prop:one} we must find $\Omega(N/n)$ distinct positions for the omitted row, or that many distinct tests if no row is omitted. Many placements can give the same position. This is why we bound the number of placements per position as well as the total number. Once the retained rows occur in $W$, the modification clears unwanted nonbases and, when needed, inserts the missing row. Its reverse count then bounds the number of hosts with too few successful tests. By Lemma~\ref{lem:test-display} each success displays the exact minor.

We keep all displayed labels in an arbitrary set $D$ of fixed positive density throughout, without restricting the core. If too many labels played a given role too seldom, we could choose $D$ entirely from these labels. There would then be too few successes inside $D$. In Theorem~\ref{thm:many} we use the uniform estimate~\eqref{eq:deficit} to exclude this possibility and deduce exponential multiplicity at a prescribed label.

\subsection{Placing at most three required nonbases}\label{sec:four}

The host rank is central and $W$ is any stable family of at least $N/(5n)$ positions. No assertion on the distribution of this family will be needed.

We prove the deterministic estimates allowing every displayed label to be in a specified set $D$ with $n\le L_0|D|$, for any fixed positive integer $L_0$. Constants and the lower threshold on $n$ may depend on $L_0$ and the pattern. Take $D=E$ for the immediate applications. A rank-$d$ link at $T$, $|T|=r-d$, is
\[
             W_T=\{A\subseteq D\setminus T: |A|=d,\ T\cup A\in W\}.
\]

\paragraph{Pruning the links.}
For fixed $d\ge1$ there are $\Omega(Nn^{d-1})$ pairs $(T,A)$ with $A\in W_T$ and $\Omega(n)$ labels of $D$ still outside $T\cup A$. Indeed by the domain estimate of Section~\ref{sec:paths}, all but $o(N/n)$ positions have at least $|D|/4$ labels of $D$ inside and as many outside. Now choose $d$ labels of $D$ inside each remaining member of $W$.

Prune these pairs. Whenever at a core an occurring $j$-face, $0\le j<d$, has fewer than $\eta n^{d-1-j}$ extensions, delete every pair there containing it. Each trigger occurs only once. There are $O_d(Nn^j)$ possible triggers for that $j$, since $\binom n{r-d}=O_d(N)$. Taking $\eta>0$ sufficiently small leaves $\Omega(Nn^{d-1})$ pairs, denoted by $\mathcal P_d$. Each occurring face has the lower bound and at most $O_d(n^{d-1-j})$ extensions, by uniqueness on $(d-1)$-faces. For $j\le d-2$, forbidding a bounded number of labels outside the face costs only $O_d(n^{d-2-j})$ per forbidden label. In particular $\Omega(N)$ cores have surviving links.

\paragraph{A useful order.}
Suppose the intersection of each row with the union of the earlier rows is empty or contained in one earlier row. For $k\ge2$ the intersection has size at most $k-2$ by stability. Consequently we may place the rows in this order using the pruned links. We will use this observation both for small patterns and for families of unbounded size.

\begin{lemma}[Three required rows]\label{lem:three}
Fix $0\le k\le m$ and a family of $\ell\le3$ distinct $k$-sets on $m$ labels at pairwise Johnson distance at least two. For some positive integer $C$, eventually at every central rank and for every $W$ as in Proposition~\ref{prop:one}, the number $P$ of tests carrying those sets into $W$ satisfies
\[
                           Nn^m\le C P n^\ell .
\]
\end{lemma}

\begin{proof}
We allow the restriction to $D$ throughout. With no rows choose the core and all images, using the same concentration bound on $(r-k)$-sets. For $k=0$ the only possible row is empty, so if present take $T\in W$ with ample spare space. For $k=1$ there is at most one row and the pruned links suffice. In all cases unused labels have $\Omega(n)$ choices each.

For $k\ge2$, if the rows admit the order just described, start at each surviving core and place the rows successively. The old part of a new row is an occurring face of size $j\le k-2$ by separation, or is empty. The pruned link gives $\Omega(n^{k-j-1})$ choices avoiding all other assigned labels. This loses one power of $n$ per row. It handles up to two rows. With three it also applies if some pair has no label shared just by that pair, by putting one of that pair last.

Otherwise let $R$ consist of the labels in at least two rows. Complementing the rows and all host positions if necessary gives $|R|\le k$. Indeed the majority set becomes its complement. Replace $T$ by the complement of $T\cup\phi([m])$, keeping the injection, to see that the counts agree. Each row $X_i$ misses a nonempty group $R\setminus X_i$ of size $q_i$, disjoint from the other missing groups. Its private part has size $p_i=q_i+k-|R|$.

If $|R|<k$, put $R$ inside a surviving row. This gives $\Omega(n^{|R|})$ assignments per surviving core by the upper extension bound. Each $p_i\ge2$, so fill the private parts successively in $\Omega(n^{p_i-1})$ ways, avoiding collisions by pruning.

If $|R|=k$, mark one label in each missing group. Place the other $k-3$ labels inside a surviving row, giving $\Omega(n^{k-3})$ assignments. Each has $\Omega(n^2)$ surviving triples of completions. Regard each triple as a triangle. Their sides are disjoint by stability. We use triangle removal, due to Ruzsa and Szemerédi \cite{RuzsaSzemeredi}, in its counting form \cite{CF}. For the tripartite statement see \cite[Theorem~1.1]{Tao}. A three-colouring keeps a positive fraction of the edge-disjoint triangles transversal by averaging. A graph on $O(n)$ vertices with $\Omega(n^2)$ edge-disjoint triangles contains $\Omega(n^3)$ triangles, since making it triangle-free requires deleting at least one edge of each original triangle. Discard the original $O(n^2)$ triangles and use the vertices of any remaining triangle for the marks. Each required face $R\cap X_i$ lies in a surviving row witnessed by one side. Where $p_i=1$ use the forced completion first. It avoids all marks since the triangle was new. Two such completions cannot coincide, as the corresponding supporting triples would share the common mark and that completion. Fill the larger private parts greedily as above. The exponent before unused labels is $|R|+\sum_i(p_i-1)$. This proves the bound.
\end{proof}

\subsection{Four nonbases in arbitrary rank}\label{sec:fourall}

\begin{corollary}\label{cor:four}
For every fixed sparse paving matroid with at most four nonbases, almost every labelled matroid has it as a minor.
\end{corollary}

\begin{proof}
If $h\ge1$ designate any one nonbasis and apply Lemma~\ref{lem:three} to the others. The support argument after Proposition~\ref{prop:one} gives the required multiplicity when $\ell\ge1$, and for $\ell=0$ simply bound it by $n^m$. If $h=0$ use the second case of that proposition. The rank-zero and free targets follow directly by contracting a basis or restricting to independent elements, since both the rank and corank tend to infinity.
\end{proof}

In particular, the four triangles of $K_4$ are the nonbases of $M(K_4)$, and relaxing one gives the whirl $\mathcal W^3$. Thus we obtain each minor individually and both simultaneously by a union bound. For either specified minor the resulting exceptional count is $o(m(n))$ among general labelled hosts. In the sparse paving population the corresponding denominator will be $s(n)$. The stronger $o(s(n))$ count in \cite[Theorem~13]{wheel} concerns general hosts missing \emph{both}. See \cite[Theorem~2]{PvdPMinor} for the number avoiding $M(K_4)$.

\subsection{An ordering criterion}\label{sec:order}

\begin{proposition}\label{prop:grow}
Let $H$ be sparse paving of rank $k\ge2$. Optionally set aside one nonbasis $g_*$. Order the remaining $\ell$ nonbases so that the intersection of each with the union of the earlier ones is empty or contained in one earlier nonbasis. If $g_*$ was set aside require also that $\ell-1$ of the supports $X\triangle g_*$ can be ordered with each introducing a new variable (vacuous for $\ell\le1$). Then almost every labelled matroid contains $H$ as a minor. This also holds for its dual.
\end{proposition}

\begin{proof}
Use the pruned rank-$k$ links of Lemma~\ref{lem:three}. Having embedded a prefix, the intersection for the next edge has size $j\le k-2$ by stability and occurs in a surviving member, or is empty. There are $\Omega(n^{k-1-j})$ completions of it, of which only $O(n^{k-2-j})$ meet any already used label outside the intersection. Multiplication, followed by placement of unused labels, gives $\Omega(Nn^{m-\ell})$ tests. Proposition~\ref{prop:one} and its support calculation finish the proof. Complementing all positions gives duality.
\end{proof}

\subsection{Unions of disjoint blocks}\label{sec:block}

\begin{proposition}\label{prop:pairs}
Let $d\ge2$. In rank $2d$ take three disjoint blocks $X,A,B$ of size $d$ and prescribe the three unions $XA,XB,AB$. Add any fixed number of fresh disjoint $d$-blocks, each joined to one of $X,A$ by prescribing its union with that block. One of the new blocks may additionally be joined to the other of $X,A$. Allow unused labels. The sparse paving matroid with exactly these nonbases is a minor of almost every labelled matroid. So is its dual.
\end{proposition}

\begin{proof}
Use $\mathcal P_d$ at rank difference $d$. An exchange consists of $(S,I),(S,J)\in\mathcal P_d$ with $I\cap J=\varnothing$. Group it at $(w,J)$ with $w=S\cup I$. There are $\Omega(Nn^{2d-2})$ exchanges by extending the empty face at $S$ and avoiding the labels of $I$. There are $O(Nn^{d-1})$ possible groups since $|W|=O(N/n)$. Within a group the removed blocks $I$ form a stable family, since $w-I+J\in W$. Thus each label occurs in $O(n^{d-2})$ of them.

By Cauchy--Schwarz there are $\Omega(Nn^{3d-3})$ ordered pairs of exchanges within groups. Pairs with intersecting removed blocks cost only $O(Nn^{3d-4})$ by the preceding cap. For a remaining pair name the removed blocks $X,A$ and put $B=J$, $T=w-X-A$. This gives $XA,XB,AB$ in the rank-$2d$ link at $T$, and the labelled display recovers the pair. The pruned pair $(w-A,A)$ allows a fresh block joined to $X$ by extending the empty face at $w-A$. Use $(w-X,X)$ for blocks joined to $A$. Each yields $\Omega(n^{d-1})$ choices avoiding earlier labels. After placing unused labels this gives $\Omega(Nn^{m-\ell})$ tests, $\ell=3+s$ for $s$ added blocks, omitting the optional extra union.

If an extra union was omitted, call it $g_*=AC$ where $C$ is already joined to $X$, interchanging $X,A$ if needed. Take the supports for $XA,AB,XC$ in that order. They are $XC,BC,XA$, each introducing a new block. Each of the other $s-1$ leaf unions introduces its own new block. This gives $\ell-1$ supports. Apply Proposition~\ref{prop:one}.
\end{proof}

The \Va{} pattern is the case $d=2$. Use $(X,B,A)$ from \eqref{five} as the three initial blocks in the order of the proposition. Join the new block $C$ to $X$ and $B$. This recovers precisely $XA,XB,XC,AB,BC$. The general construction will thus give many displays with a prescribed role. The direct argument of Section~\ref{sec:vamos} also gave a test in every small domain of the specified densities.

\subsection{Dense shadows, blowups and a four-triple pattern}\label{sec:shadow}

The shadow of a rank-$d$ link consists of the $(d-1)$-sets contained in at least one member. Use a four-colouring of $d+1$ labels meeting all four colours, for $d\ge3$. Form a $(d-1)$-graph whose faces omit two labels of different colours. Write $P_d$ for the pattern when colour zero is a singleton and the other labels are partitioned into three nonempty classes. Thus $P_3=K_4$. A blowup replaces each vertex by a nonempty class and takes all transversal copies of every face.

The proof uses the triangle argument of Lemma~\ref{lem:three} and repeated duplication of vertices. It requires no higher-uniformity removal theorem.

\begin{lemma}[Shadow and sail counts]\label{lem:shadow}
Under the assumptions of Proposition~\ref{prop:one}, allow any $D$ of the fixed positive density above. For each fixed four-colour pattern just defined and fixed blowup on $b'$ labels, $\Omega(N)$ cores $T$ of size $r-d$ have $\Omega(n^{d+1})$ injective copies of the pattern and $\Omega(n^{b'})$ of the blowup in the $(d-1)$-shadow of $W_T$. A fixed positive density of base copies on a given core implies positive density for each fixed blowup there, with constants and threshold allowed to depend on the blowup and the base density. Also, for $d=3$, there are $\Omega(N n^3)$ labelled occurrences over all cores of the following four members of $W_T$ on seven distinct labels,
\begin{equation}\label{sail}
                            xyz,\quad zab,\quad xac,\quad xbd .
\end{equation}
\end{lemma}

\begin{proof}
Use the exchange count of Proposition~\ref{prop:pairs} with $d=2$, or just its first counting step. The $\Omega(Nn^2)$ exchanges have both pairs in $D$. Each $w$ supports $O(n^3)$ exchanges, since each removed pair admits at most $n$ disjoint alternative pairs. Thus $\Omega(N/n)$ roots support $\Omega(n^3)$ exchanges each.

For each such root there are $\Omega(n)$ labels $y\in w\cap D$ for which the graph on outside labels in $D$ with $ab$ coloured $x\in D$ if $w-\{x,y\}+\{a,b\}\in W$ has $\Omega(n^2)$ edges. The graph is simple and properly edge-coloured by stability. Take two copies of its vertex set and one part consisting of the colours. Each oriented edge $ab$ of colour $x$ contributes a triangle $a_L b_R x$. These triangles are edge-disjoint. The triangle removal lemma gives $\Omega(n^3)$ triangles, of which only $O(n^2)$ are the original ones. Each new triangle gives $ab$ of colour $x$ and $ac,bd$ of a common colour $z\ne x$. All four outside labels are distinct by proper colouring and simplicity. Consequently, with $T_0=w-\{x,y,z\}$, we have \eqref{sail}. The labelled configuration determines the choices, proving the second assertion.

Group these configurations by $(T_0,x)$, retaining the link triple $\{z,a,b\}$ whenever $x$ forms a shadow pair with each member of that triple. For each ordering of the triple, $y,c,d$ are forced by stability. Thus there are $\Omega(Nn^3)$ grouped triples, across $O(Nn)$ groups with $O(n^2)$ triples each. In each of $\Omega(Nn)$ dense groups the triples give $\Omega(n^2)$ edge-disjoint triangles among the shadow neighbours of $x$. Ordinary triangle removal once again gives $\Omega(n^3)$ triangles, each making a shadow $K_4$ with $x$. There are consequently $\Omega(Nn^4)$ labelled displays with their cores.

\paragraph{Raising the rank difference.}
Start with one vertex of each colour. Suppose there are $\Omega(Nn^{d+1})$ displays and a vertex is to be duplicated in its colour. Group by the core enlarged with its value $u$ and by the assignment of the other $d$ coordinates. There are $O(Nn^d)$ keys. Cauchy--Schwarz gives $\Omega(Nn^{d+2})$ ordered pairs, even after dropping identical pairs. Write $u,v$ for their distinct values. From the enlarged core remove both $u,v$ and display them as the two like-coloured vertices. The new core has size $r-(d+1)$. Each required face contains at least one of the two. Put that one back into the core and take the old shadow witness from the corresponding side. This witnesses the new face with its completion still in $D$. The new display recovers the ordered pair. Induction gives the count for any of the four-colour patterns. At most $n^{d+1}$ displays use one core, so $\Omega(N)$ cores have positive density.

\paragraph{Keeping the same core.}
On such a core, when duplicating a vertex for a blowup, group by all its other coordinates alone. If there are $\Omega(n^s)$ copies on $s$ labels, the squared group sizes sum to $\Omega(n^{s+1})$, with only $O(n^s)$ equal pairs. Every transversal face uses at most one of the duplicates and is inherited from that side. This proves the same-core assertion by iteration. The step uses only density at that core.
\end{proof}

\subsection{A private point in each retained row}\label{sec:private}

Critchlow \cite[Definition~5.3, Theorem~5.4 and Corollary~5.11.1]{Crit} uses points private to individual nonbases in a fixed-rank setting. The criterion here imposes a shadow condition and allows one exceptional nonbasis. We need the supply of embeddings throughout the central ranks of the host.

\begin{theorem}[The shadow criterion]\label{thm:family}
Let $H$ be sparse paving of rank $d\ge3$. Optionally omit one nonbasis $g_*$ and in each remaining nonbasis $X$ choose a private label $p_X$ belonging to no other remaining nonbasis. On the other labels, called free, form the $(d-1)$-graph of the sets $B_X=X-\{p_X\}$. Suppose this graph embeds in a fixed blowup of some $P_d$. For a free label $i$ write $D_i=\{i\}$, and put $D_{p_X}=B_X$. If $g_*$ is set aside suppose $d-1$ labels of $g_*$ can be ordered so that each associated $D_i$ introduces a new free label. Then almost every labelled matroid has an $H$-minor. This holds also for dual targets.
\end{theorem}

\begin{proof}
If there are $f$ free labels, Lemma~\ref{lem:shadow} provides $\Omega(n^f)$ embeddings on each of $\Omega(N)$ cores, by forgetting any surplus blowup vertices. Each private label has a unique completion. Collisions with another free label or between completions cost $O(n^{f-1})$ assignments. For the former fix all but the extra free label. For the latter use a label in one $B_X$ outside the other and fix everything else. The second completion is determined and the first constraint forces that last variable. The faces $B_X$ are distinct by stability.

If no $g_*$ was set aside apply Proposition~\ref{prop:one} directly. Otherwise for a fixed target $v$ choose which $d$ elements display $g_*$ and their order, in $O(n^d)$ ways. This fixes $T$. With these values specified the ordered supports determine $d-1$ distinct free variables after the others are fixed. Indeed each private completion equation is uniquely solvable for any one argument given its value and the other arguments. Thus multiplicity is $O(n^d n^{f-(d-1)})=O(n^{f+1})$, giving $\Omega(N/n)$ distinct targets. Apply Proposition~\ref{prop:one}. Duality preserves the uniform law and exchanges deletion and contraction.
\end{proof}

\subsection{Rank or corank three}\label{sec:three}

For $d=3$ the free faces are edges and $P_3=K_4$. Embedding this graph of faces in a blowup is equivalent to assigning it at most four colours with adjacent vertices of different colours. In the graph construction below, at least one triple must remain a basis, even after the optional extra nonbasis is added. Include isolated labels if necessary. For a general linear triple system the remaining task is to exhibit private points, or to recognize the special configuration \eqref{sail}.

\begin{corollary}\label{cor:rank3}
In rank three Theorem~\ref{thm:family} applies to the triples obtained by adjoining a distinct private label to every edge of an arbitrary fixed four-colourable simple graph, with arbitrary isolated labels and optionally any extra triple preserving linearity. Moreover every fixed rank-three sparse paving matroid with at most five nonbases is a minor of almost every labelled matroid. This holds also in corank three.
\end{corollary}

\begin{proof}
A linear triple system has pairwise intersections of size at most one. In the first assertion the supports are distinct singletons and distinct pairs. Any two can be ordered so the second is not contained in the first, which suffices.

By Corollary~\ref{cor:four} take exactly five triples. We show that one can be omitted so that either all four remaining triples have private points, or the remaining triples form \eqref{sail}. In the private case their residual graph is four-colourable, since a graph with at most four edges has a vertex of degree at most two in every nonempty subgraph. If a point is on at least four triples, omit a triple leaving four through that point. If the maximum degree is three, retain its three incident triples and one other. The latter either has a private point or meets each of the three in one point, giving \eqref{sail}. The three through the common point each retain a private point.

If all point degrees are at most two, form the intersection graph on the five triples. It has maximum degree three. It suffices to delete one vertex leaving maximum degree two. If a degree-three vertex misses a vertex of smaller degree, delete that degree-three vertex. Otherwise all degree-three vertices are paired by their unique nonneighbour, and every lower-degree vertex is adjacent to all of them. There is at least one lower-degree vertex by parity, since the fifteen point incidences cannot all be paired. Delete one of those.

In the case \eqref{sail}, a fixed target $v$ has multiplicity $O(n^{m-3})$. Indeed after removing the target labels from each of the four required triples, four sets of sizes two or three remain, pairwise intersecting in at most one label. Three can be ordered introducing new labels. If there is a three-set put it third after two others, since it meets each in at most one point. If all are pairs, a simple graph with four edges has a forest with three edges, which can be ordered from its roots. The resulting three pivots lie outside the omitted triple, so also work in the symmetric-difference supports. Lemma~\ref{lem:shadow} gives $\Omega(Nn^{m-4})$ tests including unused labels. This yields $\Omega(N/n)$ targets, as required.
\end{proof}

\subsection{Exponential multiplicity with one prescribed role}\label{sec:root}

\paragraph{The common supply of tests.}
For each eligible target the proofs above yield a choice of a designated row or of no designation, and a constant $C$ as in Proposition~\ref{prop:one} for each fixed positive lower bound on domain density. This assertion uses the placement counts inside the proofs. A conclusion of containment by itself would give no lower bound on the number of candidate positions.

All the supplies above allow displayed labels restricted to $D$ of any fixed positive density. They also cover duals. Complementing the members of $W$ and changing $T$ to the complement of $T\cup\phi([m])$ matches the tests in the complementary rank and complements the designated positions. In particular the omission choice is made once for the target and works at every density.

\begin{theorem}[Prescribed roles]\label{thm:many}
Fix an eligible nonempty target, one target element, and $0<\lambda<1-(\log 5)/4$. For any sequence of labels chosen before sampling, the prescribed label plays that role in at least $2^{\lambda n}$ successful tests with probability tending to one. The count distinguishes cores and injections. This holds under the full and sparse paving labelled laws and for the root under the two corresponding uniform rooted class laws.
\end{theorem}

\begin{proof}
Let $\alpha=(\log 5)/4$. For the moment use the full labelled law. Fix the target element and restrict the images of \emph{all} displayed labels to a common domain.

Choose $\lambda<\mu$ and $\gamma>0$ with $\mu+\gamma+\alpha<1$. For an arbitrarily large fixed integer $p$ put $j=\lfloor n/2^p\rfloor$. Use \eqref{eq:deficit} with tests displaying only labels of each $j$-set $D$, taking $L_0=2^{p+1}$. There are at most $2^{(p+3)j}$ such sets eventually by $\binom nj\le(\mathrm e n/j)^j$. Choose $p$ with $(p+3)2^{-p}<\gamma$. The union inside the common good class is negligible and the discarded probability is paid once.

If $j$ labels appeared in fewer than $2^{\lambda n}$ tests each in this role, taking them as $D$ gives fewer than $n2^{\lambda n}<2^{\mu n}$ successes. By symmetry the failure probability at the prescribed label is thus at most $2^{-p}+o(1)$. Let $p$ grow after taking the limit superior. For the rooted assertion apply Theorem~\ref{thm:contiguous} to the subgroup fixing one point.

\paragraph{The sparse paving denominator.}

Write $s(n)$ for the labelled sparse paving count and $D_n=\log s(n)$. By \eqref{eq:stable} and the rank estimates following \eqref{eq:short}, noncentral ranks have negligible mass. At central ranks $U$ is empty and the girth conditions hold eventually since every $(r-1)$-set lies in a basis and the dual has the same property. By \eqref{eq:short} with $\kappa=1/5$, $|W|<N/(5n)$ is negligible since $N/n\le D_n$ and $f(1/5)<1$. Repeat Appendix~\ref{app:scarcity} with the sparse paving rank count in place of $m_r$. All its comparison outputs are stable. There are no short components, and every insertion in Proposition~\ref{prop:one} preserves stability. This proves \eqref{eq:deficit} with $s(n)$ in place of $m(n)$ in this population. The same union and symmetry argument applies.

For the rooted class assertion in this population, use the final comparison of Section~\ref{sec:orbitcounts} for the stabilizer of the prescribed point. This proves all four multiplicity assertions.
\end{proof}

\subsection{The resulting minor theorem}\label{sec:summary}

\begin{theorem}[Sparse paving families]\label{thm:summary}
Let $H$ be a fixed sparse paving matroid. Any one of the following conditions suffices for $H$ to be a minor with probability tending to one under both the uniform labelled law on $[n]$ and the uniform law on isomorphism classes of $n$-element matroids.
\begin{enumerate}
\item $H$ has at most four nonbases, in any rank.
\item $H$ has rank or corank three and at most five nonbases.
\item $H$ or its dual satisfies the ordering condition of Proposition~\ref{prop:grow}, the block construction of Proposition~\ref{prop:pairs} or the shadow condition of Theorem~\ref{thm:family}. These allow arbitrarily many nonbases. In rank three, for example, take any four-colourable simple graph, adjoin a distinct new point to each edge to make a triple and optionally add any further triple meeting each old one in at most one point. Isolated labels are allowed.
\end{enumerate}
The results also hold for a fixed element of $H$ required to be a prescribed host element in the labelled law, or the root under the uniform law on rooted isomorphism classes. They hold separately when the host is sampled only among sparse paving matroids.
\end{theorem}

\begin{proof}
In the graph example in part~3, add isolated labels if necessary so that at least one triple remains a basis. For nonempty $H$ choose a point of $H$ and any fixed $0<\lambda<1-(\log 5)/4$. Theorem~\ref{thm:many} gives at least one successful test in the prescribed role under each of the two labelled and two rooted laws. Lemma~\ref{lem:test-display} turns the test into a display with the required rank identity. Forgetting the role proves the labelled unrooted assertions. Apply Theorem~\ref{thm:contiguous} with the full symmetric group for general classes and the sparse paving comparison in Section~\ref{sec:orbitcounts} for sparse paving classes. The empty target is always a minor. The prescribed label is chosen before sampling, and the proof uses one such label at a time.
\end{proof}

\section{Limits of the method and restricted hosts}\label{sec:limits}

Proposition~\ref{prop:barrier} concerns the hypothesis of Proposition~\ref{prop:one}. A large stable family can fail to supply even five of the seven lines of the Fano plane on any test. This is an obstruction to the method. To disprove the minor conjecture one would have to show that, for some fixed target, the \emph{proportion} of hosts avoiding it fails to tend to zero. In fact, Proposition~\ref{prop:template} shows how little of a central rank can be accounted for by subsets of any one stable family.

In Section~\ref{sec:window} we restrict where the host nonbases may occur. This lets us choose many disjoint regions in advance and install a whole target in any one of them. Corollary~\ref{cor:growing} then gives simultaneous conclusions for all the indicated targets, roles and host points. We do not know that either restriction holds for almost all matroids.

\subsection{An obstruction from sums of labels}\label{sec:mod}

We use the odd-order Pasch obstruction of Pendavingh and van der Pol \cite[Lemma~21]{PvdPMinor} on the lines left after two omissions and then repeat it on disjoint sets of labels.

\begin{proposition}[A barrier to bounded omissions]\label{prop:barrier}
For arbitrarily large odd $n$ at the central rank $r=\lfloor n/2\rfloor$ there is a stable set $W$ with $|W|\ge N/n$ for which every test of the Fano plane lacks at least three required nonbases. For every fixed nonnegative integer $b$ there is a fixed rank-three sparse paving target for which every test lacks more than $b$ required nonbases on these examples.
\end{proposition}

\begin{proof}
Take odd $n$ and any rank $r$, identify the labels with distinct residues modulo $n$ and take a largest sum class of $r$-sets \cite[Theorem~1]{GrahamSloane}. This is stable. For fixed $T$ the displayed triples giving members of $W$ all have the same sum. Take the Fano lines $012,034,056,135,146,236,245$. Any five lines of the Fano plane contain the four lines avoiding the intersection point of the two omitted lines. They form a Pasch configuration, which can be written
\[
                 xuv,\quad xwz,\quad yuw,\quad yvz
\]
on six distinct labels. Indeed each of the six points is in two retained lines, and each pair of retained lines meets exactly once. Equality of sums gives $u+v=w+z$ and $u+w=v+z$, forcing $2(v-w)=0$ and hence $v=w$, impossible. At most four Fano lines occur. Taking $a$ vertex-disjoint copies of the seven triples, with no other prescribed nonbases, gives a stable system of triples defining a single rank-three sparse paving matroid. Every test lacks at least $3a$ required positions. Choose $3a>b$.
\end{proof}

\subsection{The contribution of a single template}\label{sec:template}

The preceding example raises a statistical question. How much of a rank layer can be accounted for by choosing subsets of one fixed stable family? The following estimate treats each template separately.

\begin{proposition}\label{prop:template}
For every $\varepsilon>0$, eventually for every central rank and every stable family $A$ in its layer, the proportion of rank-$r$ hosts with nonbases contained in $A$ is at most $2^{-2^{(1/2-\varepsilon)n}}$. This holds for both the sparse paving and the full labelled rank populations.
\end{proposition}

\begin{proof}
Put $u=\min(r,n-r)$. Since $|A|=O(N/n)$, a largest sum class outside $A$ gives a stable set $I$ of size at least $N/(2n)$. For each $v\in I$ the neighbours of $v$ in $A$ form a matching of removed and inserted labels, so they number at most $u$.

Start with all $2^{|A|}$ subsets of $A$. Process each $v\in I$ once, keeping all current sets and also adding all outputs of the operation that erases the neighbours of $v$ and inserts $v$. Earlier insertions are never erased. Every output containing $v$ has at most $2^u$ preimages, as only the old bits on the fixed neighbours in $A$ were lost. The two branches are disjoint, hence the number of stable sets is at least
\[
                        2^{|A|}(1+2^{-u})^{|I|}.
\]
The logarithm of the second factor is at least $|I|2^{-u}$ by concavity of $\log(1+x)$ on $[0,1]$. Since $N\ge\binom{2u}u\ge 2^{2u}/(n+1)$, this is at least $2^{u-1-2(\lfloor L\rfloor+1)}\ge2^{(1/2-\varepsilon)n}$ eventually. There are at most $2^{|A|}$ inputs contained in $A$ in either population. Both denominators include every stable family at this interior rank.
\end{proof}

\subsection{Two models defined by a short interval of sums}\label{sec:window}

In the first model all nonbases must lie in a short band of sums. The band is wide enough to contain all the seats of a test, yet we can choose the test so that very few positions near each seat belong to the band. This bounds the cost of recovering the erased nonbases. The second model permits exceptions outside the band and limits their number in each closed neighbourhood, precisely where we need to record them.

Identify $E$ with the residues modulo $n$ by a bijection $\pi$. For a residue $c$, let $A=A_{\pi,c,r}$ be the $r$-sets whose label sums lie in the cyclic interval of width $b=\lfloor L^{1/3}\rfloor$ beginning at $c$. Put $h_0=\lfloor n^{9/10}\rfloor$. A rank-$r$ host with nonbases $K$ is admissible for this pair at cap $h'$ if
\begin{equation}\label{eq:window}
                 |(K\setminus A)\cap\nb[v]|\le h'
                   \qquad\text{for every position }v .
\end{equation}
For each of the two caps $h'=0,h_0$, the model consists of all hosts admissible for at least one pair, across all ranks. Each host counts once. This section uses the labelled law and uniform orbit laws for every sequence of subgroups of $S_n$, including unlabelled and rooted classes. For the latter laws we can bound even the fraction of classes having a failing representative.

\begin{theorem}[All fixed targets in the two restricted models]\label{thm:window}
For every fixed sparse paving target $H$, the probability of an $H$-minor tends to one in each of these two models under the stated laws. Moreover, eventually for all central ranks, every fixed pair $(\pi,c)$ and every integer $0\le h'\le h_0$, the labelled fraction missing $H$ in that rank and pair's admissible family is at most
\[
                      \exp\bigl(-2^{n^{19/20} L/1000}\bigr).
\]
\end{theorem}

\begin{proof}
The uniform matroid belongs to each slice. In a central rank each admissible host is sparse paving for large $n$. Indeed two adjacent nonbases force either the whole lower clique on their intersection or the whole upper clique in their union, according as the intersection is dependent or independent. At most $b$ members of such a clique are in $A$ since their sums are distinct. All the others lie in one closed ball and exceed the cap.

\paragraph{Disjoint tests with few choices in each neighbourhood.}
The construction is uniform for $m\le\lfloor(\log L)/4\rfloor$ and $0\le k\le m$. Put
\[
\begin{aligned}
 q&=\lfloor n^{19/20}\rfloor,\quad t=\lfloor L\rfloor+1,\quad J=2^{q\lfloor L/100\rfloor},\\
 c_0&=1+(2q+m+3+2b)b,\qquad a=2^m\big(c_0+(6+2t)h_0\big).
\end{aligned}
\]
The seats of a test are its $\binom mk$ displayed positions. Its region is the union of their closed balls. Call a list suitable at a central rank and pair if it consists of legal tests, all seats belong to $A$, each seat's closed ball has at most $c_0$ members of $A$ including the seat, the regions are pairwise disjoint, and the list has at least $8J2^a$ tests.

Appendix~\ref{app:interval} constructs such lists and proves the estimates on their size. The construction uses a common injection but many different cores. We give the doubling argument here because it also identifies exactly which obstructions remain for general hosts.

\paragraph{Doubling by a single edit.}
For later use, call a test safe in a host if all nonbases in its region are isolated in the host and every seat's ball has at most $h_0$ nonbases outside $A$. All tests are safe in the present slice. On a fixed suitable list $\mathcal P$, let $\mathcal F_i$ consist of hosts with at least half the tests safe and at most $i$ successful tests on the list. The following argument works either within the admissible slice or within the full rank population.

At any safe test erase the nonbases in its region and insert just the prescribed nonbasis seats. Removed positions were isolated, and retained nonbases cannot be adjacent to an inserted seat. Stability of the target and Lemma~\ref{lem:legality} give a matroid. In the admissible case the off-strip family only shrinks. The selected test succeeds and stays safe. Other listed tests keep their safety and success status. Indeed no other region changes internally, a removed singleton had no neighbour among retained nonbases, and each insertion is isolated. Each image is therefore in $\mathcal F_{i+1}$.

Given the image and the test, the old contents take at most $a$ bits. In each seat's ball use $c_0$ bits in the strip and list at most $h_0$ outside positions, padding with a blank. The ball size is at most $1+n^2$, so $6+2t$ bits per entry suffice. Overlapping balls cause no ambiguity. For $0\le i<J$ double counting image and selected test gives
\[
      |\mathcal F_i|\,|\mathcal P|/2
            \le |\mathcal F_{i+1}|(i+1)2^a .
\]
Thus the population at least doubles in each step, so the fraction in $\mathcal F_0$ is at most $2^{-J}$. A missing minor gives zero successes. In the admissible slice $2^{-J}\le\exp(-2^{n^{19/20}L/1000})$ eventually, proving the quantitative assertion.

\paragraph{Passing from slices to hosts.}
Each model contains all subsets of a largest sum class in the middle rank, so has size at least $2^{b_n}$ with $b_n=C_n/n$ as in Section~\ref{sec:transfer}. We give the count for noncentral ranks because an estimate relative to the full matroid population alone would not suffice.

By the two-scan estimate in Appendix~\ref{app:outside}, each noncentral rank population times $2^{64n^2}$ is at most $2^{b_n}$ eventually. This estimate counts all hosts of that rank, so it will also apply to the unrestricted law.

For central ranks each fixed slice is a subset of the model at its cap. Sum the bad counts over at most $(n+1)n!n$ rank and witness choices, using the size of the model only once as denominator. Each orbit has at most $n!$ members, so a further factor $n!$ bounds the proportion of orbits with a failing representative. All these factors are absorbed by the bounds above.
\end{proof}

\subsection{Simultaneous targets and roles}\label{sec:growband}

The proof of Theorem~\ref{thm:window} was uniform over the indicated growing range of $m$ and $k$. We use that uniformity before summing the failure probabilities.

\begin{corollary}\label{cor:growing}
In both models and under the laws of Theorem~\ref{thm:window}, with probability tending to one, simultaneously every sparse paving matroid on at most $\lfloor(\log\log n)/4\rfloor$ elements is a minor. For each nonempty such target, every target element can be mapped to every host point, with a display allowed to depend on the pair. This includes uniform rooted classes.
\end{corollary}

\begin{proof}
For a prescribed host label of residue $z$, rotate all residues by $-z$ and replace $c$ by $c-rz$. The slice is unchanged since every sum changes by $-rz$. Map the chosen target label to zero in the common injection. The same doubling count now bounds failure of that role. The estimates were uniform in $m,k$. At size $m$ there are at most $(m+1)2^{2^m}$ labelled targets. The sum over sizes, targets, roles and host points is absorbed by the preceding bounds, including the factorial for orbits. The empty target needs no role.
\end{proof}

\subsection{What the same argument gives for arbitrary hosts}\label{sec:alternative}

For the full law, a list may have too few safe tests. We can quantify this obstruction if we fix the lists in advance. The construction of Appendix~\ref{app:interval} is available for every fixed target once $n$ is large enough.

\begin{corollary}[A defect alternative]\label{cor:exception}
Fix a sparse paving $H$. For each $n$, before drawing a host choose a system of lists indexed by rank and pair $(\pi,c)$. Suppose that for all sufficiently large $n$ the list at every central rank and every pair is suitable in the sense defined in the proof of Theorem~\ref{thm:window}. Such systems exist, including the interval construction of Appendix~\ref{app:interval}.

For every such fixed sequence, with probability tending to one in the \emph{full} labelled model and under every sequence of uniform subgroup-orbit laws, the following holds for every relabelling of the host. Either it contains $H$, or it has central rank and for every pair $(\pi,c)$ strictly more than half the tests on the corresponding list have at least one of these defects.
\begin{enumerate}
\item A nonsingleton nonbasis component meets the region.
\item Some seat has more than $h_0$ nonbases outside $A$ in its closed ball.
\end{enumerate}
\end{corollary}

\begin{proof}
For a valid host failure of safety is exactly this disjunction. In a fixed central rank and pair, a missing host with at least half the tests safe lies in $\mathcal F_0$ in the full population. Its fraction is at most $2^{-J}$ by the one-edit argument. Sum over ranks, pairs and all relabellings and allow one more factorial for orbits. For noncentral ranks the preceding absolute bound applies also with the larger full denominator. This proves the assertion for each preassigned sequence. The union is over labellings and pairs only, with no union over possible systems of lists.
\end{proof}

\subhead{The Fano case.}
Take $H$ to be the Fano plane and fix a suitable system of lists before sampling. It would suffice to prove that, under the full law, with probability tending to one the host has central rank and admits a pair $(\pi,c)$ for which at least half the listed tests are safe. On each such test the region must avoid all nonsingleton components and every seat must respect the bound on nonbases outside the band. The two restricted models ensure safety for a witnessing pair at central ranks. For unrestricted hosts we have no estimate excluding the second alternative of Corollary~\ref{cor:exception}. In particular the corollary gives only a necessary condition for avoidance on an event of probability tending to one.

\section{Applications to Matroid Theory and Information Theory}\label{sec:consequences}

The minor theorems have consequences for several classes of matroids. For the representation problems it suffices to find a single forbidden minor. For the entropy problem we will use the ranks of a few sets in the minor to bound the error of any approximation to the rank function of the host.

\subsection{Minor-closed classes}\label{sec:excluded}

\begin{corollary}[Minor-closed classes]\label{cor:excluded}
Let $\mathcal C$ be a class of finite matroids closed under isomorphisms, deletions and contractions. Suppose that $H\notin\mathcal C$ is fixed. Under any sequence of host laws for which the probability of an $H$-minor tends to one, the probability of membership in $\mathcal C$ tends to zero.
\end{corollary}

\begin{proof}
If $M\in\mathcal C$, every minor of $M$ belongs to $\mathcal C$. Hence
\[
 \Pr[M\in\mathcal C]\le \Pr[M\text{ has no minor isomorphic to }H]=o(1).
\]
\end{proof}

In particular, Theorems~\ref{thm:main} and~\ref{thm:unlab} apply with $H=V_8$ under the labelled and unlabelled laws. Theorem~\ref{thm:summary} applies to each of its targets in each of two populations, all matroids and sparse paving matroids, under both laws. This includes $V_8$ by Section~\ref{sec:block}. In the two restricted models of Theorem~\ref{thm:window}, the conclusion holds for every fixed sparse paving $H\notin\mathcal C$ under the laws of that theorem. We need only the occurrence of a minor, with no condition on the roles of its points. We do not know the general sparse paving minor conjecture for unrestricted hosts.

\subsection{Algebraic and multilinear representations}\label{sec:rep}

\paragraph{Algebraic representations.}

We now consider algebraic representations in the sense of Definition~\ref{def:rep}. For ordinary linear representability, asymptotic scarcity was proved by Nelson \cite[Theorem~1.1]{Nelson2018}.

\begin{corollary}[Nonalgebraicity]\label{add:algebraic}
Under either the uniform labelled law or the uniform law on isomorphism classes, the probability that an $n$-element matroid is algebraic over some field tends to zero.
\end{corollary}

\begin{proof}
Write $K\subseteq E$ for the fields of a putative representation and $a(S)$ for the coordinates of $S$. Deleting elements restricts the coordinate map. Contracting $T$ replaces the base field by $K(a(T))$, because
\[
 \operatorname{trdeg}_{K(a(T))}K(a(T\cup S))
  =\operatorname{trdeg}_K K(a(T\cup S))
    -\operatorname{trdeg}_K K(a(T)).
\]
Indeed a transcendence basis for the first step of the tower extends to one for the whole tower. The difference is exactly the contracted rank, even when $T$ is dependent. We may therefore work in the displayed minor and use $K$ for its possibly enlarged base.

Identify the four pairs $X,B,A,C$ of \eqref{five} with their coordinate sets. Let $r$ denote transcendence degree over $K$. Each pair has rank two. Among their six pairwise unions, $AC$ has rank four and the other five have rank three. Both $XBA$ and $XBC$ contain a basis, so have rank four. In particular some $a\in A$ is transcendental over $F=K(X,B)$.

We construct a second copy of $A$ while keeping $X,B$ fixed. Extend $\{a\}$ to a transcendence basis $\mathcal T$ of $E/F$. Take indeterminates $(t_s)_{s\in\mathcal T}$ algebraically independent over $E$, and let $L$ be an algebraic closure of $E(t_s:s\in\mathcal T)$. The assignment $s\mapsto t_s$ defines an $F$-embedding of $F(\mathcal T)$ into $L$. Since $E/F(\mathcal T)$ is algebraic, it extends to an $F$-embedding $\sigma:E\to L$. We also view $E$ inside $L$ by the original inclusion. Thus $\sigma(a)$ is transcendental over the original $E$. This construction works in every characteristic.

Put $U=\sigma(A)$. The embedding preserves algebraic dependence over $K$, so $r(U)=2$ and $r(XU)=r(BU)=3$. For each $J\in\{A,C\}$, submodularity gives
\[
 r(XJU)\le r(XJ)+r(XU)-r(X)=4,\qquad r(BJU)\le4.
\]
On the other hand, $r(XBJU)\ge5$ since $r(XBJ)=4$ and $\sigma(a)\in U$. Applying submodularity to $XJU$ and $BJU$ yields
\[
 r(JU)\le r(XJU)+r(BJU)-r(XBJU)\le3.
\]
Since $r(ACU)\ge5$ by the same transcendence argument, we obtain
\[
  7\le r(U)+r(ACU)\le r(AU)+r(CU)\le6,\qquad\text{a contradiction.}
\]
Consequently every matroid representable algebraically over \emph{some} field avoids the same minor. Theorems~\ref{thm:main} and~\ref{thm:unlab} bound this single avoidance probability by $o(1)$ in the respective laws. The field may vary with the matroid.
\end{proof}

\paragraph{Relation to the classical obstruction.}
Ingleton and Main \cite{IngletonMain} give a different route. Their common-point property, in the formulation of \cite[Definition~3.9 and Proposition~3.10]{BFP2025}, applies successively to the lines spanned by $X,B,A$ and by $X,B,C$. Each triple has pairwise union ranks three and total rank four. The two common nonloops in the resulting algebraic extension lie in $\cl X\cap\cl B$, of rank at most $2+2-3=1$. They must therefore be parallel, contradicting $r(AC)=4$. See also \cite[Theorem~3.14]{BBFP}. The formal proof uses the second embedding above. It needs neither the general common-point property nor the stronger fixed-base minor theorem \cite[Corollary~6.7.14]{Oxley2011}.

Corollary~\ref{add:algebraic} resolves van der Pol's Conjecture~1.3.7 \cite[pp.~9 and 185--186]{PolThesis}. He explicitly identified the implication from the \Va{} case. The asymptotic input is the minor theorem.

\paragraph{Multilinear representations.}
Write $\ML(n)$ for the number of labelled matroids admitting a multilinear representation over some field.

\begin{corollary}[Multilinear nonrepresentability]\label{cor:multilinear}
Under either the uniform labelled law or the uniform law on isomorphism classes, the probability that an $n$-element matroid has a multilinear representation over some field tends to zero. In particular, $\ML(n)=o(m(n))$.
\end{corollary}

\begin{proof}
The scaled rank equations of Definition~\ref{def:rep} pass to minors. Deletion discards the corresponding subspaces. Contracting $T$ projects modulo the sum $V_T$ of its subspaces, since
\[
       \dim((V_S+V_T)/V_T)=k\bigl(\rk_M(ST)-\rk_M(T)\bigr).
\]
In the minor \eqref{five}, the rank increment on adding the dealer is zero for a qualified set and one for an unqualified set. After scaling this gives exactly the inclusion and disjointness conditions \eqref{eq:tests}. Each point has dimension $k>0$, so Lemma~\ref{lem:port} would give $4k\le 2k+k$.

The obstruction is also visible in Ingleton's inequality~\cite{Ingleton1971,NelsonPol}. Write
\[
       I(P;Q\mid R)=r(PR)+r(QR)-r(PQR)-r(R)
\]
for rank mutual information, suppressing empty conditioning. The five nonbases give
\[
 I(X;B)=1>0=I(X;B\mid A)+I(X;B\mid C)+I(A;C).
\]
Every scaled linear rank satisfies the reverse weak inequality. Thus a single minor excludes every field and every positive scaling dimension. Theorems~\ref{thm:main} and~\ref{thm:unlab} bound its avoidance probability by $o(1)$ under the two laws.
\end{proof}

The labelled conclusion answers the \emph{second} question in Open Problem~1.5 of Farràs~\cite[Section~1.4, p.~8]{F26}, who pointed out the implication from the minor conjecture. Together, Corollaries~\ref{add:algebraic} and~\ref{cor:multilinear} give Corollary~\ref{intro:representation}.

\subsection{Distance from the cone of almost-entropic functions}\label{sec:entropy-gap}

Let $E$ be a finite set. An \emph{entropy function} on $E$ has the form $h(S)=H((Z_i)_{i\in S})$ for jointly distributed finite-valued random variables $(Z_i)_{i\in E}$, with $h(\varnothing)=0$. Write $\mathcal E_E$ for the closure of the set of such functions. Its members are called \emph{almost entropic}. A matroid on $E$ is almost entropic if its rank function belongs to $\mathcal E_E$. We use the distance
\[
 d_\infty(f,\mathcal E_E)=\inf_{h\in\mathcal E_E}
                 \max_{S\subseteq E}|f(S)-h(S)|.
\]
We use the ranks themselves, without dividing by $\rk_M(E)$.

\paragraph{Contraction and conditioning.}
The set $\mathcal E_E$ is a convex cone \cite[Theorem~1]{ZY1997}. To see this, taking independent realizations of two families and pairing the variables at each index adds their entropy functions. For an entropy function $h$, a scalar $a>0$ and an integer $k>a$, take $k$ independent copies of the whole family and an independent Bernoulli variable of mean $a/k$. Include the latter at each index, together with all $k$ copies at that index on success and a constant on failure. For nonempty $S$ the entropy is the entropy of the Bernoulli variable plus $a h(S)$. The first term tends to zero. The empty coordinate stays zero, and taking limits proves the assertion.

Almost-entropic matroids are minor-closed (see \cite[Lemma~1]{MatusCsirmaz2016} and the proof of Theorem~2 in \cite{Matus2018}). Indeed, deletion restricts the entropy function. For $T\subseteq E$ the contraction of an entropy function is
\[
 (h/T)(S)=h(TS)-h(T)=H(Z_S\mid Z_T),\qquad S\subseteq E\setminus T.
\]
This is a convex combination of the entropy functions of the conditional laws given each value of $Z_T$ of positive probability, with the same weights for all $S$. Thus $h/T\in\mathcal E_{E\setminus T}$. Both operations are continuous, so they apply also to limits. For ranks they agree with the operations in Definition~\ref{def:dual}.

\paragraph{The four pairs.}
Matúš \cite[Section~2]{Matus2018} observed that $V_8$ violates the Zhang--Yeung inequality. This already excludes every matroid containing $V_8$ from the almost-entropic class. To get a numerical bound we keep track of the coefficients of the inequality when we return to the host.

\begin{proposition}[Distance forced by a \Va{} minor]\label{prop:gap}
If a matroid $M$ on $E$ contains a \Va{} minor, then
\[
                   d_\infty(\rk_M,\mathcal E_E)\ge \frac1{22}.
\]
\end{proposition}

\begin{proof}
Use the four pairs $X,A,B,C$ of \eqref{five}. For a set function $f$ vanishing at the empty set, write $I_f$ for the mutual information expression in the proof of Corollary~\ref{cor:multilinear}, with $f$ in place of $r$. Apply the Zhang--Yeung inequality \cite[Theorem~3, (20)--(21)]{ZY1998} to the four tuples indexed, in the authors' order, by $A,C,X,B$. It gives
\[
  2I_f(X;B)\le I_f(A;C)+I_f(A;XB)
                      +3I_f(X;B\mid A)+I_f(X;B\mid C)
\]
for entropy functions, and hence by continuity for almost-entropic functions. Write $L(f)$ for the right-hand side minus the left-hand side. Expanding gives
\[
\begin{aligned}
 L(f)={}&3f(XB)+3f(XA)+3f(BA)+f(XC)+f(BC)\\
        &-2f(X)-2f(B)-f(A)-f(AC)-4f(XBA)-f(XBC).
\end{aligned}
\]
For the rank function $r$ of $V_8$, the five unions in the first line have rank three. In the second line the single pairs have rank two and the other three sets have rank four. Thus $L(r)=33-34=-1$.

Identify the minor with $(M/T)|_D$, where $D=XABC$ is disjoint from $T$. For $h\in\mathcal E_E$ put $g=(h/T)|_D$. We have $L(g)\ge0$. Write $c_S$ for the coefficients in the expansion of $L$. The positive coefficients sum to $11$ and the negative ones to $-11$. Thus the common subtraction of $h(T)-\rk_M(T)$ in every difference $g(S)-r(S)$ cancels, and
\[
 1\le L(g)-L(r)
   =\sum_S c_S\bigl(h(TS)-\rk_M(TS)\bigr)
   \le 22\max_{U\subseteq E}|h(U)-\rk_M(U)|.
\]
Restriction simply selects the sets used in this sum. Taking the infimum over $h$ proves the bound.
\end{proof}

\begin{corollary}[Almost all matroid rank functions]\label{cor:ae}
Under both the uniform labelled and the uniform unlabelled laws on $n$-element matroids, with probability tending to one,
\[
                 d_\infty(\rk_M,\mathcal E_{E(M)})\ge \frac1{22}.
\]
In particular, the proportion of almost-entropic matroids tends to zero under either law.
\end{corollary}

\begin{proof}
The distance is invariant under relabelling, since a relabelling permutes the coordinates and carries entropy functions to entropy functions. Apply Proposition~\ref{prop:gap} on the event of Theorems~\ref{thm:main} and~\ref{thm:unlab}, forgetting the prescribed point. Membership in the cone would give distance zero.
\end{proof}

\paragraph{Relation to representability.}
Every multilinearly representable matroid is almost entropic \cite[Section~2, Remarks~1 and~2]{Matus2018}. Indeed, one may take a representation over a finite field, as explained there. Restrict a uniform random linear functional on the ambient space to each representing subspace. On a set $S$ these restrictions specify its restriction to $V_S$, which is uniform since every functional on $V_S$ extends and all fibres have the same size. The joint entropy is therefore $k\log|F|\cdot\rk_M(S)$. Scaling in the cone gives the assertion. Thus Corollary~\ref{cor:ae} strengthens the qualitative multilinear conclusion. For algebraic matroids Matúš proved the validity of the Zhang--Yeung inequality \cite[Corollary~2]{Matus2018}. His subsequent result \cite[Theorem~1]{MatusAlg} proves that every algebraic matroid is almost entropic. Thus Corollary~\ref{cor:ae} implies Corollary~\ref{add:algebraic} as well. The field argument in Corollary~\ref{add:algebraic} is independent of any inclusion between algebraic and almost-entropic matroids.

\section{Applications to Secret Sharing}\label{sec:ports}

We now prescribe the role of the dealer. Our sampling space consists of distinct ports, so we first compare their number with the number of pointed presentations. This comparison and the reconstruction theorem will allow us to transfer both asymmetry and lower bounds on share size. We treat perfect sharing first and then allow errors in Section~\ref{sec:stat}.

\subsection{From pointed matroids to distinct ports}\label{sec:applications}

The minimal qualified sets of $\Gamma_e(M)$ are obtained by removing $e$ from the circuits through $e$ \cite[Section~3, p.~908]{F}. Lehman's reconstruction theorem \cite[p.~721, Lemma~(46)]{Lehman1964} shows that these circuits determine a connected matroid (see also \cite[Theorem~4.3.3]{Oxley2011}). We include the argument in the form needed for counting.

\begin{auxlemma}[Reconstruction from a port]\label{aux:reconstruct}
Let $(M,e)$ and $(M',e')$ be connected pointed matroids on at least two elements. Every isomorphism of their ports extends, by sending $e$ to $e'$, to an isomorphism of the pointed matroids. In particular, two connected presentations with the same dealer and the same labelled port coincide. Every party of a connected presentation is essential.
\end{auxlemma}

\begin{proof}
Relabel the second presentation by the given party bijection and identify the dealers. It suffices to recover the independent sets from the common port.
Call the dealer and the essential parties active. Say that $i$ is essential in $B$ when $B$ qualifies and $B-i$ does not. Suppose an independent party set $A$ contains a party $i$ essential in $B$. Minimize $T$ subject to $A\subseteq T\subseteq A\cup B$ and $T$ spanning the dealer. Then $T$ is independent, since a basis of $T$ extending $A$ still spans the dealer. The unique dealer circuit in $T+e$ meets $A$, or $B-i$ would already qualify. Hence some $j\in A$ is essential in $T$.

Activity propagates along circuits. This is immediate for a circuit containing the dealer. Otherwise suppose a circuit $C$ contains an active point $i$ and an inactive point $l$. A witness $B$ for $i$ can omit $l$ because $l$ is inessential. Apply the preceding argument to $A=C-l$ and $B$. In $T+l$ the point $j$ can be removed without changing rank since $C\subseteq T+l$. Thus $(T+l)-j$ qualifies but $T-j$ does not, a contradiction. If the active set were proper, no circuit would cross its boundary, so bases of its two sides would have independent union, contradicting connectedness.

If connected presentations have the same port and a circuit $C$ of one is independent in the other, a dealer circuit contradicts the port immediately. For a party circuit use the independent-set argument in the other presentation with $A=C$ and any $i\in C$. It gives a qualified superset of $C$ in which some member of $C$ is essential. In the first presentation that member is redundant in every superset of $C$. This contradiction gives identical independent sets and hence identical matroids. The argument also proves that every party of a connected presentation is essential.
\end{proof}

\paragraph{Connectedness in the laws we need.}
Almost all labelled matroids are connected, as also follows from \cite[Theorem~4.2 of the author manuscript]{LOSW}. Indeed, in a separation all bases meet each side in a fixed number of points. An isolated nonbasis $w$ cannot split a side into two nonempty parts. Such a split permits a swap within that side and a swap across the partition (using a point of the other side), both giving bases but with different counts. Thus $w$ must be one of the two sides at an interior rank. This contradicts $|W|\ge N/(5n)$ for large central ranks. Thus \eqref{typical} suffices. By Lemma~\ref{aux:typical} the conditions hold with probability tending to one. Theorem~\ref{thm:contiguous} transfers connectedness to both unrooted and rooted classes.

In the restricted models almost all hosts have central rank, hence are sparse paving. For such a host $\rk(S)\ge\min(|S|,r-1)$ since every $(r-1)$-set extends to a basis by stability. Also $|S|>r$ gives $\rk(S)=r$, since some $r$-subset of any $(r+1)$-set is a basis. For $2<r<n-1$ these bounds give strict rank sum on each nontrivial partition. If one side has size above $r$, the other contributes at least one. Otherwise the sum of the two lower bounds is at least $\min(n-1,2r-2)>r$.

\begin{auxlemma}[Transfer to distinct ports]\label{aux:images}
For $n\ge2$, consider the full population of $n$-element matroids or either model of Theorem~\ref{thm:window}. Count presentations with a fixed labelled dealer and ports on the remaining labels, or count rooted classes and party-isomorphism classes of ports. Let $R$ be the number of presentations, $R_c$ the number of connected presentations and $P$ the number of distinct ports in the image. We may also restrict the image to proper ports or to ports with every party essential. In each case
\[
                       R_c\le P\le R.
\]
Suppose a property of a presentation implies a given property of its port. If $F$ presentations fail the former and $B$ distinct ports in the chosen image fail the latter, then, for $P>0$,
\begin{equation}\label{eq:image}
 \frac BP\le\frac FR+\frac{R-R_c}{R}.
\end{equation}
\end{auxlemma}

\begin{proof}
The port map commutes with relabelling, so it is well defined in either count. By Lemma~\ref{aux:reconstruct} it is injective on the connected presentations. Their ports have every party essential and are proper, since a connected matroid with at least two elements has neither loops nor coloops. Thus all $R_c$ of these images survive either restriction, and there are at most $R$ images altogether.

Every presentation of a failing port must itself fail. Choosing one presentation of each such port gives $B\le F$. Since $R-P\le R-R_c$ and $B\le P$, we obtain
\[
                BR=BP+B(R-P)\le FP+P(R-R_c).
\]
Division by $PR$ proves~\eqref{eq:image}. This argument needs no bound on the number of disconnected presentations of an individual port.
\end{proof}

The connectedness estimates above give $R_c/R\to1$ in each law. Thus $P\sim R$, and if $F=o(R)$ then $B=o(P)$. In the applications, a single display in a presentation will suffice to constrain every scheme for the port.

\subsection{A pair of parties fixed before the scheme}\label{sec:fixedpair}

\begin{theorem}[Distinct labelled ports]\label{thm:port}
For a uniform distinct labelled matroid port on $n-1$ parties, with probability tending to one there are distinct parties $x,a$ such that
\[
                 4\dim V_e\le 2\dim V_x+\dim V_a
\]
in every realization of the port tests by subspaces of a common finite-dimensional space over a finite field, with $\dim V_e>0$. Applying these tests to the row spaces of any perfect multilinear scheme gives, for \emph{this same pair},
\[
                 4k\le 2\rk Y_x+\rk Y_a ,
\]
where the secret dimension $k$ is positive and $Y_i$ are the share maps. The pair is chosen before the field, dimensions and maps. On this event both the optimal maximum rank ratio $\Rrank$ and the optimal maximum length ratio $\Rlen=\rho_{\ML}$ are at least $4/3$.
\end{theorem}

\begin{proof}
Fix the dealer at zero by relabelling. Whenever the display of Theorem~\ref{thm:main} exists, choose one such display and set $x=f(1)$ and $a=f(2)$. Lemma~\ref{lem:port} gives the subspace inequality for that pair. Now fix any perfect multilinear scheme. By Lemma~\ref{lem:rows}, the row spaces satisfy \eqref{eq:tests}, with $\dim V_e=k$ and $\dim V_i=\rk Y_i$. Substitution keeps $x,a$ unchanged. In particular
\[
    4k\le 2\rk Y_x+\rk Y_a\le 3\max_i\rk Y_i\le 3\max_i l_i.
\]

Divide by $3k$ and take the two infima. A single successful presentation gives the pair for the port, because both the subspace tests and the class of admissible schemes depend only on the port. Apply Lemma~\ref{aux:images} with $R=m(n)$ and Theorem~\ref{thm:main}.
\end{proof}

The order of quantifiers matters here. For the port under consideration we have
\[
 \exists\,x\ne a\quad\forall\,F,k,d,(l_i)_i,(Y_i)_i\quad
  \bigl(k>0\ \text{and the scheme is perfect}\bigr)
       \ \Longrightarrow\ 4k\le 2\rk Y_x+\rk Y_a ,
\]
where the field is finite and the maps are as in Definition~\ref{def:multilinear}. We use the witnesses of the subspace assertion throughout. See Appendix~\ref{app:verification} for the corresponding pointwise step in Lean.

The count includes the two constant families, in which either all coalitions or none qualify. For a proper port (empty set unauthorized and full set authorized), the infima are finite. For each qualified coalition independently, give its members independent field masks and give them the secret minus the sum of these masks as a common correction. Each member receives only its own mask and the correction for that coalition. An unauthorized set misses at least one mask in every such block, so the joint view has a law independent of the secret. Use one field element as secret. This also shows nonvacuity of the ratio assertion on proper ports.

\subsection{Enumeration and passage to classes}\label{sec:portclasses}

\begin{theorem}[Distinct ports]\label{thm:portsun}
Let $P_{n-1}$ count distinct labelled ports on $n-1$ parties and $\bar P_{n-1}$ their isomorphism classes under relabelling parties. Then
\[
 P_{n-1}\sim m(n),\qquad
 \bar P_{n-1}\sim \frac{m(n)}{(n-1)!}\sim n\,u(n).
\]

For every $\varepsilon>0$, eventually the labelled and class probabilities of every party-invariant port property differ by at most $\varepsilon$. For a uniformly chosen class of distinct ports, with probability tending to one there is a pair satisfying the subspace assertion of Theorem~\ref{thm:port}. Its row-space consequence holds for the same pair, and both ratio lower bounds follow.
\end{theorem}

\begin{proof}
With a labelled dealer fixed, the bounds of Lemma~\ref{aux:images} give $P_{n-1}\sim m(n)$.

Write $j=n-1$, $P=P_j$ and $Q=\bar P_j$. Equivariance and the maximum party-orbit size give $P/j!\le Q$. Every port class has a rooted presentation, so $Q$ is at most the number of rooted classes, asymptotic to $m(n)/j!$ by Corollary~\ref{cor:strong}. Together with $P\sim m(n)$ this proves both equivalences.

If an invariant event has labelled probability $p$ and class probability $q$, then $p\le qQj!/P$ and $1-p\le(1-q)Qj!/P$. Thus $|p-q|\le Qj!/P-1=o(1)$ uniformly. Apply this comparison to the invariant assertion that a subspace pair exists. In each representative transport that pair by the party bijection and apply the pointwise row-space argument of Theorem~\ref{thm:port}. Again the witnesses are unchanged. The qualification in Appendix~\ref{app:verification} applies to this assertion as well. The same negligible exceptional fractions apply on retaining just proper ports or just ports with every party essential, by the connected lower bound in Lemma~\ref{aux:images}.
\end{proof}
\paragraph{Symmetries of a port.}
Write $\operatorname{Aut}(\Gamma)$ for the permutations of the party set preserving qualification. We call $\Gamma$ \emph{asymmetric} if this group is trivial. The following observation applies simultaneously to every choice of the dealer in a connected matroid $M$ on at least two elements.

For $e,f\in E(M)$, restriction to $E(M)\setminus\{e\}$ gives a bijection
\[
 \{\pi\in\operatorname{Aut}(M):\pi(e)=f\}
 \longrightarrow
 \{\text{isomorphisms from }\Gamma_e(M)\text{ to }\Gamma_f(M)\}.
\]
In fact, a matroid automorphism preserves spanning, and the image of $e$ is specified. This gives a well-defined injection. Surjectivity is exactly Lemma~\ref{aux:reconstruct}, using Lehman's reconstruction theorem \cite[Lemma~(46)]{Lehman1964}. For $e=f$ the bijection identifies the stabilizer of the dealer with the automorphism group of its port.

\begin{corollary}[Different choices of dealer]\label{cor:dealers}
For almost all labelled and almost all unlabelled $n$-element matroids $M$, the $n$ ports $\Gamma_e(M)$, $e\in E(M)$, are pairwise nonisomorphic.
\end{corollary}

\begin{proof}
By the connectedness estimate in Section~\ref{sec:applications} and Theorem~\ref{thm:rigidity}, almost every labelled matroid is both connected and asymmetric. The same holds for the uniform law on classes by Theorem~\ref{thm:contiguous} (or Corollary~\ref{cor:strong}). On this event the set on the left of the bijection is empty whenever $e\ne f$.
\end{proof}

\begin{corollary}[Asymmetry of distinct ports]\label{cor:portaut}
A uniform distinct labelled matroid port on $n-1$ parties is asymmetric with probability tending to one. The same holds for a uniform isomorphism class of distinct matroid ports.
\end{corollary}

\begin{proof}
Fix the dealer label. Every connected asymmetric presentation has an asymmetric port by the stabilizer identity. The number of presentations failing connectedness or asymmetry is $o(m(n))$ by Section~\ref{sec:applications} and Theorem~\ref{thm:rigidity}. Apply Lemma~\ref{aux:images} with $R=m(n)$ and $R_c/R\to1$ to obtain the labelled assertion for distinct ports. Asymmetry is invariant under party relabelling, so the comparison in Theorem~\ref{thm:portsun} gives the assertion for classes.
\end{proof}
\Needspace{18\baselineskip}
\subsection{Unrestricted perfect sharing}\label{sec:unrestricted}

G\"urp{\i}nar and Romashchenko \cite[Theorem~2]{GurpinarRomashchenko} proved the lower bound $561/491$ for the seven-party \Va{} port $\Delta$ with two minimal qualified triples. In Corollary~\ref{add:unrestricted} we transfer their bound to almost all distinct matroid ports. The choice of dealer matters even for the numerical comparison.

Let $\sigma(\Gamma)$ be the infimum of $\max_i H(Y_i)/H(K)$ over all perfect schemes for $\Gamma$. We identify each \Va{} port by its minimal qualified triples up to relabelling and use each source's port labels.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcc@{}}
\toprule
Source & $123,145$ & $123,145,167$\\
\midrule
Beimel, Livne and Padró \cite[Theorems~25 and~22]{BLP2008} & $\sigma(V_8)\ge 11/10$ & $\sigma(V_6)\ge 10/9$\\
Metcalf-Burton \cite{Metcalf2011} & $\sigma(V_1)\ge 9/8$ & $\sigma(V_6)\ge 19/17$\\
Farràs et al.\ \cite[Table~5]{FKMP} & $\sigma(\mathcal V)\ge 33/29$ & $\sigma(\mathcal V^*)\ge 9/8$\\
G\"urp{\i}nar and Romashchenko \cite[Theorem~2]{GurpinarRomashchenko} & $\sigma(V_0)\ge 561/491$ & \textemdash\\
\bottomrule
\end{tabular*}
\end{center}

\noindent
Metcalf-Burton includes the dealer as a qualified singleton. Her upper bounds on the \emph{information rate} $H(K)/\max_i H(Y_i)$ are $8/9$ and $17/19$, respectively. G\"urp{\i}nar and Romashchenko use the term \emph{rate} in Theorem~2 of \cite{GurpinarRomashchenko}. Their equation~(6) minimizes $\max_i H(Y_i)$ with $H(K)=1$. Hence $561/491$ is a lower bound on the \emph{information ratio}, equivalent to a rate upper bound of $491/561$.

Eriksson's preprints report $559/485$ for the two-triple port \cite[Table~2 and Theorem~4.2]{ErikssonNested} and $53/47$ for the three-triple port \cite[Section~2, Theorem~2]{ErikssonCatalytic}. An author-hosted preprint by Mergen \cite{Mergen} reports $404/351$ for the two-triple port. These preprint certificates are outside our verification. We use the independently reconstructed certificate in Appendix~\ref{app:entropy} for the published bound $561/491$.

\begin{corollary}[Distinct ports and unrestricted schemes]\label{add:unrestricted}
For a uniformly chosen distinct labelled matroid port on $n-1$ parties, with probability tending to one every unrestricted perfect scheme has maximum share-to-secret entropy ratio at least $561/491$. The same holds for the alphabet ratio. Both assertions also hold under the uniform law on party-isomorphism classes of distinct ports.
\end{corollary}

\begin{proof}
\emph{The correct dealer.}
A dealer in $X$ in \eqref{five} gives three minimal qualified triples. We need the other orbit. Apply Theorem~\ref{thm:main} or the rooted assertion of Theorem~\ref{thm:unlab} to $M^*$ at the prescribed point. Duality is an involution commuting with every relabelling, so it preserves both the uniform labelled law and the uniform rooted-class law.

As in Section~\ref{sec:dual}, if the display in $M^*$ contracts $D$ and deletes $T$, in $M$ we contract $T$ and delete $D$. The dealer is now in a degree-two pair. The \hyperref[dual:parties]{correspondence with the seven parties} of $\Delta$ gives the displayed points in the order $1,2,3,6,7,4,5$. This step uses matroid duality. We make no assumption about the information ratios of dual access structures.

\emph{A single conditional entropy function.}
Let $f$ be the injection of the seven parties given by the display. Applying Lemma~\ref{lem:pointed} gives
\[
       S\in\Delta\quad\Longleftrightarrow\quad T\cup f(S)\in\Gamma_e(M)
           \qquad(S\subseteq\{1,\ldots,7\}).
\]
In particular $T$ is unqualified because the empty set is unqualified in $\Delta$. Compare the access-minor principle of \cite[Proposition~2.1]{MartiPadro}. We prove the specific inequality needed here directly.

Fix a perfect scheme for $\Gamma_e(M)$. Set $C_0=Y_T$, $S_0=K$, $S_i=Y_{f(i)}$ for $1\le i\le7$, and $M_0=\max_j H(Y_j)$ over \emph{all} host parties. For an index set $I$ put
\[
  h(I)=H(S_I\mid C_0)=H(S_I,C_0)-H(C_0).
\]
Then $h(\{0\})=H(K)>0$ and $h(\{i\})\le H(Y_{f(i)})\le M_0$ for each retained party. Perfection at $T\cup f(I)$ gives, for every party set $I$,
\[
 h(I\cup\{0\})-h(I)=
 \begin{cases}
 0 & I\in\Delta,\\
 h(\{0\}) & I\notin\Delta .
 \end{cases}
\]
These equations hold simultaneously. We need no single value of $C_0$ at which all share entropies are small.

\emph{Two conditional copies.}
Following the copy construction of \cite{GurpinarRomashchenko}, write $Z=(S_2,S_3,S_4,S_5)$ and $Q=((S_0,S_1),(S_6,S_7))$. Given $(C_0,Z)$ draw two further samples $(S_8,S_9)$ and $(S_{10},S_{11})$ from the conditional law of $Q$, independently of one another and of $Q$. Each new coordinate is a tuple. This is possible for arbitrary finite laws. For example, to join two samples on the same observation $W=(C_0,Z)$, give a pair of outcomes $\omega,\omega'$ of common value $w$ mass
\[
      \frac{p(\omega)p(\omega')}{\Pr(W=w)}
\]
on the positive support and use zero otherwise. Summing over either coordinate gives the original marginal. Iterating with a fresh sample gives the asserted conditional independence.

Extend $h$ to all twelve coordinates, always conditioning on $C_0$. The entropy of either copied pair, or either of its two parts, jointly with any subtuple of $Z$ agrees with that of the corresponding original variables. The chain rule gives
\[
 h(\{0,\ldots,11\})-3h(\{0,\ldots,7\})+2h(\{2,3,4,5\})=0.
\]
The ordinary Shannon inequalities hold for $h$ because each conditional entropy and conditional mutual information includes the same additional conditioning variable $C_0$.

\emph{The fixed-port inequality.}
Appendix~\ref{app:entropy} gives the exact positive combination of Shannon inequalities and maximum-share inequalities, together with signed multiples of the port and copy equations, yielding
\[
                   32\cdot4446\bigl(491M_0-561H(K)\bigr)\ge0.
\]
The common conditioning on $C_0$ lets us use the same combination as for the seven-party port. Setting $C_0$ constant recovers the calculation without contraction.

\emph{Both costs and both populations.}
Division by $491H(K)$ gives the entropy assertion. For a finite-alphabet encoder choose the secret uniformly and use the given distribution of the shares for each secret. Correctness and identical unauthorized view laws give a perfect joint law. Now $H(K)=\log|\mathcal K|$ and $H(Y_j)\le\log|\mathcal Y_j|$, which gives the alphabet assertion. Taking the infimum over schemes in either convention preserves the bound, with empty infimum $+\infty$. The party attaining the maximum may depend on the scheme.

For either labelled presentations or rooted classes the probability of missing the dual display tends to zero. Apply Lemma~\ref{aux:images} in that law. Relabelling transports schemes and costs, so the class assertion holds for every representative.
\end{proof}

\paragraph{Two ways to handle contraction.}
One can also apply the published fixed-port inequality to independent products of schemes conditioned on individual positive-probability values of $Y_T$. Choosing the multiplicities in proportions tending to the fibre probabilities and dividing by the number of factors gives the maximum of the seven averaged entropies. The proof above follows the formal argument by constructing both copies with $Y_T$ in the conditioning variable from the outset. It requires no product limit.

\subsection{Statistical secret sharing}\label{sec:stat}

To quantify the effect of errors on the largest share, we use the difference between the least uncertainty about the secret left to an unqualified set and the greatest uncertainty left to a qualified set. In the notation of Definition~\ref{def:stat}, write
\[
 a=\min_{B\notin\Gamma} H(K\mid Y_B),\qquad
 b=\max_{A\in\Gamma} H(K\mid Y_A),\qquad
 d=a-b=s(1-\delta_{\rm priv}-\delta_{\rm rec}).
\]
The difference $d$ is the nominal capacity of Jafari and Khazaei \cite[Section~4]{JK}. Write $c=561/491$.

\begin{theorem}[Entropy bound with errors]\label{thm:robust}
Choose uniformly among the distinct labelled matroid ports on $n-1$ parties or uniformly among their isomorphism classes under party permutations. With probability tending to one, the port is proper and every finite joint law of a secret of positive entropy and the shares satisfies
\[
  \max_{i\in P} H(Y_i)\ge c\,d,\qquad
  \rho_H\ge\frac{561}{491}(1-\delta_{\rm priv}-\delta_{\rm rec}).
\]
The event is independent of the scheme and the errors. In the class law the assertion holds for every representative. The inequalities hold deterministically for $\Delta$ and every access structure having $\Delta$ as an access-structure minor.
\end{theorem}

\paragraph{The fixed-port implication.}
The finite bound for $\Delta$ follows from Peng \cite[Theorem~5.1 and Corollary~5.2]{Peng} and G\"urp{\i}nar and Romashchenko \cite[Theorem~2]{GurpinarRomashchenko}. Indeed, use the conditional table $h$ of Section~\ref{sec:unrestricted} on the seven retained parties and the secret. It is almost entropic by Section~\ref{sec:entropy-gap}. Its gap $d(h)$ is at least $d$, since each coalition in the minor tests the corresponding coalition $T\cup f(U)$ in the host. If $d>0$, Peng's theorem gives perfect schemes for $\Delta$ with asymptotic log-alphabet costs at most $h(\{i\})/d(h)$ simultaneously, up to arbitrarily small slack. The perfect lower bound therefore gives $\max_i h(\{i\})\ge c\,d(h)$. Equivalently, in Peng's Corollary~5.2 the weighted difference of uncertainties is at least $d(h)$, the weighted share cost is at most the maximum, and the optimal perfect information rate is at most $1/c$. The linear inequality extends to the closure by continuity.

Our direct proof uses only the polymatroid and copy constraints of Appendix~\ref{app:entropy} once the conditional copies are formed. We change all three copies of the secret while preserving the equations used by the same integer certificate. This also lets us examine the two losses separately.

\begin{proof}[Proof of Theorem~\ref{thm:robust}]
Take as our event that $\Delta$ is an access-structure minor. The proof of Corollary~\ref{add:unrestricted} establishes this event under both laws, before a scheme is chosen. It uses the prescribed dealer in the dual, hence the port with minimal qualified triples $123$ and $145$, and Lemma~\ref{aux:images} for distinct images. Every such host is proper since $\varnothing$ fails and the full set qualifies in $\Delta$.

Fix a witness $T,f$ and use $C_0,S_i,h$ as in that proof, now for an arbitrary finite joint law. Put $m=\max_{1\le i\le7} h(\{i\})$. For $U\subseteq\{1,\ldots,7\}$,
\begin{equation}\label{eq:gap-tests}
 h(U+0)-h(U)=H(K\mid Y_{T\cup f(U)})
 \begin{cases}
 \ge a & U\notin\Delta,\\
 \le b & U\in\Delta .
 \end{cases}
\end{equation}
We keep the average over $Y_T$. Fixing a value of $Y_T$ need not preserve the error guarantees.

If $d\le0$ the claim is immediate. Otherwise Lemma~\ref{lem:modify} changes the conditional table and its copies into a polymatroid with secret rank $d$, exact port equations and retained share ranks at most $m$. The grouping after that lemma preserves all the constraints of Lemma~\ref{lem:integer}. Hence $491m\ge561d$. Since $m\le\max_i H(Y_i)$, division by $s$ gives the ratio bound. For $\Delta$ itself take $T=\varnothing$ and $f$ the identity.
\end{proof}

\begin{corollary}[Uniform statistical bound]\label{cor:stat}
On the same event under either law in Theorem~\ref{thm:robust}, and deterministically whenever $\Delta$ is an access-structure minor, every statistical scheme of Definition~\ref{def:stat} with $q\ge2$, $0\le\varepsilon\le1$ and $0\le r\le1/2$ satisfies
\[
 \rho_A\ \ge\ \rho_H\ \ge\
 \frac{561}{491}\left(1-\varepsilon-\frac{h_2(r)+r\log(q-1)}{\log q}\right)
 \ \ge\ \frac{561}{491}\bigl(1-\varepsilon-h_2(r)\bigr),
\]
where $h_2(r)=-r\log r-(1-r)\log(1-r)$ with $0\log0=0$.
\end{corollary}

\begin{proof}
Lemmas~\ref{lem:tv} and~\ref{lem:fano} bound $\delta_{\rm priv}$ by $\varepsilon$ and $\delta_{\rm rec}$ by $(h_2(r)+r\log(q-1))/\log q$. Apply Theorem~\ref{thm:robust} and the alphabet comparison following Definition~\ref{def:stat}. For the last inequality, concavity gives $h_2(r)\ge2r$ on $[0,1/2]$, and $(q-2)^2\ge0$ gives $q-1\le q^2/4$. Hence $r\log(q-1)\le h_2(r)(\log q-1)$, with equality for a one-bit secret.
\end{proof}

In particular, for every $\varepsilon_n,r_n\to0$ in these ranges and every fixed $\eta>0$, the fraction of ports admitting a scheme of either cost below $561/491-\eta$ tends to zero. Indeed, the last bound is uniform in $q$. We can take the infimum over all schemes and secret lengths on each good port first, with empty infimum $+\infty$. The party witnessing the bound may depend on the scheme.

\subsection{Access-structure minors and both multilinear costs}\label{sec:access}

The transfer to ports also applies to the target families of Section~\ref{sec:families}. This allows us to use a lower bound for any fixed target port whose dealer is a nonloop.

\begin{corollary}\label{cor:ports}
Fix a target $H$ from Theorem~\ref{thm:summary} with a dealer $x$ that is not a loop, equivalently $\varnothing\notin\Gamma_x(H)$. Among distinct matroid ports on $n-1$ parties, almost every port $\Gamma$ satisfies
\[
  \Gamma_x(H)\text{ is an access-structure minor of }\Gamma,\qquad
  \Rrank(\Gamma_x(H))\le\Rrank(\Gamma),\quad
  \Rlen(\Gamma_x(H))\le\Rlen(\Gamma).
\]
In either model of Theorem~\ref{thm:window}, count the distinct ports of hosts in that model. The same conclusion holds for every fixed sparse paving target with a nonloop dealer. Each assertion holds for uniform labelled ports and uniform party-isomorphism classes, both for the entire image and for the image restricted to ports with all parties essential.
\end{corollary}

\begin{proof}
Fix the host dealer at zero by relabelling. For general hosts apply Theorem~\ref{thm:many} with the prescribed role $x$ and for the two restricted models apply Corollary~\ref{cor:growing}. These statements cover the corresponding rooted class laws. Lemma~\ref{lem:pointed} gives the required access-structure minor. Since $x$ is a nonloop, the contracted parties form an unauthorized coalition. The retraction in the proof of Proposition~\ref{par:retract} preserves the secret and the share lengths of the retained parties, and cannot increase their ranks. This proves both inequalities. Apply Lemma~\ref{aux:images} to the whole image and to the all-essential image in each law.
\end{proof}

\section{Open questions}\label{sec:questions}

\subsection{Which sparse paving minors occur almost surely?}\label{oq:minor}

Fix a sparse paving matroid $H$. Does the probability that $M$ contains an $H$-minor tend to one as the size of the uniformly chosen host $M$ tends to infinity? Conjecture~1.7 of Mayhew et al.~\cite{MNWW} and the corresponding question for a uniform sparse paving host \cite[Conjecture~8.3.1]{PolThesis} remain open. Theorem~\ref{thm:summary} covers the families in Section~\ref{sec:families}. Even the case in which $H$ is the Fano plane remains open in both populations. Can one control the two defects in Corollary~\ref{cor:exception} for this target?

\subsection{Can every host element play a prescribed role?}\label{oq:roles}

Fix a nonempty target $H$ in Theorem~\ref{thm:summary} and an element $x$ of $H$. Under the unrestricted uniform labelled and unlabelled laws, does almost every host $M$ satisfy
\[
 \text{for every }e\in E(M)\text{ there is a display }(T,\phi)
       \text{ of }H\text{ in }M\text{ with }\phi(x)=e\,?
\]
The display may depend on $e$. Even for the degree-three role in the \Va{} matroid, the argument of Section~\ref{sec:point} bounds the probability of failure at a point chosen before sampling. It does not rule out a small exceptional set of points that depends on $M$. Corollary~\ref{cor:growing} gives simultaneous coverage under the two restrictions of Section~\ref{sec:window}.

\subsection{How many matroids admit a multilinear representation?}\label{oq:multi}

For the count $\ML(n)$ in Section~\ref{sec:rep}, Corollary~\ref{cor:multilinear} gives $\ML(n)=o(m(n))$. Does
\[
                         \log\log\ML(n)=(1-o(1))n
\]
hold? This is the first question in Open Problem~1.5 of Farràs~\cite{F26}. The estimate on the proportion alone does not determine the double logarithm.
\subsection{How close can a typical rank function be to an entropy function?}\label{oq:entropy}

Corollary~\ref{cor:ae} gives an absolute lower bound in the maximum norm. What is the typical order of $d_\infty(\rk_M,\mathcal E_{E(M)})$? In particular, is there an absolute constant $K$ such that this distance is at most $K$ with probability tending to one? Here we use the unscaled rank function. The comparison in Corollary~\ref{cor:strong} allows us to ask the question under either law.
\subsection{Which symmetries predominate among symmetric matroids?}\label{oq:sym}

Condition a uniform labelled matroid on having a nontrivial automorphism group. Does the conditional probability that the group is generated by a single transposition tend to one \cite[Conjecture~4.10]{Sym}? Theorem~\ref{thm:rigidity} bounds the size of the whole symmetric population. The conditional question asks how that population is distributed among the possible automorphism groups.
Corollary~\ref{cor:dealers} uses only the case of a trivial group. For a connected matroid the dealer orbits are precisely the isomorphism classes of its ports, by Section~\ref{sec:portclasses}. Thus the orbit structure is also relevant to the exceptional matroids.
\subsection{Must the information ratio grow for almost all ports?}\label{oq:cost}

The bounds $4/3$ and $561/491$ in Section~\ref{sec:ports} come from ports on seven parties. For a uniform distinct matroid port $\Gamma$ on $n-1$ parties, is there a function $g(n)\to\infty$ such that
\[
                  \Pr\bigl[\rho_{\ML}(\Gamma)\ge g(n)\bigr]\longrightarrow 1\,?
\]
Does such a bound hold for unrestricted perfect schemes, with $\sigma(\Gamma)$ of Section~\ref{sec:unrestricted} in place of $\rho_{\ML}(\Gamma)$? In each question the secret size is unrestricted and the function may depend on the model. Theorem~\ref{thm:portsun} allows either the labelled law or the law on isomorphism classes of distinct ports.

Corollary~\ref{cor:stat} shows that a constant bound persists uniformly in the secret size when the two errors vanish. The same question about growth can therefore be asked for statistical schemes with prescribed vanishing error budgets. The witnesses of Section~\ref{app:signs} concern only particular relaxations on the fixed port.

\clearpage\appendix
\section{Residual records and exceptional inputs}\label{app:records}

Section~\ref{sec:inputs} constructs the record and the two decoders used in Lemma~\ref{lem:threshold}. Section~\ref{sec:typical} varies the cutoff to prove Lemma~\ref{aux:typical}. Finally, Section~\ref{app:restore} restores loops and coloops in the counts for Theorems~\ref{thm:largeaut} and~\ref{thm:rigidity}.

\subsection{Construction of the record}\label{sec:inputs}

Use the notation of Section~\ref{sec:records}. An exchange array at $v$ has rows indexed by $i\in v$, columns indexed by $j\notin v$, and entry $v-i+j$.

For $r,n-r\ge n/3$, scan the nonbases by maximum degree, stopping when every residual degree is below $n/4$. At a positive query record $v$. If its entire closed neighbourhood is dependent, use a tag certifying that neighbourhood. Otherwise $v$ has a basis neighbour, so $\rk_M(v)=r-1$. Record the unique circuit $C$ contained in $v$ and the hyperplane $H=\cl_M(v)$. Here we take the closure of the whole nonbasis $v$ since $\cl_M(C)$ may be smaller.

Indeed, deleting the element exchanged to obtain a basis neighbour leaves an independent $(r-1)$-set. Adding the deleted element back gives the unique circuit $C$ in $v$. For every neighbour $w=v-i+j$ we have
\[
      w\text{ is dependent}\quad\Longleftrightarrow\quad
        C\subseteq w\ \text{ or }\ w\subseteq H .
\]
If $i\notin C$, the circuit survives. If $i\in C$, then $v-i$ is independent of size $r-1$ and hence a basis of $H$. Thus $w$ is dependent exactly when $j\in H$. Neither certificate can certify a basis, even outside the neighbourhood.

The header comprises the rank and three unordered lists (positive positions, tagged lower certificates and upper certificates), padding unused certificate fields by harmless entries or omitting them. Replay fixes all answers outside the remaining domain. When $\min(r,n-r)<n/3$, the entire layer size is exponentially smaller than $C_n$ by the binomial tail. Give all nonbases directly as lower certificates of size $r$, with no residual domain.

Each list needs at most $Q=\lfloor(512+6l)C_n/n^2\rfloor$ entries. Below size $128C_n/n$ each positive removes at least $n/4$ positions. Above this size, if the current size is greater than $aC_n/n$ for $a\ge128$, average degree is at least $an/5$ by counting through $(r-1)$-sets, using $r(n-r)\ge 2n^2/9$. Each range from $2aC_n/n$ down to $aC_n/n$ therefore costs at most $6C_n/n^2$ positives eventually, and $l$ ranges suffice. Since $C_n\ge 2^n/(n+1)$, the binomial sum bound gives at most $(6+9l)Q$ bits for the three lists from universes of size at most $2^{n+1}$, for all large $n$. Indeed $2^{n+1}/Q\le n^3$ eventually and $\sum_{j\le Q}\binom{2^{n+1}}j\le (4n^3)^Q$. Even including rank, the cost is at most $\zeta_n$ since the leading coefficient is $54<57$.

We detail the reduced-input replay behind \cite[Lemmas~2.10 and~3.1--3.3]{PvdP}. Among compatible reduced inputs call a nonbasis live if it is a basis in some other compatible input. At a live $v$ at least one whole row and one whole column of the exchange array are outside the residual domain, by its degree bound. Both lines contain a basis, since a reduced matroid in which $v$ is a basis allows an exchange in every row and column. In any compatible input with $v$ dependent, a dependent entry forces its whole row or column dependent, according as the intersection is dependent or spans the union. Thus a dependent entry on the decided column forces its row, and one on the decided row forces its column. These two lines determine all dependent neighbours. Also any dependent neighbour forces a line containing a basis in the alternative input, hence containing another live nonbasis in the original input. An isolated live nonbasis is therefore globally isolated.

Take $W_0$ to be the isolated live nonbases and $t$ the number of other live components. Choose one representative from each of the latter, giving at least $2^t$ stable transversals. The positions that could be bases depend only on the header and rank. Starting at representatives, the two-line rule propagates through the live components. With $T$ alone we obtain all nonbases except the isolated live ones, and deleting isolated vertices then gives $U$. With $T\cup W_0$ the same propagation gives all nonbases, including the positions forced by the header. This proves both decoding properties.

\subsection{The moving cutoff for joint typicality}\label{sec:typical}

For clarity we include the moving-threshold argument for \eqref{typical}, which is consistent with \cite[Theorems 3.4, 4.10 and 5.3]{PvdP}. Compare the mass and girth estimates in \cite[Theorem~4.5 and Lemma~4.9]{PvdP}. Put $z=4^g$ and $p=D_n/(1024lz)$. Since $z^2\le n$, eventually $p\ge n^2$ and $\zeta_n\le p/4$. Repeating the multiplicity count above $p$ bounds that part by $2^{\zeta_n-p}s(n)$. At or below $p$ the number of possible $U$ at one rank is at most
\[
  2^{\zeta_n}\sum_{j\le p}\binom{C_n}j\le 2^{6lp},
\]
since $C_n/p\le1024nlz$ and the binomial sum bound applies. This estimate is direct and needs no uniformity in a varying $\kappa$ in Lemma~\ref{lem:threshold}.

For a fixed $U$ there are at most $2^{D_n-8lp}$ choices of $W$ leading to failure of \eqref{typical}, eventually. Outside the large ranks use the $0.9D_n$ bound. At a large rank, deficient $W$ are covered by \eqref{eq:short} with $\kappa=1/5$ and $f(1/5)<0.99$. If girth fails, every position containing a fixed dependent set of size $j<g$ lies in $U$, since each has an adjacent such extension. There are at least $N4^{-j}\ge N/z$ of them by the consecutive ratios in this band. The disjoint-base failure gives the same conclusion by complementation. For such a $U$, fix a stable sum class in $U$ of size at least $N/(nz)\ge D_n/(4z)$. Adding arbitrary subsets to $W$ gives stable sets and one recovers $W$ by deleting $U$. Thus there are at most $2^{D_n-D_n/(4z)}$ choices. These savings absorb the sum of the two bad cases. The product with $2^{6lp}$, summed over ranks, is $o(s(n))$.

Finally $2^{\lfloor j/2\rfloor}m(j)\le 2m(j+1)$ by the principal extension argument of \cite[Proposition 2.2]{MNWW}. By duality at least half the inputs have rank at least $j/2$. Distinct subsets of a fixed basis span distinct flats, and extending freely on each flat gives different extensions, since the subsets spanning the new point are exactly those whose closure contains the flat. Deletion recovers the original. The $2n\,m(n-1)$ upper bound on hosts with a loop or coloop is therefore $o(m(n))$. See also \cite[Theorem~2.3]{MNWW} for labelled loop and coloop rarity. This proves joint typicality in the full labelled population and eventual positivity of its denominator.

\subsection{Restoring loops and coloops}\label{app:restore}

Suppose the reduced count with the support cutoff under consideration is at most $m(n)^{1-6u}$ for all sufficiently large $n$, as in Section~\ref{sec:support}, where $u=2^{-18}$. The following argument works both for support at least three and for positive support.

A unique loop or coloop is fixed, and removing it leaves a reduced matroid with all moved points retained. This costs at most $2n\,m(n-1)^{1-6u}$. Two or more such points cost at most $4\binom n2m(n-2)$. To bound the last count, every reduced layer on $j$ points has size at most $2^{\zeta_j+2.01 b_j}$ by using one stable union and a header. For all sufficiently large $j\le n-2$, the total reduced count at $j$ is at most $m(n)^{7/10}$, by eventual monotonicity of $b_j$, $b_{n-2}/b_n\to1/4$, and $D_n\ge b_n$. The finitely many smaller sizes are absorbed as $n$ grows. Iterating the bound by the reduced count plus $2j\,m(j-1)$ gives $m(n-2)\le ((n-1)!)^2 m(n)^{7/10}$ eventually. Since $m(n-1)\le m(n)$ by adjoining a loop, the sum of all three cases admits the saving $4u=2^{-16}$. This proves the asserted power bound and the factorial limit.

\section{Two further arguments for transpositions}\label{app:swaps}

Section~\ref{app:alternate} gives a second proof of the transposition estimate in Theorem~\ref{thm:rigidity}. It groups stable sets by their scan records. Section~\ref{sec:blocked} proves Lemma~\ref{lem:blocked}, which describes how a nonsingleton component can prevent an insertion at a given index.

\subsection{An alternative proof of the swap estimate needed for asymmetry}\label{app:alternate}

We prove \eqref{eq:inv} for a transposition at large ranks without using the conclusion of Lemma~\ref{lem:jensen}. Use the partition, scan and definition of a safe index from Section~\ref{sec:rigid}. We need only the deterministic fact that at most $o(D)$ indices fail the safety tests, which follows from \eqref{sizeA} by the two incidence counts there.

\begin{proof}[Second proof of the transposition step]
Group invariant stable sets by the positive record $S_*$ of the full scan. The record determines $A_*$ and all safe indices. At least $3D/4$ indices are safe eventually. A largest residue class of the corresponding $B+e$ gives $q\ge3D/(4n)$ pairwise nonadjacent positions. For each position the possible conflicts in every original set of the group lie in a fixed set of size at most two.

Process these positions in order. Keep each current set and also form the set obtained by clearing its conflicts and inserting the current position. The new branch has at most four preimages per output, since only two possible old bits were lost. The branches are disjoint by membership of the inserted position. Earlier insertions are mutually nonadjacent and create no further conflicts. Hence the family grows by a factor at least $(5/4)^q$. All final sets are stable. In a large rank, $q\log(5/4)\ge q/4\ge D_n/400$. This bounds the original group by $2^{D_n-D_n/400}$. Sum over the $2^{o(D_n)}$ query records to get \eqref{eq:inv} eventually. The common support-three and reduced-input arguments give the same exponent $2^{-16}$.
\end{proof}

\subsection{A blocked index at arbitrary rank}\label{sec:blocked}

For completeness we isolate the obstruction caused by nonsingleton components in the layer decomposition of \cite[Section 4.1]{Sym}. Neither transposition argument needs this lemma. Use the notation $V_0,V_e,V_f,V_2,R_B,Q_B$ of Section~\ref{sec:rigid}, now at any rank. For a matroid fixed by the swap of distinct $e,f$ put
\[
 G=(V_0\cup V_2)\setminus\nb[U],\qquad
 \nb[U]=\bigcup_{u\in U}\nb[u].
\]

\begin{lemma}[Blocked indices]\label{lem:blocked}
For every set $B$ avoiding $e,f$ with $|B|+1=r$, if $\nb[B+e]\cap U\ne\varnothing$, then $G\cap R_B=\varnothing$ or $G\cap Q_B=\varnothing$.
\end{lemma}

\begin{proof}
Take $Y\in U\cap\nb[B+e]$. If $Y\in R_B\cup Q_B$, its entire clique is excluded. If $Y=B+e$ or $B+f$, both cliques are excluded. The only remaining case is $Y=B'+e$ with $B'=B-b+x$ for $b\in B$, $x\in P\setminus B$. Also $B'+f\in U$.
If $B'$ is dependent, $B+x$ is a nonbasis adjacent to $Y$, hence belongs to $U\cap R_B$. If $B'$ is independent, both $e$ and $f$ lie in its closure. Thus $(B-b)\cup\{e,f\}$ is a nonbasis adjacent to $Y$, so belongs to $U\cap Q_B$. In each case a whole clique is excluded.
\end{proof}

\section{Encoding one component and counting centres}\label{app:components}

Section~\ref{app:replace} proves the replacement estimate of Lemma~\ref{lem:component}. The \hyperref[sec:two]{initial record} and the \hyperref[sec:replacement]{signals} provide the data used by the \hyperref[sec:decode]{queue decoder}. Section~\ref{sec:small} completes the proof of Proposition~\ref{prop:clean} by bounding the pool of centres shared by the short components.

\subsection{The weighted replacement argument}\label{app:replace}

Fix the central rank, $t\ge t_0$, and a root $u_0$. We count the messages compatible with a fixed output after specifying the replacements and their decoding rule.

\begin{proof}
We give the construction in stages. Use the matroid with exactly $K$ as nonbases. It inherits both girth conditions, since its basis family and its dual basis family only grew. All centres and ranks in the construction refer to this matroid. Write $Y$ for the \emph{entire} output nonbasis family. Once we recover $K$, the original family is $Y\cup K$. The useful boundary condition is
\begin{equation}\label{eq:boundary}
  u\in K,\quad w\in Y\cap\nb[u]\quad\Longrightarrow\quad w\in K .
\end{equation}
Indeed no other component touches $K$.

\subsubsection*{Centres and their cost}
A lower centre is a circuit $C$ of size $r-a$ with $a\ge1$. Its slots are the positions containing it. An upper centre is a hyperplane of size $r+a$ with slots the positions it contains. The weight $a$ is the distance of the size from $r$. Weight one means ordinary, larger weight means large. Complementation in the dual interchanges the two types. Opposite centres are incident when the lower one is contained in the upper one. Two adjacent nonbases share a centre. Either their intersection contains a circuit, or it is independent and spans a hyperplane containing their union. All slots of each centre belong to $K$.

Put $b=\lfloor L\rfloor+1$, $h=b^2$ and $a_0=\lfloor b^2/2^{22}\rfloor$. We work throughout at sufficiently large $n$, so $g\ge b/8$. We describe a common initial record on both sides, and a short list of centres to be disclosed during decoding.

For a circuit $C$ of weight $a$, let $l_i$ count its extensions by $i$ elements having rank $|C|-1+i$, for $0\le i\le a$. Every extension counted at $i<a$ admits at least $g+a-i$ further choices. Extend its closure in rank up to a hyperplane, reserving one new point per rank step and at least $g$ points outside the hyperplane. Double counting gives
\[
 (i+1)l_{i+1}\ge (g+a-i)l_i .
\]
At $i=a$ the extended position has a unique circuit. Thus $\sum_C l_a\le t$ on the lower side, and the dual sum also has this bound.

For each set of at most $n/1024$ labels record whether it is a circuit, and the rank of its complement. Do this also in the dual. Call a lower circuit early when its closure misses at most $n/1024$ labels. It is certified dependent in every candidate with that record. Indeed, if $F=\cl(C)$ misses few labels, its rank, recorded as the rank of a complement, certifies $\rk C\le\rk F<|C|$. Otherwise $l_1\ge n/1024$. For $a\ge3$ the recurrence gives
\[
 l_a\ge \frac{n}{1024a}\binom{g+a-1}{a-1}\ge a n a_0 .
\]
For the last inequality use the term $\binom{g}{2}\binom{a-1}{2}$ in the binomial convolution, $g\ge b/8$ and $a^2\le5(a-1)(a-2)$.

There is an extra record for weight two. Put $s=r-2$, let $\mathcal F$ be the rank-$s$ flats missing at most $h$ labels and let $\mathcal J$ comprise the intersections of distinct members of $\mathcal F$. On
\[
 \mathcal D=\{X: |X|=s,\ X\subseteq F\text{ for some }F\in\mathcal F,
                    \quad |X\setminus J|\ge2\text{ for all }J\in\mathcal J\}
\]
record the dependent sets as a family. A non-early weight-two circuit with $l_2<2na_0$ belongs to this domain. Otherwise, if it lies in no such flat, each first extension has more than $h$ possible second extensions, so $2l_2\ge h n/1024$, a contradiction. Moreover, if $|C\setminus J|\le1$, then $J$ contains $C$ since it is flat and any deletion from $C$ spans $C$. Since $\rk C=s-1$ and $\rk J\le s-1$, this forces $\cl(C)=J$. The intersection misses at most $2h\le n/1024$ labels, putting $C$ in the early case.

Call the large lower centres that are neither early nor in the extra record exceptional. Their weights sum to at most $t/(na_0)$, by the bounds on $l_a$. Record the same data in the dual, so the total exceptional weight on both sides is at most $2t/(na_0)$.

\subsubsection*{Counting the initial records}\label{sec:two}
We show that the log of the number of possible initial records is at most $2\lfloor t/(128n)\rfloor$. If $t<2^{n/8}$ all the first answers are forced and the extra families are empty. Indeed a nonspanning set missing at most $n/1024$ labels already contains at least $2^{n/8}$ positions in the central band, and a small circuit gives the dual obstruction. Otherwise the first answers on either side cost $O((n+2)\sum_{j\le n/1024}\binom nj)=o(t/n)$ bits. If $\mathcal F$ is nonempty then $t\ge\binom{n-h}r=2^{n-o(n)}$. Specifying $\mathcal F$ and hence the domain costs $2^{o(n)}$ bits, by listing small complements.

Here are details of the compression of the dependence record. For $j\le r$ call a $j$-set near the flats if it has at most one point outside some $F\in\mathcal F$. There are at most $4^{r-j}t$ such sets for $s-2\le j\le r$. At rank $r$ all are nonbases. At each lower level at least $n/4$ extensions preserve nearness and each extension has at most $n$ predecessors.

For $X\in\mathcal D$, call $x\in X$ exposed if $X-x$ violates the margin of two at some $J\in\mathcal J$. Sets with $\ge n/16$ exposed points number $O(th^2/n^2)$. In fact removing two exposed points gives $\Omega(n^2)$ different near $(s-2)$-sets per such $X$. To reverse, select by a fixed rule a $J$ with fewer than two current points outside it and restore one missing point outside $J$. There are at most $2h$ choices and there is a correct choice by the original margin. While a removed point remains missing, its witness still permits this step. Two steps prove the count. We can pay one bit for each such exceptional set.

Each other $X$ has at least $n/4$ facets $P=X-x$ satisfying the margin. Each such $P$ determines a unique containing $F\in\mathcal F$. The sets $P+y$ with $y\notin F$ are distinct over all these facets and choices. For different flats a coincidence would put all but at most one point of $P$ in their intersection. For equal flats $y$ is readable. These are near $s$-sets and there are at least $g$ choices per facet. Hence there are $O(t/b)$ different facets.

On the remaining domain query a maximum-degree vertex in the induced Johnson graph, breaking ties deterministically. With $q$ vertices left, counting through the facets and applying Cauchy--Schwarz gives average degree at least $c_1 n^2 bq/t-n$ for an absolute $c_1>0$. Stop with at most $\lfloor t/(4096n)\rfloor$ vertices. Before stopping the positive term dominates $2n$ eventually. An independent answer deletes the queried vertex alone. A dependent answer deletes its closed neighbourhood and supplies at most two flat-rank certificates. For rank at most $s-2$ the closure suffices. For rank $s-1$ use the closure of the set and that of its unique circuit. A neighbour is dependent exactly when the removed point is outside the circuit or the new point is in the closure of the set. In each case a dependent neighbour exceeds one recorded rank within its flat. No independent set can do so. The two-flat certificate is due to Bansal, Pendavingh and van der Pol \cite[Lemma~18]{BPvdP}. See also \cite[Lemmas~2.9--2.10]{PvdP}. We use it on this restricted domain and count its replay cost below.

In each dyadic size range there are $O(t/(n^2b))$ positive queries, and there are $O(b)$ ranges since $|\mathcal D|\le16t$. Unordered lists of positives and certificates allow replay and determination of every deleted bit. Their logarithmic cost is
\[
 O\left(\frac{t}{n^2}\log\frac{n^3 2^n}{t}\right)=o(t/n)
\]
by the binomial sum bound and $t\ge 2^{n-o(n)}$ whenever this record is needed. Adding the final bits and the exceptional bits proves the claimed allowance, including the dual side.

\subsubsection*{Ordinary centres and signals}\label{sec:replacement}
Form the incidence graph on ordinary centres. Its active vertices have positive degree. There are at most $16t/n$ of them. Indeed an active lower circuit has closure of size at most $r+1$, so $l_1\ge n-r-1$, and we can count dually. A slot of an ordinary centre is \emph{private} if no opposite centre covers it. This test includes large opposite centres, even though only ordinary centres are vertices of the graph. For a lower circuit $C$ such a slot $C+x$ has rank $r-1$ and is a hyperplane. Lower rank would allow extension to a larger nonspanning set, and a larger closure would itself be an opposite centre. Thus $C$ is its unique circuit and $C$ is closed. By duality a private slot belongs to just one centre of either kind.

\Needspace{9\baselineskip}Use the following classification, in the order stated.
\begin{itemize}
\item A centre is rich if it has at least $b/16$ private slots. Let $\ell$ be the number of rich centres.
\item Of the others, call a centre pending if its ordinary degree $d$ is less than $2a_0^2$ and it has at most one incident large centre.
\item Each remaining centre has at least two incident large centres or ordinary degree at least $2a_0^2$.
\end{itemize}
A pending lower centre $C$ has exactly one incident large hyperplane $H$. Indeed the ordinary neighbours account for at most $2d$ slots and the private slots for fewer than $b/16$. This is less than $n-r+1$, so the remaining slots require a large neighbour. By the definition of pending there is at most one. Hence
\[
 b/8\le g\le n-|H|\le 2d+b/16\le n/1024.
\]
In particular $d\ge b/32$, and $H$ is identified by the dual small-circuit record. The dual statement holds for upper centres.

Among components of the ordinary graph containing a pending vertex, call one linked if some pending vertex has a non-rich ordinary neighbour, and unlinked otherwise. Components without pending vertices are in neither class. There are at most $512t/(nb)$ linked components, by counting active neighbours of one pending vertex per component. There are at most $32\ell/b$ unlinked ones, since in them all such neighbours are rich.

For a linked component choose an ordinary edge from a pending $C$ to a non-rich $Y_1$, working dually if necessary so $C$ is lower. Choose $x\in Y_1\setminus H$ with $H$ as above. The slot $C+x$ has rank $r-1$ since $x\notin\cl(C)$, unique circuit $C$, and closure $Y_1$. It is covered by exactly these two centres. Call any slot so obtained a signal for the component.

Our family consists of \emph{all} replacements by stable subsets of $K$ containing a private slot for each rich centre and a signal for each linked component. Both conditions can be tested on $Y$, since the indicated slots lie in $K$ and $Y\cap K$ is the retained subset. Legality follows from Lemma~\ref{lem:legality}. One chosen signal per linked component and one private slot per rich centre are mutually compatible, since adjacent nonbases share a centre and the signal endpoints are not rich. For $4n\ell<t$ discard all slots of the rich centres and the two endpoints per chosen signal when looking for extra positions. This removes at most $n\ell+1024t/b\le t/2$. Partition the rest by label sum modulo $n$. A largest class is stable, and any subset of it can be added. Fix the signals and class before varying the private slots. Each choice is readable for the fixed input. With $p=\lfloor b/16\rfloor$ this proves
\begin{equation}\label{outputs}
 |\mathcal R(M,u_0)|\ge p^\ell
   \begin{cases}2^{\lfloor t/(2n)\rfloor}&4n\ell<t,\\1&4n\ell\ge t.\end{cases}
\end{equation}

\subsubsection*{The auxiliary disclosures}
Select a set of at most $64t/(na_0)$ active vertices so that each vertex of degree at least $2a_0^2$ is selected or has at least two selected neighbours. Here is the two-pass argument. For a collection of requests, each with at least $a_0^2$ acceptable neighbours in the active set $U_0$, minimize
\[
  a_0|R|+\#\{\text{requests missed by }R\},\qquad R\subseteq U_0 .
\]
Comparison with the empty set gives $|R|\le |U_0|/a_0$. Adding a vertex could cover at most $a_0$ missed requests by minimality. Counting missed incidences thus gives at most $|U_0|/a_0$ misses. Add the requesting vertices of these misses. Run this pass first on the high-degree vertices and then for those still having at most one selected neighbour, excluding first-pass selections from the acceptable neighbours. The union has the stated size and property.

The special list consists of the exceptional large centres, the selected vertices and every rich centre covering $u_0$. There are at most two of the last kind, since a rich lower circuit is closed and is the unique circuit in every slot, and dually. The sum of weights on this list is at most $66t/(na_0)+2$. Make all choices by fixed rules for each possible input.

\subsubsection*{Decoding by a queue}\label{sec:decode}
The decoder is given $n,r,u_0,t,Y,\ell$ and the initial record. Enumerate the connected families $D$ of $t$ nonbases containing $u_0$ that alone define rank-$r$ matroids with both girth bounds, the given record and $\ell$ rich centres. Require \eqref{eq:boundary} with $D$ in place of $K$. For each candidate $D$, form its centres and incidence graph in the matroid with nonbases $D$. Retain $D$ only if both of the following hold.
\begin{enumerate}
\item For every rich centre of $D$, the output $Y$ contains a private slot of that centre.
\item For every linked component of the ordinary incidence graph of $D$, the output $Y$ contains a signal for that component.
\end{enumerate}
The witnesses may depend on $D$. The true $K$ belongs to this finite pool by construction. The inequality $t\ge2^{25}nb$ used in the size estimates holds eventually. Enumeration need not be efficient.

A set below size $r$ is certified if it is dependent in every surviving candidate. Above size $r$ the condition is nonspanning in every candidate. A position is eligible if it is the root or a slot of some such certificate. A centre is known if it is a centre of the indicated type in every candidate. Keep a set $J$ of disclosed centres, initially empty, and a first-in first-out queue starting with the root. Append newly eligible unfinished positions without duplication, in a fixed order. Eligibility persists as the pool shrinks.

At the head $u$, each candidate proposes one reply by a fixed rule. It selects any one of the following requests if possible.
\begin{enumerate}
\item An undisclosed special centre $x$ with $|x\triangle u|\le a(x)+2$, where $a(x)$ is its weight.
\item A pending centre covering $u$ whose unlinked component is disjoint from $J$.
\end{enumerate}
The encoder supplies the true reply. Retain exactly the candidates proposing it. For a centre reply put it in $J$ and keep $u$ at the head. A null reply finishes $u$. All disclosures are now known. At any finished position neither request is outstanding in any surviving candidate, since $J$ only grows. Each null reply costs one of at most $t$ positions. A centre reply spends a special weight or settles a previously untouched unlinked component. Thus the queue terminates.

\paragraph{Why only one candidate remains.}
Fix a final candidate $D$ and compare it with any other survivor $E'$. At an eligible $u$, every large lower circuit $C$ of $D$ satisfying $|C\triangle u|\le a(C)+2$ is dependent in $E'$. Either the initial record certifies this or the first request disclosed it. Moreover, any lower circuit $x$ satisfying that distance bound and dependent in $E'$ is a circuit there. Otherwise a proper subcircuit $C\subsetneq x$ of $E'$ is large and satisfies the same bound since $a(C)=a(x)+|x\setminus C|$. Reversing the comparison makes $C$ dependent in $D$, a contradiction. Both arguments dualize. In particular nearby large centres are known, and a true centre of $D$ certified throughout the pool is known by using any of its slots.

Two consequences will be used repeatedly. An ordinary lower circuit of $D$ in two distinct known hyperplanes is certified, since their intersection has rank at most $r-2$ in every candidate. Also suppose a known incident hyperplane $H$ misses $x$ and $C+x\in Y$ for an ordinary lower circuit $C$ of $D$. This position is adjacent to a slot inside $H$, so \eqref{eq:boundary} puts it in every candidate. If $C$ were independent in a candidate, it would span $H$ there and $C+x$ would be a basis. Hence $C$ is known. Use both rules dually as well.

Take an ordinary vertex of the third class covering an eligible position. All its incident opposite centres are within the disclosure distance at that position. Two large neighbours, two selected neighbours, or the vertex's own selection therefore make it known. Knowledge now propagates along every ordinary edge. For a rich neighbour, the first test on $D$ gives a private slot in $Y$. The known opposite centre cannot cover that slot, so the preceding test certifies the rich neighbour. A pending neighbour has a second, large, known neighbour from the initial record. A third-class neighbour covers an eligible common slot. In each linked component the second test supplies a signal in $Y$. It recovers its pending endpoint by the test at the listed large neighbour. In an unlinked component a pending vertex covering an eligible position ensures some vertex was disclosed by the time that position was finished. Propagation applies in either case.

Finally a rich vertex covering the root is disclosed. If it covers a slot of a known centre, that centre is itself or an opposite neighbour, by uniqueness on the rich side, so the private-slot test applies. Start at the root and follow any path in $D$. The common centre of each consecutive pair is now known by the preceding cases, so the next position lies in every candidate and is covered by a known centre. Connectedness gives $D\subseteq E'$, hence equality. This proves exact recovery, including when other components remain in $Y$.

\paragraph{Message count.}
Number the replies starting at zero. At a non-null reply $x$ write its row number with a start symbol and with each label of $x\triangle u$. A null reply has an empty row. This costs at most $4a(x)$ symbols per disclosure. The total is at most
\[
 A=\left\lfloor\frac{t}{4096nb}\right\rfloor+
      \left\lfloor\frac{512\ell}{b}\right\rfloor
\]
eventually, since $4(66t/(na_0)+2+32\ell/b)$ fits this bound. The row count is at most $t+A+1$. Reading each row at its computed head uniquely specifies the reply. There are at most $\sum_{j\le A}\binom{(t+A+1)(n+1)}j$ messages. As $t+A+1\le 2^{15}n^2 A$ eventually, the logarithm is at most $4bA\le\lfloor t/(1024n)\rfloor+2048\ell$ by the binomial sum bound (the count can equivalently be bounded by $2^{4bA}$). Together with the initial record this places the message index below
\[
               2^{\lfloor t/(32n)\rfloor+2048\ell}.
\]
For fixed $Y$ and $\ell$ each message determines at most one input. Eventually $p\ge2^{2050}$. Dividing by \eqref{outputs}, a term for $\ell$ is bounded by $2^{\lfloor t/(32n)\rfloor-2\ell}$ with the extra factor $2^{-\lfloor t/(2n)\rfloor}$ when $4n\ell<t$. In either case one factor $2^{-\ell}$ together with any extra factor is at most $2^{-\lfloor t/(4n)\rfloor}$. Summing the other geometric factor gives at most
\[
 2^{1+\lfloor t/(32n)\rfloor-\lfloor t/(4n)\rfloor}
 \le 2^{-\lfloor t/(16n)\rfloor}\le 2^{-t/(32n)} .
\]
This proves the lemma.
\end{proof}

\subsection{Counting the common pool of centres}\label{sec:small}

Let $j$ be the number of centres selected as in Section~\ref{sec:pool}. We use the separation in each layer to encode them and the private slots to produce many possible outputs.

\paragraph{Density in the two layers.}
Let $\mathcal U$ be the disjoint union of the two layers, of size at most $8N$. For $Y\subseteq\mathcal U$ with at most $D$ members in each closed radius-two ball centred in $Y$,
\begin{equation}\label{eq:square}
 |Y|n^4=O\bigl(|\mathcal U|(n^2+D)\bigr).
\end{equation}
To see this, write $a_i$ for the number of ordered pairs in $Y$ at distance $i$ within one layer. Each vertex has $\Omega(n^2)$ neighbours. Cauchy--Schwarz on the numbers of neighbours in $Y$, first over the full domain and then over $Y$, bounds both $\Omega(|Y|^2 n^4/|\mathcal U|)$ and $a_1^2/|Y|$ above by
$O(|Y|n^2)+n a_1+4a_2$. Adjacent vertices have $n-2$ common neighbours and distance-two pairs have four. Absorb $n a_1\le a_1^2/(2|Y|)+n^2|Y|/2$ in the second inequality and use $a_2\le D|Y|$ in the first. The empty case is immediate.

\paragraph{Two successive records.}
Suppose $j>N/n^{2.99}$. For this separate counting argument put $q=\lfloor L/500\rfloor$ and $B=2^q$. Eventually $8L^2\le B$ and $|\mathcal U|\le jB^{1496}$. Use the following two pairs $(u,d)$ in order,
\[
             (995,1498),\qquad (497,1000).
\]
In a pass, while more than $jB^u$ elements remain, some closed radius-two ball at a remaining centre contains at least $B^d$ remaining elements, by \eqref{eq:square}. Indeed $n\ge B^{500}$, $n^2=O(B^d)$ and $1496+d-2000=u-1$. Query such a centre by a fixed rule. For a negative answer delete it alone. For a positive one record all selected elements in the current ball and remove that ball. The unordered record permits replay, since every queried positive is recorded, and no recorded element is a negative query. At most $B$ elements enter the record per positive answer. In each pass the starting size is at most $j B^{d-2}$, so the record has size at most $j/B$. Its logarithmic cost is at most $2j$ eventually by the binomial sum bound, since the initial universe has size at most $jB^{1496}$. Once both records are known there are at most $(4B^{497})^j$ choices for the remaining subset of size at most $j$. Hence there are at most $2^{(497q+6)j}$ centre lists.

Replace every small component by one private slot per centre. The chosen private slots are distinct. If two were adjacent, their intersection would be dependent or the closure of their intersection would contain their union. They would therefore share one of the selected lower or upper centres, contrary to privacy. Slots from different components are nonadjacent by definition. There are at least $B^{499j}$ distinct outputs per input since $\Omega(n)\ge B^{499}$ eventually. The list determines the union of all the old short components. Restoring this union in the output recovers the input, since every new slot was already in this union. Outputs remain typical as in Corollary~\ref{cor:large}. For each $j$ the ratio to the typical rank slice is therefore at most $2^{-(2q-6)j}$. The threshold for $j$ grows exponentially in the central band, so the sum over at most $2^{n+1}+1$ values tends to zero uniformly. Together with Corollary~\ref{cor:large} this proves Proposition~\ref{prop:clean}.

\section{Exceptional positions and induced matchings}\label{app:local}

The estimate in Section~\ref{app:contacts} proves~\eqref{eq:finecontacts} for Lemma~\ref{lem:near}. Two further bounds enter Theorem~\ref{thm:local}. Section~\ref{app:scarcity} counts inputs with too many scarce positions, and Section~\ref{app:matching} bounds the number of induced matchings that can occur in the reverse count.

\subsection{Contact with short components}\label{app:contacts}

We prove \eqref{eq:finecontacts} with probability tending to one. Use the scale of Section~\ref{sec:near}. For each central rank write $m_r=m(n,r)$. The inputs to the following count have the component estimates of Proposition~\ref{prop:clean}. The denominator in the estimate is the full rank population.

Use the actual ordinary centres of short components in the two layers, as described in Appendix~\ref{sec:small}. Every component uses at most $B$ centres. Within one layer a closed radius-two ball about a selected centre contains at most $B$ selected centres, since all belong to its component.

Run the maximum-degree scan in the square graph of these layers, with the centres as positives, stopping below closed degree $B^{1000}$. Here delete the whole current radius-two ball on a positive, whether or not it includes other centres. The queried positives determine the residual domain $A$. There are at most $10N/B^{1660}$ such queries. Indeed while the remaining size exceeds $N/B^{330}$, then while it exceeds $N/B^{660}$, the maximum closed degree is at least $B^{1660}$, respectively $B^{1330}$, by \eqref{eq:square} and $B^{500}\le n\le 2^{500}B^{500}$. In the last range use $B^{1000}$. Charge the removed sets against the three starting sizes $8N,N/B^{330},N/B^{660}$. A selected centre lost in this scan spoils its entire component. At most $10N/B^{1658}$ centres are spoiled, allowing a factor $B$ twice.

Let $d(v)$ count all members of $A$ at symmetric difference at most three from $v$. We claim
\[
                         \sum_v d(v)^2\le NB^{1003}.
\]
It suffices to count within each layer, at a factor of two. Put $a=|A|$ in one layer, so $a=O(N/n^2)$ by \eqref{eq:square}. The numbers of ordered pairs at distances $0,1,2,3$ are respectively $a,O(an),O(an^2),O(an^4)$. For the middle two use the incidence calculation proving \eqref{eq:square} and $B^{1000}\le n^2$. For the last let $P$ be the ordinary adjacency matrix and $x$ the indicator of this part of $A$. Then $\|Px\|^2=O(an^2)$ by the same calculation, and length-three walks number $x^\top P^3x\le n^2\|Px\|^2$. A pair at distance $i$ has $O(n^{3-i})$ common positions within symmetric difference three, since among the changed labels at most $3-i$ can lie outside the difference of the pair. More distant pairs contribute zero. Thus the sum is $O(Nn^2)$ as required. The positions with $d(v)\ge B^{900}$ number at most $N/B^{560}$. Those within difference three of at least $B^{490}$ spoiled centres satisfy the same bound by counting $O(n^3)$ incidences per centre.

Fix $v$ with $d(v)\le B^{900}$. Count unspoiled selected centres within difference three. Choose one such centre and replace its entire component by one private marker per centre as in Appendix~\ref{sec:small}. There are at least $B^{499}$ outputs. Only centres in $A$ disappear, so replay gives the same $A$ and at most $B$ choices disappear. For reversal the chosen centre and the output suffice. Indeed, in any two candidate inputs the slots of that centre are common to the two removed components. We show that this forces the two components to agree.

For a direct check, take a known lower clique and an incident upper centre $H$ of the first component. The lower centre $C$ has two slots in $H$. A private marker $p$ of $H$ omits a label of $C$, since otherwise it is not private. It is adjacent to both slots. Since it is present in the common output, it must belong to the second component by the boundary property \eqref{eq:boundary}. If $H$ were not an upper centre there, the two distinct intersections of $p$ with the slots would force two lower cliques through $p$, impossible for a short component. Complement for the other direction. The incidence graph is connected because adjacent slots share a centre and distinct centres at one slot must be opposite. Propagating along slot paths gives inclusion in both directions. This proves uniqueness even when other components survive.

For $i=0,\ldots,7$ let $F_i$ consist of the inputs under consideration at this rank with $d(v)\le B^{900}$ and at least $B^{490}+iB$ unspoiled selected centres within difference three of $v$. The replacements preserve the component estimates. Removing the chosen component cannot spoil a new centre because the scan is unchanged. Thus every input in $F_{i+1}$ allows at least $B^{490}$ choices of the marked centre and at least $B^{499}$ outputs per choice in $F_i$. From an output we can read the same $A$, so there are at most $B^{900}$ choices for the removed centre. Each determines at most one input by the preceding argument. Counting marked changes gives
\[
       |F_{i+1}| B^{490} B^{499}\le |F_i| B^{900}.
\]
Every component meeting the ball contributes a centre within difference three. Outside the two exceptional sets, $a_v>3B^{490}$ therefore puts the input in $F_7$. Summing over $v$ gives at most $m_rN(2B^{-560}+B^{-623})$ such incidences. A fraction at most $1/B$ of rank-$r$ hosts can exceed $N/B^{510}$. Average over central ranks and use typicality and $B^{490}\le n^{0.98}$.

\subsection{Scarcity of isolated neighbours}\label{app:scarcity}

Work at a central rank, writing $m_r=m(n,r)$. Count on the thin population $|U|\le N/B^{800}$ with denominator $m_r$. The two component bounds in the standard class imply thinness since each clique has at most $n$ positions. Scan the layer for $W$ by repeatedly choosing a vertex of maximum closed degree in the remaining graph, with fixed ties. Delete a negative alone and a positive with its closed ball. Stop when the maximum closed degree is below $B^i$, in succession for
\[
                      i=240,\quad 100,\quad 30.
\]
Let $S_i$ be all positives so far, $A_i$ the remaining domain and $J_i=W\cap A_i$. Then $W=S_i\dot\cup J_i$. The set $S_i$ suffices for replay, and changing the stable set only inside $A_i$ leaves this prefix unchanged.

Call $v$ blank at level $i$ if $\nb[v]\cap J_i=\varnothing$. We first show that the sum of the blank counts on thin inputs is at most $2m_r N/B^{i-17}$. Put $Q=\lfloor N/B^{487+i}\rfloor$. Both $U$ and $S_i$ have size at most $Q$. Indeed \eqref{eq:shadowbound}, with the complementary layer if needed, gives $|A_i|\le128N/n$. Above that size each dyadic range of sizes costs $O(N/n^2)$ positive queries by the average degree estimate in Section~\ref{sec:transfer}, now with $N$ in place of $C_n$. Below it there are at most $128N/(n B^i)$ positives. These bounds give the asserted cap. The two subsets together cost at most $2BQ$ bits by the binomial sum bound.

If there are more than $N/B^{i-17}$ blanks, those outside $A_i$ have a stable sum class of size at least $4BQ$, since $|A_i|\le128N/n$ and $n\le B^{501}$. Keep $J_i$ alone and insert an arbitrary subset of this class. The output is stable, hence valid. Reading its intersection with $A_i$ recovers $J_i$ given the record, which gives the input. Thus the overflowing inputs number at most $m_r2^{-2BQ}\le m_r/B^{i-17}$. Counting at most $N$ blanks on these and the threshold on all others proves the sum bound.

For consecutive levels $i>j$ count scarce $v$ for which all members of $J_i$ in $\nb[v]$ survive to $A_j$. Strip these at most two isolated positions, giving a valid thin input $D$ blank at level $i$. Replay to $j$ is unchanged. The possible seats for reinsertion are those in $A_j\cap\nb[v]$ with no closed neighbour in $D$. They are determined by $D,v$ and include the stripped positions.
\begin{itemize}
\item If there are fewer than $B^{j+1}$ seats, there are at most $B^{2j+3}$ ways to specify the old members. The blank bound gives at most $2m_r N/B^{13}$ incidences, since $2j+33\le i$.
\item Otherwise greedily select $B$ mutually nonadjacent seats, using the closed degree bound in $A_j$. Inserting any subset gives $2^B$ outputs. Given $v$ and an output, only the old isolated positions in $\nb[v]$ are needed for reversal, since the nonisolated part is unchanged. There are at most $(n^2+2)^2\le B^{2010}$ choices. As $2^B\ge B^{2030}$ eventually, this costs at most $m_r N/B^{20}$ incidences.
\end{itemize}
Two strict drops from at most two leave zero. Thus every scarce position contributes to one of the two comparisons or is finally blank. The sum of scarce counts is at most $8m_rN/B^{13}$. Markov's inequality loses a fraction at most $8/B^4$ of the rank population at the threshold $N/B^9$. Together with Proposition~\ref{prop:clean} this proves the required scarcity condition with high probability. It also gives
\begin{equation}\label{eq:low}
 |\{u:|(\nb[u]\setminus\{u\})\cap W|\le2\}|\le N/L^4
\end{equation}
eventually on this class, as open and closed counts give the same test by stability.

\subsection{The induced matching bound}\label{app:matching}

We supply the final counting step of Theorem~\ref{thm:local}. A matching is induced if the subgraph on its endpoints has no other edges.

For completeness put $z=5^{-1/4}$ and multiply the number of induced matchings, including the empty one, of a bipartite graph $G$ by $z^{|V(G)|}$ to obtain $F(G)$. We prove $F\le1$ by induction on the number of vertices. The empty graph gives one. An isolated vertex contributes a factor $z$. Branch at a vertex $v$ of degree $d$, leaving it unmatched or choosing its matched edge. Bipartiteness gives
\[
 F(G)=z F(G-v)+\sum_{u\sim v} z^{d+\deg u}F(G-(N_G[v]\cup N_G[u])).
\]
Strengthen the induction at a leaf $v$ to $F(G)\le3z^3$, with $F(G)>2z^2$ possible only if its neighbour $u$ has degree two and the next vertex $w$ has degree at most two. An isolated edge gives the factor $2z^2$. If $\deg u\ge3$ the bound is $z+z^4<2z^2$. Otherwise $\deg u=2$. If $\deg w\ge3$, branch also at the leaf $u$ in $G-v$ to get $z(z+z^4)+z^3<2z^2$. If $F(G-v)\le2z^2$ we get $3z^3$. In the remaining case induction at $u$ in $G-v$ gives $\deg w=2$ and its next neighbour has degree at most two. Deleting $v,u,w$ leaves that neighbour isolated or a leaf. Both smaller graphs in the recurrence have bound $3z^3$, giving $3z^3(z+z^3)\le3z^3$.

For minimum degree two take a degree-two vertex. With a degree-two neighbour its deletion leaves a leaf, giving $3z^4+2z^4=1$. Otherwise use $z+2z^5<1$. At minimum degree $d\ge3$ use $z+dz^{2d}\le z+3z^6<1$. This proves the induction. The final index therefore has at most $5^{n/4}$ possibilities and the remaining descriptions fit in $\varepsilon n$ bits eventually, uniformly as asserted.

\section{Disjoint lists and noncentral ranks}\label{app:bands}

For Theorem~\ref{thm:window} we need a long list of tests with disjoint regions at each central rank and an absolute count of hosts at all other ranks. Sections~\ref{app:interval} and~\ref{app:outside} give these two estimates. The uniformity in the target size is used in Corollary~\ref{cor:growing}, and the choice of the lists before sampling is used in Corollary~\ref{cor:exception}.

\subsection{Constructing suitable lists}\label{app:interval}

We use the notation $q,t,J,c_0,a$ of the proof of Theorem~\ref{thm:window}. Identify labels with residues using the chosen bijection. The strip below means the band $A$.

Use one injection onto the labels with residues $0,\ldots,m-1$. Put $s=m+r-k-3$ and start the core with the interval $[m,s)$ of residues. Remove any $q$ of its terms, add the interval $[s,s+q)$, and choose three more labels beginning at $u=s+q$ to make the core sum $c$ modulo $n$. If $d$ is the least nonnegative residue needed after accounting for the current sum and $3u+3$, the offsets from $u$ are
\[
           \lfloor d/3\rfloor,\quad 1+\lfloor(d+1)/3\rfloor,\quad
                         2+\lfloor(d+2)/3\rfloor .
\]
They are distinct and sum to $3+d$. The last label is below $n$ eventually since $u=n/2+o(n)$ uniformly and $d<n$. This gives cores of size $r-k$, disjoint from the injection. Every seat has sum in the strip since $m^2<b$ eventually.

A swap to another strip position changes the residue by less than $b$ in cyclic distance. Either the removed label lies outside the starting interval (at most $q+m+3$ choices), or within $b$ of an endpoint inside it (at most $2b$ choices), or the added label fills a hole ($q$ choices). For either specified endpoint there are at most $b$ choices of the other by distinct sums. Including the seat gives $c_0$.

The holes determine distinct cores, at least $\binom{r-k-3}q\ge(n/(4q))^q$ of them eventually. Keep a maximal subfamily with pairwise symmetric differences greater than four. Each chosen core excludes at most $(4n)^4$ possibilities. Intersecting regions would give two seats differing in at most four labels, hence cores differing in at most four on deleting the common display domain. Thus regions are disjoint. The logarithm of the retained count is at least $(1/20-o(1))qL$. Meanwhile
\[
 a=O\big(L^{1/4}((q+m)b^2+h_0 L)\big)=o(qL)
\]
because $1/4+2/3<1$. This proves the required list size, uniformly. Choices can be made before sampling the matroid.

\subsection{An absolute bound outside the central ranks}\label{app:outside}

Each of the populations in Theorem~\ref{thm:window} has size at least $2^{b_n}$. We estimate the number of \emph{all} hosts at a fixed noncentral rank. A second pass is needed because stopping at degree below $n/4$ would leave too many bits.

The first scan in the residual-record construction of Appendix~\ref{sec:inputs} uses only rank and local certificates and so works even for hosts with loops and coloops. Its header costs at most $0.01 b_n$ bits eventually. In the balanced range $\min(r,n-r)\ge n/3$ the remaining domain has size at most $9b_n$ by \eqref{eq:shadowbound} after complementing if necessary. Both scans use the rule of Appendix~\ref{sec:inputs}. At a positive query $v$ tag the closed neighbourhood if it consists entirely of nonbases. Otherwise record the unique circuit $C\subseteq v$ and $H=\cl_M(v)$, the closure of all of $v$. A neighbour $w$ is a nonbasis exactly when $C\subseteq w$ or $w\subseteq H$. Continue the second scan until the maximum degree is below $\lfloor n/64\rfloor+1$. Each positive removes at least $n/64$ vertices, hence the second record has $O(C_n/n^2)$ entries per list and costs at most $0.01 b_n$ bits eventually. Write $r'=\min(r,n-r)$. The residual membership bits number at most
\[
  \frac{\binom n{r'+1}}{n-r'}
          \left(1+\frac{\lfloor n/64\rfloor}{n-r'}\right)
      \le 0.92 b_n
\]
since $\binom n{r'+1}\le0.44C_n$ eventually outside the central band by the estimates following \eqref{eq:short}. In the unbalanced range the whole layer can be sent directly. Thus each noncentral rank population times $2^{64n^2}$ is eventually at most $2^{b_n}$, since $0.01+0.01+0.92<1$ and $n^2=o(b_n)$.

\section{An exact entropy certificate}\label{app:entropy}

We use one integer identity for Corollary~\ref{add:unrestricted} and Theorem~\ref{thm:robust}. We independently reconstructed a certificate for the bound of G\"urp{\i}nar and Romashchenko \cite[Theorem~2]{GurpinarRomashchenko} using Python, NumPy and SciPy with HiGHS. Verification requires only integer arithmetic. Section~\ref{app:modify} explains how to meet the same constraints with errors.

\subsection{How to read the coefficients}\label{app:certificate-key}
\begingroup\setlength{\abovedisplayskip}{5pt}\setlength{\belowdisplayskip}{5pt}\setlength{\jot}{2pt}
Encode $D\subseteq\{0,\ldots,11\}$ by $z=\sum_{i\in D}2^i$ and put $e_i=2^i$. Write $v_z$ for a table entry and $m$ for the additional coordinate $4096$. In Section~\ref{sec:unrestricted} we use $v_z=h(D)$ and $m=M_0$. For a normalized, monotone, submodular table with $v_{e_i}\le m$ for the seven original parties, the following rows are nonnegative.
\begin{align*}
 \texttt{max.}i &\quad m-v_{e_i},\\
 \texttt{H.}i &\quad v_{4095}-v_{4095-e_i},\\
 \texttt{I.}i\texttt{.}j\texttt{.}z
       &\quad v_{z+e_i}+v_{z+e_j}-v_z-v_{z+e_i+e_j}.
\end{align*}
Here $i\ne j$ in the last row are outside $D$. For entropies the last two rows are conditional entropy and conditional mutual information. The remaining rows must vanish in the application to perfect schemes.
\begin{align*}
 \texttt{port.}z &\quad v_{z+1}-v_z-\mathbf{1}_{D\notin\Delta}v_1,\\
 \texttt{law.}i\texttt{.}z\texttt{.}l &\quad v_{z+l e_i}-v_{z+b_l},\\
 \texttt{independent} &\quad v_{4095}-3v_{255}+2v_{60}.
\end{align*}
For a port row $D\subseteq\{1,\ldots,7\}$. For a copy row $z$ is a submask of $60$, $i=8$ or $10$ and $l=1,2,3$ selects the first part of the copy, the second or both. The corresponding original masks are $(b_1,b_2,b_3)=(3,192,195)$.

\begin{lemma}[Integer identity]\label{lem:integer}
For any table $v$ and cost $m$, weight the rows by the multipliers in Section~\ref{app:weights} and sum over the group of $32$ substitutions generated by the swaps within $23,45,67$, exchange of $23$ with $45$, and exchange of the copies. The result is
\[
 -18\,135\,296\,v_0+32\cdot4446(491m-561v_1).
\]
\end{lemma}
\begin{proof}
Start with $4097$ zero counters. For each permuted row add its signed weight at every positive term and subtract it at every negative term, fixing $4096$. There are $410$ mutual information, $3$ entropy and $2$ maximum rows with positive weights, and $24$ port, $16$ copy and one independence row with signed weights. The only nonzero counters, in order $0,1,4096$, are $-18\,135\,296,-79\,814\,592,69\,855\,552$.
\end{proof}
Each substitution preserves the constraints. No symmetry of the law is needed. For a perfect scheme $v_0=0$ and $v_1=H(K)$, giving $32\cdot4446(491M_0-561H(K))\ge0$.
\par\endgroup

\subsection{The certificate file and its verification}\label{app:weights}
For each row $R$, its multiplier is the signed integer following its name in \texttt{anc/proof.tsv} in the source archive. The file has $456$ lines, each with two fields separated by a tab. From the extracted directory containing \texttt{main.tex}, run
\begin{quote}\ttfamily\small
python3 anc/check\_entropy.py\\
python3 anc/statistical/ledger.py
\end{quote}
The first command tests all $128$ coalitions in both dealer roles and evaluates the sum with $v_0=0$. The second retains $v_0$, checks all three coefficients of Lemma~\ref{lem:integer} and verifies the signed uses in Section~\ref{app:signs}. Both use exact integers and require only the Python standard library.

\clearpage
\subsection{Modifying three copies of the secret}\label{app:modify}

We prove the step in Theorem~\ref{thm:robust} that permits the use of Lemma~\ref{lem:integer} with a positive gap $d=a-b$. On the original eight coordinates the aim is to subtract $b$ from each increment of the secret, stop at zero and cap the result at $d$. These one-coordinate operations occur in Peng \cite[(16)]{Peng} and are related to principal extensions \cite[Theorem~9]{CsirmazDual}. Here we must preserve the copy equations as well.

\paragraph{Keeping the variables separate.}
Use the two conditional copies of Section~\ref{sec:unrestricted}, postponing the grouping into pairs. Write $Z=\{2,3,4,5\}$ for the four common indices. The original page consists of $Z$ and $(0,1,6,7)$. The other pages share $Z$ and have their own copies of these four indices, $(8,9,10,11)$ and $(12,13,14,15)$. This is a three-page book in the terminology of Csirmaz \cite{Book}. Write $E=\{0,8,12\}$ for the three secret coordinates.

Let $F$ be the joint entropy function on the sixteen indices conditional on $C_0$. Thus $F$ is a polymatroid, i.e., a monotone submodular function vanishing at the empty set. Each page has restriction $h$ in its original labels. If $X_j$ is a subset of page $j$ containing $Z$, then
\begin{equation}\label{eq:pages}
 F(X_1\cup X_2\cup X_3)=\sum_{j=1}^3 h(X_j)-2h(Z).
\end{equation}
Indeed, after revealing $S_Z$ in addition to $C_0$, the remaining three subtuples are conditionally independent. For subsets of $Z$ we use only the identical one-page laws.

\begin{lemma}[Simultaneous modification]\label{lem:modify}
Let $F$ be any polymatroid with these common restrictions and \eqref{eq:pages}, where $h$ satisfies the two increment bounds in \eqref{eq:gap-tests} and $d=a-b>0$. Then
\[
 G(X)=\min_{J\subseteq E}\left\{
 F((X\setminus E)\cup J)-b|J|+d\,|(X\cap E)\setminus J|\right\}
\]
is a polymatroid satisfying \eqref{eq:pages} with a common restriction $g$ in place of $h$ and $g(Z)=h(Z)$. For each party subset $U$ on a page, in original labels,
\[
 g(U)=\min\{h(U),h(U+0)-b\},\qquad
 g(U+0)=\min\{h(U)+d,h(U+0)-b\}.
\]
\end{lemma}
\begin{proof}
Write $\Phi(X,J)$ for the expression being minimized. For fixed $J$ it is increasing in $X$. Moreover it is jointly submodular in $(X,J)$. The map to the argument of $F$ preserves unions and intersections, and $-b|J|$ is modular. Each remaining term is $d\,x(1-j)$ for two membership bits. At the only incomparable pair $(1,0),(0,1)$ their values sum to $d$, whereas the values at the meet and join sum to zero. For minimizers $J_X,J_Y$ we obtain
\[
 G(X)+G(Y)\ge\Phi(X\cup Y,J_X\cup J_Y)+\Phi(X\cap Y,J_X\cap J_Y)
             \ge G(X\cup Y)+G(X\cap Y).
\]
Monotonicity follows by taking minima over the same choices.

Suppose $X$ lies on one page. A secret index $k$ on another page has increment $h(Z+0)-h(Z)$ over the union of the two pages other than its own, by subtraction in \eqref{eq:pages}. This is at least $a$, since $2345$ is unqualified. The increment over any subset of that union is at least as large by submodularity. Thus removing $k$ from $J$ decreases $\Phi$ by at least $a-b$, even if $J$ contains the third secret. Removing both extraneous choices leaves precisely the two options in the formulas for $g$. Since $\varnothing$ and $Z$ are unqualified, $G(\varnothing)=0$ and $g(Z)=h(Z)$.

Finally, when $Z\subseteq X$, every argument to $F$ still contains $Z$. By \eqref{eq:pages}, $\Phi$ is the sum of the three one-page objectives minus $2h(Z)$. The three choices are independent in the minimization. This gives the required identity with $G,g$.
\end{proof}

\paragraph{Returning to the twelve coordinates.}
If $U\notin\Delta$, then $h(U+0)-b\ge h(U)+d$, so the new increment is $d$. If $U\in\Delta$, then $h(U+0)-b\le h(U)$ and the new increment is zero. In particular $g(\{0\})=d$ and $g(\{i\})\le h(\{i\})\le m$ for each party. On each copied page group the copies of $(0,1)$ and $(6,7)$ into two blocks, using positions $8,9$ on the second page and $10,11$ on the third. Taking unions of selected disjoint blocks preserves unions and intersections. The resulting table is a polymatroid. The common restrictions give every copy row on each subtuple of $Z$, and \eqref{eq:pages} gives the independence row. All port rows now vanish, so Lemma~\ref{lem:integer} gives $32\cdot4446(491m-561d)\ge0$. We need no joint law realizing $G$.

\subsection{What the signed rows cost before modification}\label{app:signs}

For comparison, apply the same identity of Lemma~\ref{lem:integer} to the unmodified conditional table after grouping. Put $L=s\delta_{\rm priv}$, $R=s\delta_{\rm rec}$ and $\ell=I(K;Y_T)$. Since $T$ is unqualified, $0\le\ell\le L$. The secret entry is $v_1=s-\ell$. For an unqualified $U$ the port row equals
$-I(K;Y_{f(U)}\mid Y_T)\in[-(L-\ell),0]$
by the chain rule. For a qualified $U$ it lies in $[0,R]$. Thus only positive weights on unqualified rows and negative weights on qualified rows can cost us.

For each substitution the unqualified positive and negative weights sum separately to $4\,109\,037$ and $-3\,231\,089$. The qualified totals are $852\,914$ and $-3\,615\,666$. The ledger \texttt{SignedUses.csv} in \texttt{anc/statistical/} lists the $24\cdot32$ uses, with multiplicities. Dividing the identity by $32$ gives
\[
\begin{aligned}
 2\,182\,986m
 &\ge 2\,494\,206(s-\ell)-4\,109\,037(L-\ell)-3\,615\,666R\\
 &=2\,494\,206s-4\,109\,037L-3\,615\,666R+1\,614\,831\ell .
\end{aligned}
\]
Dropping the last term and dividing by $2\,182\,986s$ gives loss coefficients $4\,109\,037/2\,182\,986$ and $3\,615\,666/2\,182\,986$, both larger than $c$. This explains the advantage of modifying the table before applying the certificate.

This weaker estimate suffices for another route to the fixed-port implication. For a positive gap, Jafari and Khazaei \cite[Theorem~6.1(I)]{JK} give a statistical family at the partial ratio $\max_i H(Y_i)/d$ on the fixed structure. Their per-secret distances to a common marginal tend to zero, so the pairwise distances do also. By Section~\ref{app:channels} both normalized errors vanish. The signed estimate then forces the limiting ratio to be at least $c$. The direct argument of Section~\ref{app:modify} requires no such conversion.

\paragraph{Scope of the numerical witnesses.}
The files in \texttt{anc/statistical/witnesses/} give exact polymatroids obstructing a decrease in either coefficient of $c(1-\delta_{\rm priv}-\delta_{\rm rec})$ at fixed intercept $c$ in the specified twelve- and sixteen-coordinate relaxations. Section~\ref{app:modify} proves the matching bound for the sixteen-coordinate system. The twelve-coordinate examples need not lift to that system. The file \texttt{Guide.md} describes the constraints and the interpolation of the witnesses. For normalized secret rank one, the examples attain $c(1-p-t)$ at leakage $p$ and reconstruction uncertainty $t$ whenever $p,t\ge0$ and $p\le u(1-t)$, with $u=484/975$ and $444/935$ respectively. No entropic realization or optimality for sharing schemes is asserted.

\clearpage\subsection{From statistical errors to entropy errors}\label{app:channels}

\begin{lemma}[Pairwise privacy]\label{lem:tv}
Let $K$ be uniform on $q\ge2$ symbols. If the conditional laws $P_k$ of a finite view $V$ at any two secrets are at total variation distance at most $\varepsilon$, then $I(K;V)\le\varepsilon\log q$.
\end{lemma}
\begin{proof}
Let $P$ be the marginal law of $V$. On its support put $u_k(v)=\Pr(K=k\mid V=v)$ and $D_k=\{v:qu_k(v)>1\}$. Writing $x_+=\max(x,0)$, we have
\[
 \mathbb E(qu_k(V)-1)_+=P_k(D_k)-P(D_k)
 =q^{-1}\sum_j(P_k(D_k)-P_j(D_k))\le(1-1/q)\varepsilon .
\]
Concavity of $-x\log x$ on $[0,1/q]$ and $[1/q,1]$ bounds it below by its two chords,
\[
 -x\log x\ge\left(x-\frac{(qx-1)_+}{q-1}\right)\log q .
\]
Summing over $k$ at the posterior probabilities and averaging gives $H(K\mid V)\ge(1-\varepsilon)\log q$.
\end{proof}

For a single view, revealing the secret with probability $\varepsilon$ and otherwise outputting an erasure attains equality. See also Melbourne et al.\ \cite[Theorem~III.3, (83)]{Mix} for the skew-divergence estimate that yields $I(K;V)\le\varepsilon H(K)$ for arbitrary priors. Indeed, write $P$ as the mixture of $P_k$ with weight $\Pr(K=k)$ and the remaining laws, whose mixture is within $\varepsilon$ of $P_k$. Their inequality gives $D(P_k\Vert P)\le-\varepsilon\log\Pr(K=k)$ at each key of positive mass less than one. Average over $k$ (the point-mass case is immediate). A common simulator within distance $\eta$ of each key law gives pairwise distance at most $\min(1,2\eta)$ by the triangle inequality.

\begin{lemma}[Reconstruction]\label{lem:fano}
For a uniform secret on $q\ge2$ symbols and a finite view $V$ with average decoding error at most $r$, where $0\le r\le1/2$,
\[
 H(K\mid V)\le F_q(r):=h_2(r)+r\log(q-1).
\]
\end{lemma}
\begin{proof}
Replace an abort by a fixed guess. Given the view, the success probability of a randomized guess is a convex combination of posterior probabilities. Taking a posterior maximizer therefore gives a deterministic guess of average error $p\le r$. This step need not preserve the separate per-secret bounds.

For $r=0$ the guess determines $K$. Otherwise compare the posterior with the distribution putting mass $1-r$ on the guess and $r/(q-1)$ on each other symbol. By Gibbs' inequality the mean cross entropy
\[
 -(1-p)\log(1-r)-p\log(r/(q-1))
\]
bounds $H(K\mid V)$ from above. It is nondecreasing in $p$ whenever $r\le1-1/q$. Substituting $p=r$ gives Fano's inequality \cite{Fano}.
\end{proof}

\paragraph{Countable shares.}
For a finite uniform secret the entropy bound of Corollary~\ref{cor:stat} also follows for countable discrete shares by a limiting argument outside the finite formalization. The claim is immediate if a share has infinite entropy. Otherwise retain finitely many symbols of each share so that the probability of any overflow is at most $\tau$, and merge all other symbols per party. This cannot increase entropy or total variation. Reuse each decoder on unaffected views and guess on overflow. The average error is at most $r+\tau$. For $r<1/2$ apply the finite bound and let $\tau\downarrow0$. If $r=1/2$ and $q>2$, use the cross-entropy estimate up to $1-1/q$ with Theorem~\ref{thm:robust} and let $\tau$ tend to zero before simplifying. For $q=2$ at this endpoint the bound is trivial.

\clearpage
\section{Scope of formal verification}\label{app:verification}

Two Lean~4 developments accompany this paper. Stage~5 covers the matroid results, their applications to representations and entropy, and the results on ports and perfect sharing. The statistical development extends the earlier work to schemes with errors. Independent AI-assisted audits rebuilt the two projects separately and replayed their proofs in the Lean kernel.

\subhead{What was checked.}
On 31~December 2026 an independent AI-assisted fidelity audit of version~18 found 59 faithful formal correspondences and 15 justified mathematical deductions among the 74 numbered results. It also checked all 13 definitions. The audit compared the earlier builds with the frozen sources, queried Lean afresh and repeated the numerical checks. It relied on the earlier kernel replays. The kernel checks formal declarations under their hypotheses. For instance, the union bound in Corollary~\ref{intro:wheel} and the subspace interpretation of Definition~\ref{def:rep} in Corollary~\ref{cor:multilinear} are mathematical steps in the paper.

\subhead{Matroid arguments.}
In the scan of Lemma~\ref{lem:threshold}, a nonbasis $v$ with a basis neighbour determines the unique circuit contained in $v$ and the hyperplane $\cl_M(v)$. The latter is the closure of the whole nonbasis. In the decoder of Lemma~\ref{lem:component}, each candidate must supply both a private slot for every rich centre and a signal for every linked component. Privacy excludes coverage by any opposite centre, including a large one. For Proposition~\ref{prop:gap}, the formal proof derives the inequality of Zhang and Yeung \cite[Theorem~3, (20)--(21)]{ZY1998} by a conditional copy and passes to the closure. The field argument in Corollary~\ref{add:algebraic} is independent of the implication via Matúš's theorem \cite[Theorem~1]{MatusAlg}.

\subhead{A single pair of parties.}
In Theorems~\ref{thm:port} and~\ref{thm:portsun}, and hence in Theorem~\ref{intro:weighted}, the same pair must work for all schemes. The formal predicates for subspaces and schemes each quantify over a pair. Their separate existence assertions alone do not identify the witnesses. The proof of \texttt{Referee.Sharing.fixedPair} takes the subspace witnesses $x,a$ and uses those very parties before the field, dimensions and maps are chosen. For an isomorphic port we transport the pair by the party bijection.

\subhead{Finite alphabets.}
The statistical proof takes the positive support of the finite joint law as the outcome space and keeps the declared alphabets as codomains. Discarding null outcomes preserves view probabilities and entropies. In Theorem~\ref{thm:robust}, testing the empty and full sets in the target gives properness. In Corollary~\ref{cor:stat}, the formal bound holds at a witness party. To compare the two maxima, apply the alphabet bound again at an entropy maximizer. A per-secret reconstruction guarantee implies the average guarantee used here. Derandomizing the decoder preserves the average bound and need not preserve each per-secret bound. Under the class law the event applies to all representatives and all schemes.

\subhead{Certificate and scope.}
The integer check in Section~\ref{app:weights} verifies the linear combination. The entropy arguments establish why its constraints apply, using a single conditional table for perfect sharing and the simultaneous modification for statistical sharing. The computational witnesses concern only the stated polymatroid relaxations. They and the countable-share limit lie outside the finite formal proofs.

The \emph{Verification supplement} gives the correspondence for each result. The source archive contains the two separate projects in \texttt{anc/lean/}, the index in \texttt{anc/verification/} and instructions in \texttt{anc/README.txt}. There is no joint build.

\subhead{Statement review.}
The author compared the statements of Theorems~\ref{intro:vamos}, \ref{intro:asymmetry} and~\ref{thm:main} with their Lean formalizations. This covers both sampling laws in the first two theorems, the quantitative asymmetry bound and the enumeration formula. It also covers the labelled assertion of Theorem~\ref{intro:prescribed} and the first sentence of Theorem~\ref{thm:unlab}. The rooted-class assertions were outside this review. The comparison concerned the statements and their interpretation. The author's review of the proofs is ongoing, and the paper has not undergone independent human peer review.

\clearpage
\markright{References}
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup
\raggedright

\endgroup


\begin{thebibliography}{99}\linespread{1.04}\fontsize{10}{12.5}\selectfont\setlength{\itemsep}{.36em}\setlength{\parsep}{0pt}

\bibitem{Aliabadi2026} Mohsen Aliabadi. \href{https://arxiv.org/abs/2605.11054}{Paving matroids that are not sparse paving}. Preprint, arXiv:2605.11054, 2026.

\bibitem{ABMS} Noga Alon, J{\'o}zsef Balogh, Robert Morris and Wojciech Samotij. \href{https://doi.org/10.1007/s11856-013-0067-y}{Counting sum-free sets in abelian groups}. \emph{Israel Journal of Mathematics} \textbf{199} (2014), 309--344.

\bibitem{BBFP} Michael Bamiloshin, Aner Ben-Efraim, Oriol Farr{\`a}s and Carles Padr{\'o}. \href{https://doi.org/10.1007/s10623-020-00811-1}{Common information, matroid representation, and secret sharing for matroid ports}. \emph{Designs, Codes and Cryptography} \textbf{89} (2021), 143--166. \href{https://arxiv.org/abs/2002.08108}{arXiv:2002.08108} used for numbering.

\bibitem{BF2025} Michael Bamiloshin and Oriol Farràs. \href{https://doi.org/10.1007/s10801-025-01462-y}{Optimizing extension techniques for discovering non-algebraic matroids}. \emph{Journal of Algebraic Combinatorics} \textbf{62} (2025), Article~50.

\bibitem{BFP2025} Michael Bamiloshin, Oriol Farr{\`a}s and Carles Padr{\'o}. \href{https://doi.org/10.1016/j.dam.2025.06.028}{A note on extension properties and representations of matroids}. \emph{Discrete Applied Mathematics} \textbf{376} (2025), 270--280. \href{https://arxiv.org/abs/2306.15085}{arXiv:2306.15085} used for numbering.

\bibitem{BPvdP} Nikhil Bansal, Rudi A. Pendavingh and Jorn G. van der Pol. \href{https://doi.org/10.1007/s00493-014-3029-z}{On the number of matroids}. \emph{Combinatorica} \textbf{35} (2015), 253--277. \href{https://ir.cwi.nl/pub/22206/22206D.pdf}{CWI version}, Lemma~18.

\bibitem{BL2006} Amos Beimel and Noam Livne. \href{https://doi.org/10.1007/11681878_25}{On Matroids and Non-ideal Secret Sharing}. In \emph{Theory of Cryptography, TCC 2006}, LNCS~3876, Springer, 2006, pp.~482--501.

\bibitem{BLP2008} Amos Beimel, Noam Livne and Carles Padr{\'o}. \href{https://doi.org/10.1007/978-3-540-78524-8_12}{Matroids Can Be Far from Ideal Secret Sharing}. In \emph{Theory of Cryptography, TCC 2008}, LNCS~4948, Springer, 2008, pp.~194--212. \href{https://www.iacr.org/archive/tcc2008/49480189/49480189.pdf}{IACR text}, Definitions~16--17 and Theorems~22 and~25.

\bibitem{CF} David Conlon and Jacob Fox. \href{https://doi.org/10.1017/CBO9781139506748.002}{Graph removal lemmas}. In \emph{Surveys in Combinatorics 2013}, London Mathematical Society Lecture Note Series 409, Cambridge University Press, 2013, pp.~1--50.

\bibitem{Crit} Will Critchlow. \href{https://arxiv.org/abs/1605.02414}{Minors of asymptotically almost all sparse paving matroids}. Preprint, arXiv:1605.02414v1, 2016.

\bibitem{Book} László Csirmaz. \href{https://arxiv.org/abs/1312.6490}{Book inequalities}. Preprint, arXiv:1312.6490, 2013.

\bibitem{CsirmazDual} László Csirmaz. \href{https://doi.org/10.1515/jmc-2019-0045}{Secret sharing and duality}. \emph{Journal of Mathematical Cryptology} \textbf{15}(1) (2021), 157--173.

\bibitem{DFZ2006} Randall Dougherty, Christopher Freiling and Kenneth Zeger. \href{https://doi.org/10.1109/ISIT.2006.261840}{Six New Non-Shannon Information Inequalities}. In \emph{2006 IEEE International Symposium on Information Theory}, pp.~233--236.

\bibitem{ErikssonNested} Lluis Eriksson. \href{https://doi.org/10.5281/zenodo.25235631}{Breaking 1.16 in Non-Shannon Secret Sharing: Single-Copy Nested Conditioning, Three-Way Block Synergy, and Maximal-Conditioning Collapse}. AIRR.SCIENCE preprint, version~1, 13 December 2026. \href{https://airr.science/papers/ARR-2026-1QDGXY22K48GPR3A/}{Repository record}.

\bibitem{ErikssonCatalytic} Lluis Eriksson. \href{https://doi.org/10.5281/zenodo.25147683}{Catalytic Copy-Lemma Coupling, Goldilocks Conditioning-Set Pruning, and a Universal 53/47 Secret-Sharing Lower Bound for Non-Ingleton Sparse Paving Matroids}. AIRR.SCIENCE preprint, version~1, 13 December 2026. \href{https://airr.science/papers/ARR-2026-5EDVBD25H69J3VPY/}{Repository record}.

\bibitem{Fano} Robert M. Fano. \emph{Transmission of Information: A Statistical Theory of Communications}. MIT Press and Wiley, 1961.

\bibitem{F} Oriol Farr{\`a}s. \href{https://doi.org/10.14736/kyb-2020-5-0903}{Secret sharing schemes for ports of matroids of rank 3}. \emph{Kybernetika} \textbf{56}(5) (2020), 903--915. \href{https://www.kybernetika.cz/content/2020/5/903/paper.pdf}{Journal text}.

\bibitem{F26} Oriol Farr{\`a}s. \href{https://hexagonmath.org/2612.10779v1}{Doubly Exponentially Many Access Structures with Ideal Multilinear Secret Sharing Schemes}. HexagonMath preprint 2612.10779v1, 2026.

\bibitem{FKMP} Oriol Farr{\`a}s, Tarik Kaced, Sebasti{\`a} Mart{\'\i}n and Carles Padr{\'o}. \href{https://doi.org/10.1109/TIT.2020.3005706}{Improving the Linear Programming Technique in the Search for Lower Bounds in Secret Sharing}. \emph{IEEE Transactions on Information Theory} \textbf{66}(11) (2020), 7088--7100. \href{https://doi.org/10.1007/978-3-319-78381-9_22}{EUROCRYPT 2018 version}. \href{https://eprint.iacr.org/2017/919}{IACR ePrint 2017/919}, 29 March 2022, pp.~19--20, Table~4 and discussion.

\bibitem{GrahamSloane} R. L. Graham and N. J. A. Sloane. \href{https://doi.org/10.1109/TIT.1980.1056141}{Lower bounds for constant weight codes}. \emph{IEEE Transactions on Information Theory} \textbf{26}(1) (1980), 37--43. \href{https://fanchunggraham.ucsd.edu/ron/papers/80_05_constant_weight.pdf}{Author copy}, Theorem~1.

\bibitem{Gurpinar2024} Emirhan G{\"u}rp{\i}nar. \href{https://doi.org/10.14736/kyb-2024-5-0553}{Bounds on guessing numbers and secret sharing combining information theory methods}. \emph{Kybernetika} \textbf{60}(5) (2024), 553--575. \href{https://www.kybernetika.cz/content/2024/5/553/paper.pdf}{Journal text}.

\bibitem{GurpinarRomashchenko} Emirhan G{\"u}rp{\i}nar and Andrei Romashchenko. \href{https://doi.org/10.1109/ISIT.2019.8849309}{How to Use Undiscovered Information Inequalities: Direct Applications of the Copy Lemma}. In \emph{2019 IEEE International Symposium on Information Theory}, pp.~1377--1381. \href{https://arxiv.org/abs/1901.07476}{arXiv:1901.07476v3}, Section~V, equation~(6) and Theorem~2.

\bibitem{Ingleton1971} A. W. Ingleton. Representation of matroids. In D.~J.~A. Welsh (ed.), \emph{Combinatorial Mathematics and its Applications}, Academic Press, 1971, pp.~149--167.

\bibitem{IngletonMain} A. W. Ingleton and R. A. Main. \href{https://doi.org/10.1112/blms/7.2.144}{Non-Algebraic Matroids Exist}. \emph{Bulletin of the London Mathematical Society} \textbf{7}(2) (1975), 144--146.

\bibitem{JK} Amir Jafari and Shahram Khazaei. \href{https://doi.org/10.1109/TIT.2023.3265093}{Partial Secret Sharing Schemes}. \emph{IEEE Transactions on Information Theory} 69, 5364--5385, 2023. \href{https://eprint.iacr.org/2020/448}{Preprint}, numbering of the July 2022 version, Sections 4 and 6.

\bibitem{Kaced} Tarik Kaced. \href{https://www.lirmm.fr/\string~ashen/nafit/2012-thesetkaced.pdf}{Partage de secret et th\'eorie algorithmique de l'information}. Doctoral thesis, Universit\'e Montpellier 2, 2012. Section 5.1.5, Theorem 36.

\bibitem{KleitmanWinston} Daniel J. Kleitman and Kenneth J. Winston. \href{https://doi.org/10.1016/0012-365X(82)90204-7}{On the number of graphs without 4-cycles}. \emph{Discrete Mathematics} \textbf{41}(2) (1982), 167--172.

\bibitem{Knuth1974} Donald E. Knuth. \href{https://doi.org/10.1016/0097-3165(74)90063-6}{The asymptotic number of geometries}. \emph{Journal of Combinatorial Theory, Series A} \textbf{16} (1974), 398--400.

\bibitem{Lasri2026} Or Lasri. \href{https://hexagonmath.org/2612.06235v1}{Complexity and Duality of Perfect Secret-Sharing Schemes}. HexagonMath preprint 2612.06235v1, 2026.

\bibitem{Lehman1964} Alfred Lehman. \href{https://doi.org/10.1137/0112059}{A Solution of the {Shannon} Switching Game}. \emph{Journal of the Society for Industrial and Applied Mathematics} \textbf{12}(4) (1964), 687--725.

\bibitem{LOSW} Lisa Lowrance, James Oxley, Charles Semple and Dominic Welsh. \href{https://doi.org/10.1016/j.aam.2011.07.005}{On properties of almost all matroids}. \emph{Advances in Applied Mathematics} \textbf{50}(1) (2013), 115--124. \href{https://www.math.lsu.edu/~oxley/typicalmatroids13.pdf}{Author manuscript}, Theorem~4.2. The published byline is used here.

\bibitem{MartiPadro} Jaume Mart{\'\i}-Farr{\'e} and Carles Padr{\'o}. \href{https://doi.org/10.1515/jmc.2010.004}{On secret sharing schemes, matroids and polymatroids}. \emph{Journal of Mathematical Cryptology} \textbf{4} (2010), 95--120. \href{https://eprint.iacr.org/2006/077}{IACR ePrint 2006/077}, Proposition~2.1 and Theorem~5.4.
\bibitem{Matus2018} František Matúš. \href{https://doi.org/10.1007/s00493-017-3534-y}{Classes of matroids closed under minors and principal extensions}. \emph{Combinatorica} \textbf{38}(4) (2018), 935--954. \href{https://staff.utia.cas.cz/matus/FINmatpriext.pdf}{Author manuscript}.

\bibitem{MatusAlg} František Matúš. \href{https://doi.org/10.1090/proc/13846}{Algebraic matroids are almost entropic}. \emph{Proceedings of the American Mathematical Society} \textbf{152}(1) (2024), 1--6. \href{https://staff.utia.cas.cz/matus/algaent.pdf}{Author manuscript}.

\bibitem{MatusCsirmaz2016} František Matúš and László Csirmaz. \href{https://doi.org/10.1109/TIT.2016.2601598}{Entropy region and convolution}. \emph{IEEE Transactions on Information Theory} \textbf{62}(11) (2016), 6007--6018. \href{https://arxiv.org/abs/1310.5957}{arXiv:1310.5957}.
\bibitem{MNWW} Dillon Mayhew, Mike Newman, Dominic Welsh and Geoff Whittle. \href{https://doi.org/10.1016/j.ejc.2011.01.016}{On the asymptotic proportion of connected matroids}. \emph{European Journal of Combinatorics} \textbf{32}(6) (2011), 882--890. \href{https://homepages.ecs.vuw.ac.nz/~whittle/pubs/on-the-asymptotic-proportion-of-connected-matroids.pdf}{Journal text}.

\bibitem{MayhewWelsh} Dillon Mayhew and Dominic Welsh. \href{https://doi.org/10.1016/j.aam.2011.07.004}{On the number of sparse paving matroids}. \emph{Advances in Applied Mathematics} \textbf{50}(1) (2013), 125--131.

\bibitem{Mix} James Melbourne, Saurav Talukdar, Shreyas Bhaban, Mokshay Madiman and Murti V. Salapaka. \href{https://doi.org/10.1109/TIT.2022.3140661}{The Differential Entropy of Mixtures: New Bounds and Applications}. \emph{IEEE Transactions on Information Theory} \textbf{68}(4) (2022), 2123--2146. \href{https://salapakalab.ece.umn.edu/data/1e332d132a581aa58d0d.pdf}{Author version}, Theorem~III.3, equation~(83).

\bibitem{Mergen} G\"okhan Mergen. \href{https://www.gokhanmergen.com/agentic-information-theory/papers/vamos-depth2-information-ratio.html}{Breaking the 1.15 Barrier for \Va{} Secret Sharing via Coupled Depth-2 Copy-Lemma Inequalities}. Author-hosted preprint, 13 December 2026.

\bibitem{Metcalf2011} Jessica Ruth Metcalf-Burton. \href{https://doi.org/10.1016/j.disc.2011.01.003}{Improved upper bounds for the information rates of the secret sharing schemes induced by the \Va{} matroid}. \emph{Discrete Mathematics} \textbf{311}(8--9) (2011), 651--662.

\bibitem{Nelson2018} Peter Nelson. \href{https://doi.org/10.1112/blms.12141}{Almost all matroids are nonrepresentable}. \emph{Bulletin of the London Mathematical Society} \textbf{50}(2) (2018), 245--248. \href{https://arxiv.org/abs/1605.04288}{Author version}.

\bibitem{NelsonPol} Peter Nelson and Jorn van der Pol. \href{https://doi.org/10.1137/17M1160094}{Doubly Exponentially Many {Ingleton} Matroids}. \emph{SIAM Journal on Discrete Mathematics} \textbf{32}(2) (2018), 1145--1153. \href{https://pure.tue.nl/ws/portalfiles/portal/102166662/17m1160094.pdf}{Journal text}.

\bibitem{Oxley2011} James Oxley. \href{https://doi.org/10.1093/acprof:oso/9780198566946.001.0001}{Matroid Theory}. Second edition, Oxford Graduate Texts in Mathematics 21, Oxford University Press, 2011.

\bibitem{PVY2013} Carles Padr{\'o}, Leonor V{\'a}zquez and An Yang. \href{https://doi.org/10.1016/j.dam.2012.10.020}{Finding lower bounds on the complexity of secret sharing schemes by linear programming}. \emph{Discrete Applied Mathematics} \textbf{161}(7--8) (2013), 1072--1084.

\bibitem{PvdPMinor} Rudi A. Pendavingh and Jorn G. van der Pol. \href{https://doi.org/10.1016/j.jctb.2014.10.001}{Counting matroids in minor-closed classes}. \emph{Journal of Combinatorial Theory, Series B} \textbf{111} (2015), 126--147. \href{https://pure.tue.nl/ws/portalfiles/portal/3965880/707086659309584.pdf}{Journal text}.

\bibitem{PvdPCompare} Rudi Pendavingh and Jorn van der Pol. \href{https://doi.org/10.37236/4899}{On the number of matroids compared to the number of sparse paving matroids}. \emph{Electronic Journal of Combinatorics} \textbf{22}(2) (2015), P2.51.

\bibitem{PvdP} Rudi Pendavingh and Jorn van der Pol. \href{https://doi.org/10.1007/s00493-016-3594-4}{On the number of bases of almost all matroids}. \emph{Combinatorica} \textbf{38}(4) (2018), 955--985. \href{https://pure.tue.nl/ws/files/107586843/matroid_bases5.pdf}{Author version} used for numbering.

\bibitem{Sym} Rudi Pendavingh and Jorn van der Pol. \href{https://doi.org/10.1016/j.jctb.2018.09.001}{Asymptotics of symmetry in matroids}. \emph{Journal of Combinatorial Theory, Series B} \textbf{135} (2019), 349--365. Theorem and lemma numbers follow the journal edition. \href{https://arxiv.org/abs/1609.04975}{Earlier version}.

\bibitem{Peng} Xuyang Peng. \href{https://hexagonmath.org/pdf/2612.02757v1}{Perfect secret sharing at the almost-entropic optimum}. HexagonMath 2612.02757v1, 2026. Section~5, Theorem~5.1 and Corollary~5.2.

\bibitem{RuzsaSzemeredi} Imre Z. Ruzsa and Endre Szemer{\'e}di. Triple systems with no six points carrying three triangles. In \emph{Combinatorics, Keszthely 1976}, vol.~II, Colloquia Mathematica Societatis János Bolyai 18, North-Holland, 1978, pp.~939--945.

\bibitem{Seymour1992} P. D. Seymour. \href{https://doi.org/10.1016/0095-8956(92)90007-K}{On secret-sharing matroids}. \emph{Journal of Combinatorial Theory, Series B} \textbf{56}(1) (1992), 69--73.

\bibitem{Tao} Terence Tao. \href{https://doi.org/10.1016/j.jcta.2005.11.006}{A variant of the hypergraph removal lemma}. \emph{Journal of Combinatorial Theory, Series A} \textbf{113}(7) (2006), 1257--1280. \href{https://arxiv.org/abs/math/0503572}{arXiv:math/0503572v2}, Theorem~1.1.

\bibitem{VV} Vinod Vaikuntanathan and Prashant Nalini Vasudevan. \href{https://eprint.iacr.org/2015/281}{Secret Sharing and Statistical Zero Knowledge}. IACR ePrint 2015/281, Definition 2.9.

\bibitem{PolThesis} Jorn G. van der Pol. \href{https://pure.tue.nl/ws/files/75493302/20170920_Pol.pdf}{Large matroids: enumeration and typical properties}. PhD thesis, Technische Universiteit Eindhoven, 2017.

\bibitem{wheel} Jorn van der Pol. \href{https://doi.org/10.37236/11946}{Almost Every Matroid has an {$M(K_4)$}- or a {$\mathcal{W}^3$}-Minor}. \emph{Electronic Journal of Combinatorics} \textbf{30}(4) (2023), P4.23. \href{https://www.combinatorics.org/ojs/index.php/eljc/article/download/v30i4p23/pdf}{Journal text}.
\bibitem{ZY1997} Zhen Zhang and Raymond W. Yeung. \href{https://doi.org/10.1109/18.641561}{A non-Shannon-type conditional inequality of information quantities}. \emph{IEEE Transactions on Information Theory} \textbf{43}(6) (1997), 1982--1986.
\bibitem{ZY1998} Zhen Zhang and Raymond W. Yeung. \href{https://doi.org/10.1109/18.681320}{On characterization of entropy function via information inequalities}. \emph{IEEE Transactions on Information Theory} \textbf{44}(4) (1998), 1440--1452.

\end{thebibliography}
\end{document}